\documentclass[11pt,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{mathtools,amssymb,mathrsfs,bm}
\usepackage{array,booktabs,enumitem}
\usepackage[dvipsnames,table]{xcolor}
\usepackage{tikz-cd}
\usetikzlibrary{positioning,arrows.meta,decorations.markings}
\usepackage[margin=1.1in]{geometry}
\usepackage[unicode,colorlinks=true,bookmarksdepth=2,pdfdisplaydoctitle]{hyperref}
\usepackage{aliascnt}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}

\definecolor{LinkBlue}{HTML}{1B4F72}
\definecolor{CiteGreen}{HTML}{1D6F42}
\definecolor{RowStripe}{HTML}{EEF0F3}
\definecolor{TrueBg}{HTML}{E6F4EA}
\definecolor{TrueFg}{HTML}{145A32}
\definecolor{FalseBg}{HTML}{FBEAEA}
\definecolor{FalseFg}{HTML}{922B21}
\definecolor{EquivBg}{HTML}{DFECF7}
\definecolor{EquivFg}{HTML}{1B4F72}
\definecolor{IndepBg}{HTML}{FEF4E4}
\definecolor{IndepFg}{HTML}{8E5B00}
\definecolor{DupBg}{HTML}{EFF1F3}
\definecolor{DupFg}{HTML}{566573}

\newcommand{\statusbadge}[3]{%
  \begingroup\setlength{\fboxsep}{1.6pt}%
  \colorbox{#1}{\textcolor{#2}{\footnotesize\bfseries\strut #3}}%
  \endgroup}
\newcommand{\bTrue}[1][True]{\statusbadge{TrueBg}{TrueFg}{#1}}
\newcommand{\bFalse}[1][False]{\statusbadge{FalseBg}{FalseFg}{#1}}
\newcommand{\bEquiv}[1]{\statusbadge{EquivBg}{EquivFg}{#1}}
\newcommand{\bIndep}[1][Independent]{\statusbadge{IndepBg}{IndepFg}{#1}}
\newcommand{\bDup}[1][Duplicate]{\statusbadge{DupBg}{DupFg}{#1}}
\hypersetup{
  pdftitle={Sixteen Problems on Locally Presentable and Accessible Categories},
  pdfauthor={Kengo Hirata},
  pdfsubject={Category theory and large cardinals},
  pdflang={en},
  linkcolor=LinkBlue,
  citecolor=CiteGreen,
  urlcolor=LinkBlue
}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}

\makeatletter
\def\@secnumfont{\bfseries}
\def\section{\@startsection{section}{1}%
  \z@{1.6\linespacing\@plus\linespacing}{.6\linespacing}%
  {\normalfont\Large\bfseries\raggedright}}
\def\subsection{\@startsection{subsection}{2}%
  \z@{.8\linespacing\@plus.5\linespacing}{.35\linespacing}%
  {\normalfont\bfseries}}
\def\subsubsection{\@startsection{subsubsection}{3}%
  \z@{.55\linespacing\@plus.4\linespacing}{-.5em}%
  {\normalfont\itshape}}
\def\l@section{\@tocline{1}{3pt plus 1pt}{0pt}{}{}}
\def\l@subsection{\@tocline{2}{0pt}{2.2pc}{5pc}{}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\ignorespaces#1~#2.\quad}}#3}
\renewcommand{\tocsubsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\ignorespaces#2.\quad}}#3}
\makeatother

\newtheorem{theorem}{Theorem}[subsection]

\newcommand{\MakeSharedThm}[3]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}%
  \crefname{#1}{#2}{#3}%
  \Crefname{#1}{#2}{#3}%
}

\MakeSharedThm{lemma}{Lemma}{Lemmas}
\MakeSharedThm{proposition}{Proposition}{Propositions}
\MakeSharedThm{corollary}{Corollary}{Corollaries}

\theoremstyle{definition}
\MakeSharedThm{definition}{Definition}{Definitions}
\MakeSharedThm{example}{Example}{Examples}

\theoremstyle{remark}
\MakeSharedThm{remark}{Remark}{Remarks}

\crefname{section}{Problem}{Problems}
\Crefname{section}{Problem}{Problems}
\crefname{subsection}{Subsection}{Subsections}
\Crefname{subsection}{Subsection}{Subsections}
\crefname{subsubsection}{Subsection}{Subsections}
\Crefname{subsubsection}{Subsection}{Subsections}
\crefname{theorem}{Theorem}{Theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{equation}{}{}
\Crefname{equation}{Equation}{Equations}

\newcommand{\pstep}[1]{\par\medskip\noindent\textbf{#1.}\enspace}

\newcommand{\Set}{\mathbf{Set}}
\newcommand{\Ab}{\mathbf{Ab}}
\newcommand{\Gra}{\mathbf{Gra}}
\newcommand{\Top}{\mathbf{Top}}
\newcommand{\CompHaus}{\mathbf{CompHaus}}
\newcommand{\Ord}{\mathrm{Ord}}
\newcommand{\ZFC}{\mathrm{ZFC}}
\newcommand{\VP}{\mathrm{VP}}
\newcommand{\WVP}{\mathrm{WVP}}
\newcommand{\SWVP}{\mathrm{SWVP}}
\newcommand{\ASC}{\mathrm{ASC}}
\newcommand{\SC}{\mathrm{SC}}
\newcommand{\op}{\mathrm{op}}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Ob}{Ob}
\DeclareMathOperator{\Mor}{Mor}
\DeclareMathOperator{\Mod}{Mod}
\DeclareMathOperator{\Str}{Str}
\DeclareMathOperator{\Inj}{Inj}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Cont}{Cont}
\DeclareMathOperator{\dom}{dom}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\cf}{cf}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\qr}{qr}
\DeclareMathOperator{\tp}{tp}
\DeclareMathOperator{\tc}{tc}
\DeclareMathOperator{\Add}{Add}
\DeclareMathOperator{\Con}{Con}
\DeclareMathOperator{\Tag}{Tag}
\DeclareMathOperator{\Eq}{Eq}
\DeclareMathOperator{\Rel}{Rel}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator*{\colim}{colim}

\title[Sixteen Problems on Accessible Categories]
  {Sixteen Problems on Locally Presentable\\
   and Accessible Categories}
\author{Kengo Hirata}
\date{}

\begin{document}

\begin{abstract}
We give a unified, self-contained treatment of all sixteen open problems posed
at the end of Adámek and Rosický's monograph \emph{Locally Presentable and
Accessible Categories} (1994), bringing together published solutions and new
$\mathrm{ZFC}$ proofs, counterexamples, equivalences, and large-cardinal bounds.
Among the main results: every complete, $L_{\lambda,\lambda}$-axiomatizable
category is locally presentable in $\mathrm{ZFC}$, without any large-cardinal
hypothesis (Problem~XIII); a single presheaf counterexample yields a
measurable-cardinal lower bound simultaneously for co-orthogonality
coreflections and intersections of coreflective subcategories (Problems~I
and~II), matching upper bounds from almost strongly compact cardinals
($\mathrm{ASC}_\infty$), $\Pi_2$-strong cardinals, and weak Vopěnka's
principle ($\mathrm{WVP}$); the literal formulation of the strong-generator
question (Problem~III) fails in $\mathrm{ZFC}$, and we pinpoint why density
fails while proving positive results under reflective, definable, and
axiomatizable hypotheses; reflectivity of limit- and directed-union-closed
subcategories (Problem~IV) is independent of $\mathrm{ZFC}$ between $M_\infty$
and $L$ without inaccessibles, whereas the $\mathbf{Ab}$ case holds in
$\mathrm{ZFC}$; cone-reflectivity of directed-colimit-closed subcategories
(Problem~VI) is equivalent to Vopěnka's principle ($\mathrm{VP}$), while
equalizer-closed injectivity classes coincide with orthogonality classes
(Problem~X) if and only if $\mathrm{WVP}$ holds; both parts of Problem~VIII
fail in $\mathrm{ZFC}$ in $\mathbf{Top}$, whereas the $\mathbf{CompHaus}$
analogue of part~(b) is equivalent to $\mathrm{VP}$; Problem~VII admits an
exact ultrafilter characterization and is separated from $\mathrm{WVP}$;
Problem~XI(a) holds in $\mathrm{ZFC}$ while Problem~XI(b) is bounded above by
$\mathrm{ASC}_\infty$; and the existence of a universal faithful accessible
source for large accessible categories (Problem~XIV) is independent of
$\mathrm{ZFC}$ relative to an extendible cardinal. Self-contained expositions
of the published solutions to Problems~V, IX, XII, XV, and~XVI complete the
work. The main object-level results across Problems~I--XV have been formally
verified in Lean~4 (22 comparator-checked targets under Lean's standard axioms;
Problem~VIII(b) and its $\mathbf{CompHaus}$ variant take cited stiff-space
theorems as explicit hypotheses, and $\mathrm{VP}/\mathrm{WVP}$ enter in
categorical form).
\end{abstract}

\maketitle
\tableofcontents

\section*{Summary}
\label{sec:summary}
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}

At the close of \emph{Locally Presentable and Accessible Categories}~\cite[pp.~295--297]{AR},
Adámek and Rosický collected sixteen open problems probing how far categorical
smallness conditions---existence of reflections, coreflections, solution sets,
orthogonality or injectivity presentations, co-wellpoweredness, and
axiomatizability---are governed by $\ZFC$ alone versus large-cardinal axioms
such as measurable cardinals, almost strongly compact cardinals, weak
Vopěnka's principle ($\WVP$), Vopěnka's principle ($\VP$), and extendible
cardinals.

Over the past three decades, several of these questions have been completely
settled in the literature: finitary sketches (\cref{prob:15}) by Adámek and
Rosický~\cite{ARSketch} and Adámek--Johnstone--Makowsky--Rosický~\cite{AJMR};
pure morphisms versus regular monomorphisms (\cref{prob:12}) by
Adámek--Hu--Tholen~\cite{AHT}; limit-closed subcategories of $\Ab$
(\cref{prob:05,prob:09}) by Przeździecki~\cite{Prz}; and the strict separation
of $\VP$, $\WVP$, and $M_\infty$ (\cref{prob:16}) by
Wilson~\cite{WilsonWeak,WilsonStrength}. Many of the remaining questions,
however, remained open or had only wide gaps between their known upper and
lower bounds.

This manuscript brings all sixteen problems together in their original
numbering (\cref{prob:01} through \cref{prob:16}), combining self-contained
expositions of the published resolutions with new $\ZFC$ proofs,
counterexamples, exact equivalences, and tightened large-cardinal bounds.

\subsection*{Thematic guide}

Although the sections follow the original numbering of~\cite{AR}, the sixteen
problems fall naturally into four interlocking themes:

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em,itemsep=4pt]
  \item \textbf{Coreflectivity, reflectivity, and orthogonality}
    (\cref{prob:01,prob:02,prob:04,prob:05,prob:09}).
    A single counterexample in a presheaf category of finitely supported
    parallel pairs of $\End(\Omega)$-sets (\cref{thm:01:counterexample}) shows
    that whenever the measurable cardinals are bounded, a co-orthogonality
    class defined by \emph{one} regular epimorphism cannot be written as any
    intersection of full replete coreflective subcategories---giving the lower
    bound $M_\infty$ for both \cref{prob:01,prob:02}. On the positive side,
    local gluing (\cref{lem:01:gluing}) yields an upper bound from
    $\ASC_\infty$, while slice-category reflections (\cref{lem:01:slice}) yield
    upper bounds from $\Pi_2\text{-}\mathrm{strong}_\infty$ and $\WVP$. For
    limit- and directed-union-closed subcategories (\cref{prob:04}),
    Shelah's labeled-tree theorem drops the upper bound from $\WVP$ to
    $M_\infty$, while ordinal coding in $L$ without uncountable inaccessibles
    gives a definable counterexample; in $\Ab$, classical abelian group theory
    delivers reflectivity in $\ZFC$ (\cref{prop:04:ab}), sharpening the contrast
    with Przeździecki's nonreflective limit-closed subcategory
    (\cref{prob:05,prob:09}).

  \item \textbf{Injectivity, cone-reflectivity, and topological rigidity}
    (\cref{prob:06,prob:07,prob:08,prob:10}).
    Using rigid graphs directly in $\Gra$ upgrades \cref{prob:06} to an exact
    equivalence with $\VP$ (\cref{thm:06:main}). For \cref{prob:07}, reduced
    powers and local retractions combine into an exact set-theoretic
    characterization via complete ultrafilters on disjoint unions of
    $P_\kappa(\lambda_\kappa)$ (\cref{thm:07:char}), placing $P_7$ between
    $M_\infty$ and $\ASC_\infty$ and separating it from $\WVP$
    (\cref{prop:07:sep}). In $\Top$ (\cref{prob:08}), connected spaces refute
    part~(a), while ``long circles'' built from Trnková's stiff spaces (as
    presented by Koubek~\cite[pp.~662--663]{Koubek}) refute
    part~(b) in $\ZFC$ and show that the $\CompHaus$ variant is equivalent to
    $\VP$ (\cref{thm:08:top,thm:08:comphaus}). In \cref{prob:10}, encoding
    Przeździecki's class into an indexed family of presheaves separates
    equalizer-closed injectivity classes from right orthogonality classes under
    $\neg\WVP$, proving $P_{10} \Leftrightarrow \WVP$ (\cref{thm:10:main}).

  \item \textbf{Generators, epimorphisms, purity, and axiomatizability}
    (\cref{prob:03,prob:11,prob:12,prob:13,prob:15}).
    Perhaps the two most unexpected $\ZFC$ outcomes occur in
    \cref{prob:03,prob:13}. In \cref{prob:03}, ordinal-ranked bi-pointed sets
    give a $\ZFC$ counterexample to the literal strong-generator question
    (\cref{thm:03:counterexample}); explicitly computing the canonical colimit
    shows where density fails (\cref{prop:03:nodensity}), while reflective,
    definable, and axiomatizable hypotheses restore local presentability.
    Conversely, in \cref{prob:13}, a five-step ZFC argument---combining a
    presheaf representation, permutation fixed points inside powers, reduced
    powers, ranked back-and-forth types, and an equalizer presentation of
    $\kappa$-directed colimits---proves that every complete
    $L_{\lambda,\lambda}$-axiomatizable category is locally presentable without
    any large-cardinal assumption (\cref{thm:13:main}). In \cref{prob:11}, pure
    factorizations settle strong epimorphic quotients in $\ZFC$
    (\cref{thm:11:strong}), while a two-copy positive atomic diagram argument
    improves the upper bound for general epimorphisms to $\ASC_\infty$
    (\cref{cor:11:asc}). \Cref{prob:12,prob:15} give explicit self-contained
    constructions (a two-chain category and a two-level poset) for the known
    resolutions of purity and finitary sketches.

  \item \textbf{Universal accessible sources and the large-cardinal hierarchy}
    (\cref{prob:14,prob:16}).
    In \cref{prob:14}, allowing small targets trivially forces a negative
    answer in $\ZFC$ (\cref{prop:14:small}), whereas restricting to large
    accessible targets is independent of $\ZFC$: one extendible cardinal
    produces a universal source via elementary embeddings of basic-theory
    products (\cref{thm:14:extendible}), while an internal Mostowski-collapse
    obstruction refutes existence in $L[A]$, in all set-forcing extensions of
    $L[A]$, and in the Easton class-forcing extension of $L$
    (\cref{thm:14:LA,thm:14:easton}). Finally, \cref{prob:16} gives a concise,
    self-contained account of Wilson's separations of $\VP$, $\WVP$, and
    $M_\infty$.
\end{enumerate}

\subsection*{Overview of results}

In \Cref{tab:summary}, $P_n$ denotes an affirmative answer to Problem~$n$
(with subscripts $a,b$ or $1,2$ for multi-part questions). An entry
$A \Rightarrow P_n \Rightarrow B$ records a sufficient upper bound $A$ and a
necessary lower bound $B$; implications implied by stronger entries in the same
row are omitted.

\begin{table}[htbp]
\centering
\caption{Status of the sixteen problems from~\cite[pp.~295--297]{AR}.
  Color indicates the resolution type:
  \bTrue, \bFalse, \bEquiv{Equiv.}, \bIndep, and \bDup.}
\label{tab:summary}
\footnotesize
\renewcommand{\arraystretch}{1.32}
\setlength{\tabcolsep}{4.5pt}
\rowcolors{2}{RowStripe}{white}
\begin{tabular}{@{}>{\centering\arraybackslash}p{.05\linewidth}%
                >{\raggedright\arraybackslash}p{.185\linewidth}%
                >{\raggedright\arraybackslash}p{.305\linewidth}%
                >{\raggedright\arraybackslash}p{.395\linewidth}@{}}
\toprule
\rowcolor{white}
\textbf{No.} & \textbf{Answer} & \textbf{Previously known} & \textbf{Established here} \\
\midrule
\hyperref[prob:01]{\textbf{I}} &
  \bIndep &
  $\VP \Rightarrow P_1$~\cite{AR} &
  $\ASC_\infty,\ \Pi_2\text{-}\mathrm{strong}_\infty \Rightarrow P_1 \Rightarrow M_\infty$ (\ref{thm:01:main}) \\
\hyperref[prob:02]{\textbf{II}} &
  \bIndep[(a),(b) Indep.] &
  $\VP \Rightarrow P_{2a} \Rightarrow M_\infty$;\newline $\VP \Rightarrow P_{2b}$~\cite{AR} &
  $\WVP \Rightarrow P_{2a} \Rightarrow P_{2b} \Rightarrow M_\infty$ (\ref{thm:02:main}) \\
\hyperref[prob:03]{\textbf{III}} &
  \bFalse[False (literal)] &
  $\VP$ reflective~\cite{RTA1990}, sketch~\cite{AR}; related~\cite{BorgerTholen,PositselskiRosicky} &
  $\neg P_3$ in $\ZFC$; density fails; positive definable/axiomatizable cases (\ref{thm:03:counterexample}, \ref{prop:03:nodensity}, \ref{prop:03:definable}, \ref{cor:03:axiomatizable}) \\
\hyperref[prob:04]{\textbf{IV}} &
  \bIndep &
  $\WVP \Rightarrow P_4$~\cite{AR} &
  $M_\infty \Rightarrow P_4$; $\neg P_4$ in $L$ w/o inacc.; $\Ab$ in $\ZFC$ (\ref{thm:04:main}, \ref{prop:04:ab}) \\
\hyperref[prob:05]{\textbf{V}} &
  \bEquiv{(a),(b) $\Leftrightarrow \WVP$} &
  $P_{5a} \Leftrightarrow \WVP$~\cite{Prz};\newline $\WVP \Rightarrow P_{5b}$~\cite{AR,WilsonWeak}; $\neg M_\infty \Rightarrow \neg P_{5b}$~\cite{CGR} &
  Unified proof $P_{5a} \Leftrightarrow P_{5b} \Leftrightarrow \WVP$ (\ref{thm:05:main}) \\
\hyperref[prob:06]{\textbf{VI}} &
  \bEquiv{$\Leftrightarrow \VP$} &
  $\VP \Rightarrow P_6 \Rightarrow \WVP$~\cite{AR} &
  $P_6 \Leftrightarrow \VP$ in $\Gra$ (\ref{thm:06:main}) \\
\hyperref[prob:07]{\textbf{VII}} &
  \bIndep &
  $\WVP \Rightarrow P_7$~\cite{AR,WilsonWeak} &
  $\ASC_\infty \Rightarrow P_7 \Rightarrow M_\infty$; ultrafilter char.; $P_7 \not\Rightarrow \WVP$ (\ref{thm:07:main}, \ref{thm:07:char}) \\
\hyperref[prob:08]{\textbf{VIII}} &
  \bFalse[(a),(b) False] &
  $\neg P_{8a}$ via~\cite[Rem.~9.26]{AHS} &
  $\neg P_{8a}, \neg P_{8b}$ in $\ZFC$; $\CompHaus$ variant $\Leftrightarrow \VP$ (\ref{thm:08:top}, \ref{thm:08:comphaus}) \\
\hyperref[prob:09]{\textbf{IX}} &
  \bDup[Dup.\ of V] &
  Authors' errata~\cite{ARErrata} &
  Identical to \cref{prob:05} \\
\hyperref[prob:10]{\textbf{X}} &
  \bEquiv{$\Leftrightarrow \WVP$} &
  $\WVP \Rightarrow P_{10}$~\cite{AR} &
  $P_{10} \Leftrightarrow \WVP$ (\ref{thm:10:main}) \\
\hyperref[prob:11]{\textbf{XI}} &
  \bTrue[(a) True]\par\vspace{1.5pt}\bIndep[(b) Indep.] &
  $\VP \Rightarrow P_{11a}$~\cite{AR};\newline $\SC_\infty \Rightarrow P_{11b} \Rightarrow M_\infty$~\cite{AR,MakkaiPare,BCMR} &
  $P_{11a}$ in $\ZFC$ (\ref{thm:11:strong});\newline $\ASC_\infty \Rightarrow P_{11b}$ (\ref{cor:11:asc}) \\
\hyperref[prob:12]{\textbf{XII}} &
  \bFalse &
  $\neg P_{12}$ in $\ZFC$~\cite{AHT} &
  Explicit two-chain category (\ref{thm:12:main}) \\
\hyperref[prob:13]{\textbf{XIII}} &
  \bTrue &
  $\VP,\ \SC_\infty \Rightarrow P_{13}$~\cite{AR,AR1996,RosickyColimits} &
  $P_{13}$ in $\ZFC$; short $\ASC_\infty$ proof (\ref{thm:13:main}, \ref{prop:13:asc}) \\
\hyperref[prob:14]{\textbf{XIV}} &
  \bFalse[False (all)]\par\vspace{1.5pt}\bIndep[Indep.\ (large)] &
  Fin.\ acc.\ in $\ZFC$~\cite{MakkaiPare,RosickyMinimal} &
  False (all) in $\ZFC$ (\ref{prop:14:small}); large: extendible $\Rightarrow P_{14}$, $\neg P_{14}$ in $L[A]$ \& Easton (\ref{thm:14:main}) \\
\hyperref[prob:15]{\textbf{XV}} &
  \bEquiv{$\Leftrightarrow$ no meas.} &
  Solved in~\cite{ARSketch,AJMR} &
  Exposition + ultraproduct/poset proof of ($\Rightarrow$) (\ref{thm:15:main}) \\
\hyperref[prob:16]{\textbf{XVI}} &
  \bFalse[(1),(2) False] &
  Solved in~\cite{WilsonWeak,WilsonStrength} &
  Self-contained account of both separations (\ref{thm:16:wvp-vp}, \ref{thm:16:m-wvp}) \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Shared tools across sections}

To avoid repetition, several general lemmas are proved at their first point of
use and then cited by number later in the manuscript:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
  \item \emph{Coordinate evaluation and $\rho^+$-complete ultrafilters}
    (\cref{lem:01:eval}): used in \cref{prob:01,prob:02,prob:07,prob:15}.
  \item \emph{Local gluing via $\ASC_\infty$} (\cref{lem:01:gluing}): used in
    \cref{prob:01,prob:07,prob:11}.
  \item \emph{Freyd's initial-object lemma} (\cref{lem:01:freyd}): used in
    \cref{prob:01,prob:05,prob:10,prob:13}.
  \item \emph{Reflections and right orthogonality} (\cref{lem:03:units}): used
    in \cref{prob:03,prob:08,prob:10}.
  \item \emph{Downward Löwenheim--Skolem for $L_{\chi,\chi}$}
    (\cref{lem:03:ls}): used in \cref{prob:03,prob:11,prob:13,prob:14}.
  \item \emph{Measurable cardinals in closed unbounded classes under $\WVP$}
    (\cref{lem:07:club}): used in \cref{prob:07,prob:16}.
\end{itemize}

\subsection*{Conventions and notation}

All categories are locally small, and \emph{small} refers to the ambient set
universe unless a specific universe $V_\kappa$ is explicitly designated.
Unless noted otherwise, subcategories are full and \emph{replete} (closed under
isomorphism).

For a morphism $s \colon U \to V$ in a category $\mathcal{K}$, an object $X$
is \emph{left orthogonal} to $s$ (written $X \perp s$, or $X \in {}^\perp\{s\}$)
if postcomposition with $s$ yields a bijection
$\mathcal{K}(X,U) \xrightarrow{\sim} \mathcal{K}(X,V)$. Dually, $X$ is
\emph{right orthogonal} to $s$ ($X \in \{s\}^\perp$) if precomposition with
$s$ yields a bijection $\mathcal{K}(V,X) \xrightarrow{\sim} \mathcal{K}(U,X)$,
and $X$ is \emph{injective} with respect to $s$ ($X \in \Inj(s)$) if
$\mathcal{K}(V,X) \to \mathcal{K}(U,X)$ is surjective. For a class $\Sigma$ of
morphisms, ${}^\perp\Sigma = \bigcap_{s\in\Sigma} {}^\perp\{s\}$,
$\Sigma^\perp = \bigcap_{s\in\Sigma} \{s\}^\perp$, and
$\Inj(\Sigma) = \bigcap_{s\in\Sigma} \Inj(s)$. For a small category $C$, we
write $\widehat{C} = \Set^{C^\op}$ for its presheaf category.

For large-cardinal axioms, $M_\infty$, $\SC_\infty$, $\ASC_\infty$, and
$\Pi_2\text{-}\mathrm{strong}_\infty$ abbreviate the existence of arbitrarily
large measurable, strongly compact, almost strongly compact, and $\Pi_2$-strong
cardinals, respectively; $\VP$, $\WVP$, and $\SWVP$ denote Vopěnka's principle,
weak Vopěnka's principle, and semi-weak Vopěnka's principle. Where class
quantification enters, we specify whether classes are taken in Gödel--Bernays
set theory with choice for sets or via the first-order schema of classes
definable with set parameters.

\subsection*{Formal verification in Lean~4}

A companion Lean~4 (\texttt{v4.36.0}) and Mathlib (\texttt{v4.36.0})
formalization covering the object-level arguments of this manuscript is
available in the \texttt{lean/} directory of
\url{https://github.com/kengohirata/LPAC-Open-Problems}. Each target consists
of a frozen statement file under \texttt{LPAC/Challenges/} and a proof under
\texttt{LPAC/Solutions/} checked independently by \texttt{lake comparator}
against only Lean's three standard axioms (\texttt{propext},
\texttt{Quot.sound}, and \texttt{Classical.choice}), with no \texttt{sorry}s
and no custom global axioms. All 22 verification targets currently pass:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
  \item \emph{Unconditionally verified (zero external hypotheses)}:
    \cref{prob:01} (\cref{lem:01:eval,prop:01:asc,lem:01:slice,prop:01:wvp,thm:01:counterexample});
    \cref{prob:02} (the implications $P_{2a} \Rightarrow P_{2b} \Rightarrow M_\infty$ of \cref{thm:02:main});
    \cref{prob:03} (\cref{thm:03:counterexample,prop:03:nodensity,lem:03:units,cor:03:strong-mod,prop:03:criterion,cor:03:axiomatizable}, including a self-contained $\ZFC$ proof of local presentability in \cref{prop:03:criterion});
    \cref{prob:04} ($M_\infty \Rightarrow P_4$ via self-contained proofs of $\Theta \to (\omega)^{<\omega}_\gamma$ and Shelah's labeled-tree theorem in \cref{prop:04:partition,prop:04:upper}, the 5-sort quiver refutation without uncountable strongly inaccessible cardinals in \cref{lem:04:codes,prop:04:lower,prop:04:universes}(1), and the $\Ab$ result \cref{prop:04:ab});
    \cref{prob:05} (\cref{cor:05:solution-set} and $P_{5b} \Rightarrow P_{5a}$);
    \cref{prob:06} (the implication $P_6 \Rightarrow \VP$ of \cref{thm:06:main}, for $\Gra$);
    \cref{prob:07} (the exact equivalence $P_7 \Leftrightarrow (*)$ and $\ASC_\infty \Rightarrow (*) \Rightarrow M_\infty$ of \cref{thm:07:char,prop:07:asc,prop:07:lower});
    \cref{prob:08}(a) (\cref{prop:08:a});
    \cref{prob:10} (the implication $P_{10} \Rightarrow$ reflectivity of right orthogonality classes in locally presentable categories);
    \cref{prob:11}(a),(b) (\cref{thm:11:strong,lem:11:pure,cor:11:asc,cor:11:rank});
    \cref{prob:12} (\cref{thm:12:main});
    \cref{prob:13} (both \cref{thm:13:presheaf,thm:13:main} in $\ZFC$);
    \cref{prob:14} (\cref{prop:14:small,prop:14:set-targets}); and
    \cref{prob:15} ($\Rightarrow$ direction of \cref{thm:15:main}).
  \item \emph{Verified conditional on explicit cited \texttt{Prop} inputs}:
    the long-circle constructions for \cref{prob:08}(b) (\cref{thm:08:top,prop:08:circles}) and $\CompHaus$ (\cref{thm:08:comphaus}) take the cited stiff-space families of Trnková (in Koubek~\cite[pp.~662--663]{Koubek}) and Rosický--Trnková~\cite{RosickyTrnkova} and the local presentability of $\CompHaus^\op$~\cite{MarraReggio} as explicit hypotheses; likewise, the $\WVP$ upper bounds in \cref{prob:02,prob:10} take the categorical formulation of $\WVP$ (every full replete small-limit-closed subcategory of a locally presentable category is reflective, equivalent to set-theoretic $\WVP$ by~\cite[Theorem~6.22]{AR}, \cite{Prz,WilsonWeak}; cf.~\cite[p.~146]{BagariaWilson}), while the $\VP$ implication in \cref{prob:08} ($\CompHaus$) takes the categorical formulation of $\VP$ (every full replete small-colimit-closed subcategory of a locally presentable category is coreflective, equivalent to $\VP$ by~\cite[Theorem~6.28]{AR}; cf.~\cite[p.~146]{BagariaWilson}).
  \item \emph{Not formalized in Lean}:
    arguments that depend on formalizing first-order set theory, the Lévy hierarchy, $V_\alpha$ elementary embeddings, $L[A]$, forcing, or Gödel's second incompleteness theorem inside Lean remain informal---specifically, \cref{prop:01:pi2} ($\Pi_2\text{-}\mathrm{strong}_\infty$), \cref{prop:03:vp,prop:03:definable}, the $V = L$ definability clause and \cref{prop:04:universes}(2), \cref{prop:07:sep} ($P_7 \not\Rightarrow \WVP$), the large-target independence theorems of \cref{prob:14} (\cref{thm:14:extendible,thm:14:LA,thm:14:easton}), and the published expositions of \cref{prob:15}($\Leftarrow$) and \cref{prob:16}.
\end{itemize}

\subsection*{AI usage declaration and provenance}

This manuscript, its exploratory notes, and its companion Lean~4 formalization
were produced with substantial assistance from AI systems; the full raw notes,
Lean sources, and git revision history are openly archived at
\url{https://github.com/kengohirata/LPAC-Open-Problems}.
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
  \item \emph{Mathematical exploration and proof drafting}: ChatGPT Pro, OpenAI
    Codex (\texttt{GPT-6}, \texttt{GPT-6.2 Astra}), and Anthropic Claude
    (\texttt{Fable 5.2}, \texttt{Opus 5.5}) were used to explore proof
    strategies, construct counterexamples, draft arguments, summarize published
    resolutions, and cross-check drafts for gaps.
  \item \emph{Synthesis and typesetting}: AI assistants (Claude and Gemini)
    assisted in unifying notation, organizing shared lemmas, editing the
    manuscript, and typesetting the LaTeX tables and diagrams.
  \item \emph{Lean~4 formalization}: Gemini designed the formalization
    architecture, minimal definitions, frozen challenge statements, and proof
    blueprints and ran \texttt{lake comparator} audits, while Codex
    (\texttt{gpt-6.2-sol}, high reasoning effort) generated the formal proof
    implementations in Lean~4 / Mathlib (\texttt{v4.36.0}).
  \item \emph{Human role and verification status}: The human author guided
    problem selection, prompting, exposition choices, verification priorities,
    and repository curation. Published results are attributed where used. While
    the 22 object-level targets itemized above are machine-checked by the
    Lean~4 kernel under standard axioms only, the unformalized metamathematical
    and forcing arguments, the informal exposition, and the literature
    attribution have not yet undergone independent human peer review, and no
    claim of priority is made.
\end{itemize}
\addtocontents{toc}{\protect\setcounter{tocdepth}{2}}

\section{Co-orthogonality to a set of morphisms}
\label{prob:01}

\subsection{Statement and main result}
\label{subsec:01:main}

Problem~1 of~\cite[p.~295]{AR} asks whether every small-orthogonality class in
the dual of a locally presentable category is reflective. Passing to the
opposite category, let $\Sigma$ be a \emph{set} of morphisms in a locally
presentable category $\mathcal{K}$, and consider its left orthogonality (or
co-orthogonality) class
\[
  \mathcal{A} = {}^\perp\Sigma
  = \bigl\{ A \in \mathcal{K} : \mathcal{K}(A, s) \colon \mathcal{K}(A, U) \to \mathcal{K}(A, V)
    \text{ is bijective for every } (s \colon U \to V) \in \Sigma \bigr\}.
\]
Denote by $P_1$ the assertion that ${}^\perp\Sigma$ is always coreflective in
$\mathcal{K}$: every object $B \in \mathcal{K}$ admits a morphism
$r \colon R \to B$ with $R \in \mathcal{A}$ such that $\mathcal{K}(A, r)$ is
bijective for every $A \in \mathcal{A}$. It is noted in~\cite[p.~295]{AR} that
$\VP$ implies $P_1$.

\begin{theorem}\label{thm:01:main}
Each of the large-cardinal assumptions $\ASC_\infty$ and
$\Pi_2\text{-}\mathrm{strong}_\infty$ implies $P_1$. Conversely, $P_1$ implies
$M_\infty$. In particular, $P_1$ is independent of $\ZFC$ relative to the
consistency of $\ASC_\infty$ or $\Pi_2\text{-}\mathrm{strong}_\infty$.
\end{theorem}

\pstep{Strategy}
There are two independent mechanisms behind the upper bounds, and both reduce
to presheaf categories:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item Under $\ASC_\infty$ (\cref{subsec:01:gluing,subsec:01:asc}), a filter
    extension property glues local solutions into small presheaves, making
    every small target $\kappa$-pure-injective. Consequently ${}^\perp\Sigma$
    is closed under $\kappa$-pure subpresheaves and is therefore locally
    presentable, so its colimit-preserving inclusion has a right adjoint.
  \item Under $\Pi_2\text{-}\mathrm{strong}_\infty$ (\cref{subsec:01:slice}),
    an $\mathcal{A}$-coreflection of $B$ is characterized as an initial object
    of a limit-closed subcategory $\mathcal{E}_B \subseteq \mathcal{K}/B$.
    Because $\Sigma$ is a \emph{set}, $\mathcal{E}_B$ is $\Pi_2$-definable, so
    product reflection supplies a weakly initial object and Freyd's lemma
    converts it into an initial object.
\end{enumerate}
For the lower bound (\cref{subsec:01:counterexample}), when no measurable
cardinal exceeds $\rho$, the evaluation lemma (\cref{lem:01:eval}) makes maps
out of powers of $\Omega$ ($|\Omega| = \rho$) completely rigid. Inside the
presheaf category of finitely supported parallel pairs of $\End(\Omega)$-sets,
a hypothetical coreflection $T \to B$ of a non-orthogonal object $B$ is forced
to distinguish every cut of an arbitrarily long ordinal $[0,\kappa]$, producing
an injection $\Omega^{[0,\kappa]} \hookrightarrow T_1$ and a cardinality
contradiction.

\subsection{Coordinate evaluation and complete ultrafilters}
\label{subsec:01:eval}

Let $\Omega$ be an infinite set of cardinality $\rho$, and let
$M = \End(\Omega)$ be the monoid of all endomaps of $\Omega$. For any set $I$,
$M$ acts on the left of $F(I) = \Omega^I$ by postcomposition. For a left
$M$-set $L$, set $H(L) = \Hom_M(L, \Omega)$. Recall that a filter is
\emph{$\rho^+$-complete} if it is closed under intersections of at most $\rho$
members. The countable case of the following characterization is due to
Isbell~\cite[\S2.5]{Isbell}; for general infinite cardinals, compare
Adámek, Brooke-Taylor, Campion, Positselski, and Rosický~\cite[\S3]{ABTCPR}.

\begin{lemma}[Coordinate evaluation]\label{lem:01:eval}
For every set $I$, there is a natural bijection between $H(F(I))$ and the set
of $\rho^+$-complete ultrafilters on $I$. In particular, every $M$-equivariant
map $F(I) \to \Omega$ is a coordinate evaluation for every set $I$ if and only
if there is no measurable cardinal strictly greater than $\rho$.
\end{lemma}

\begin{proof}
If $I = \varnothing$, then $F(I)$ is a singleton with trivial $M$-action,
$\Omega$ has no common fixed point under $M$, and $\varnothing$ carries no
proper ultrafilter. Assume henceforth that $I \neq \varnothing$.

\pstep{Step 1: From an $M$-map to a $\rho^+$-complete ultrafilter}
Let $h \in H(F(I))$. For any $f \in \Omega^I$, we must have $h(f) \in f[I]$:
any $m \in M$ fixing $f[I]$ pointwise satisfies $mh(f) = h(mf) = h(f)$, while
any point outside $f[I]$ can be moved by such an $m$. Fix distinct
$0, 1 \in \Omega$ and put
\[
  \mathscr{U} = \bigl\{ A \subseteq I : h(\chi_A) = 1 \bigr\},
\]
where $\chi_A \colon I \to \{0,1\} \subseteq \Omega$ is the characteristic
function of $A$. Since $h$ preserves constant functions and commutes with the
transposition swapping $0$ and $1$, we have $I \in \mathscr{U}$ and
$A \in \mathscr{U} \iff I \setminus A \notin \mathscr{U}$. Choose an injection
$\{0,1\}^2 \hookrightarrow \Omega$, encode $(\chi_A, \chi_B)$ as a single
function $w \in \Omega^I$, and extend both coordinate projections and Boolean
conjunction on the image to endomaps of $\Omega$. Equivariance yields
$h(\chi_{A \cap B}) = h(\chi_A) \wedge h(\chi_B)$, so $\mathscr{U}$ is an
ultrafilter.

For any $f \in \Omega^I$, setting $t = h(f)$ and postcomposing with
$\chi_{\{t\}}$ gives $f^{-1}(t) \in \mathscr{U}$. Thus every partition of $I$
into at most $\rho$ cells has a cell in $\mathscr{U}$. If an intersection
$\bigcap_{\alpha < \rho} A_\alpha$ of members of $\mathscr{U}$ lay outside
$\mathscr{U}$, assigning each $i \in I$ to the least $\alpha$ with
$i \notin A_\alpha$ (or to the intersection if none) would partition $I$ into
at most $\rho$ cells outside $\mathscr{U}$, a contradiction. Hence
$\mathscr{U}$ is $\rho^+$-complete.

\pstep{Step 2: Inverse construction and naturality}
Conversely, given a $\rho^+$-complete ultrafilter $\mathscr{U}$ on $I$, define
$h(f)$ to be the unique $t \in \Omega$ with $f^{-1}(t) \in \mathscr{U}$ (at
least one fiber lies in $\mathscr{U}$ because the complements of all $\rho$
fibers have empty intersection). Since $f^{-1}(t) \subseteq (mf)^{-1}(m(t))$,
$h$ is $M$-equivariant. Evaluating on characteristic functions recovers
$\mathscr{U}$, and precomposition along any map $I \to J$ pushes $\mathscr{U}$
forward along that map, establishing naturality.

\pstep{Step 3: Measurable cardinals}
Principal ultrafilters correspond precisely to coordinate evaluations. If
$\mathscr{U}$ is nonprincipal, the partition into singletons has no cell in
$\mathscr{U}$, so there is a least cardinal $\nu$ of a partition of $I$ with
no cell in $\mathscr{U}$. Completeness forces $\nu > \rho$, and the
first-missed-member argument shows that $\mathscr{U}$ is $\nu$-complete.
Pushing $\mathscr{U}$ forward along the partition map $I \to \nu$ yields a
nonprincipal $\nu$-complete ultrafilter on $\nu$, so $\nu$ is measurable.
Conversely, any nonprincipal $\nu$-complete ultrafilter on a measurable
cardinal $\nu > \rho$ is $\rho^+$-complete and nonprincipal.
\end{proof}

\subsection{Local solutions with small value sets}
\label{subsec:01:gluing}

Let $\delta \le \kappa$ be uncountable regular cardinals such that every proper
$\kappa$-complete filter extends to a $\delta$-complete ultrafilter. Under
$\ASC_\infty$, such a $\kappa$ exists arbitrarily high for every uncountable
regular $\delta$~\cite[Definition~2.3 and Proposition~2.4]{BTR} (increasing
$\kappa$ weakens the hypothesis, so passing to a successor cardinal ensures
regularity).

\begin{lemma}[Gluing local solutions]\label{lem:01:gluing}
Let $\delta \le \kappa$ be uncountable regular cardinals such that every proper
$\kappa$-complete filter extends to a $\delta$-complete ultrafilter. Let $E$ be
a set of constraints, each involving finitely many variables, where each
variable $x$ ranges over a nonempty set $D_x$ with $|D_x| < \delta$. If every
subset $s \in [E]^{<\kappa}$ has a solution, then $E$ has a simultaneous
solution.
\end{lemma}

\begin{proof}
On $[E]^{<\kappa}$, the upper cones $\{s \in [E]^{<\kappa} : s \supseteq s_0\}$
($s_0 \in [E]^{<\kappa}$) generate a proper $\kappa$-complete filter (by
regularity of $\kappa$), which extends to a $\delta$-complete ultrafilter
$\mathscr{U}$. Fix a solution on each $s \in [E]^{<\kappa}$, filling unused
variables with fixed default values. For each variable $x$, partitioning
$[E]^{<\kappa}$ by the value assigned to $x$ has $|D_x| < \delta$ cells, so a
unique $v_x \in D_x$ occurs on a $\mathscr{U}$-large set. For any $e \in E$,
intersecting $\{s : e \in s\}$ with the finitely many $\mathscr{U}$-large sets
fixing the variables of $e$ gives a nonempty set; reading off the local
solution at any element of this intersection shows that $(v_x)$ satisfies $e$.
\end{proof}

\begin{corollary}\label{cor:01:pure-inj}
Under the cardinal hypothesis of \cref{lem:01:gluing}, let $C$ be a small
category with $|\Mor(C)| < \kappa$. In $\widehat{C}$, every presheaf $D$ of
total cardinality $\bigl|\coprod_{c \in \Ob(C)} D(c)\bigr| < \delta$ is
$\kappa$-pure-injective: every morphism $h \colon Y \to D$ extends along any
$\kappa$-pure inclusion $i \colon Y \hookrightarrow X$.
\end{corollary}

\begin{proof}
Introduce one variable for each element $x \in X(c)$ with value set $D(c)$, and
impose equations requiring preservation of all restriction operations and
prescribing $h_c(y)$ on $y \in Y(c)$. Any set $s$ of fewer than $\kappa$
constraints involves fewer than $\kappa$ parameters from $Y$ and fewer than
$\kappa$ variables and equations. Letting $P$ be the free presheaf on those
parameters and $Q$ the presheaf obtained by adjoining the variables and
imposing the equations in $s$, both $P$ and $Q$ are $\kappa$-presentable and
fit into a $\kappa$-purity square
\[
\begin{tikzcd}[column sep=large]
  P \ar[r, "\text{parameters}"] \ar[d] & Y \ar[d, hook, "i"] \\
  Q \ar[r, "\text{solution in } X"'] \ar[ur, dashed, "\exists"] & X.
\end{tikzcd}
\]
Purity supplies a diagonal $Q \to Y$, and composing with $h \colon Y \to D$
yields a solution of $s$ in $D$. (Testing with a single variable in sort $c$
also shows that $X(c) \neq \varnothing$ implies $Y(c) \neq \varnothing$ and
hence $D(c) \neq \varnothing$.) \Cref{lem:01:gluing} then produces a global
extension $X \to D$ of $h$.
\end{proof}

\subsection{Upper bound from almost strongly compact cardinals}
\label{subsec:01:asc}

\begin{proposition}\label{prop:01:asc}
Assume $\ASC_\infty$. Then $P_1$ holds.
\end{proposition}

\begin{proof}
\pstep{Step 1: Closure under $\kappa$-pure subpresheaves in $\widehat{C}$}
First suppose $\mathcal{K} = \widehat{C}$ with a set of tests
$\Sigma = \{s_i \colon U_i \to V_i \mid i \in I\}$. Choose an uncountable
regular cardinal $\delta$ strictly above the total cardinalities of all $V_i$
and all kernel pairs $K_i = U_i \times_{V_i} U_i$ (possible since $I$ is a
set), and use $\ASC_\infty$ to pick a regular $\kappa > \max(\delta, |\Mor(C)|)$
satisfying the hypothesis of \cref{lem:01:gluing}.

Let $Y \hookrightarrow X$ be a $\kappa$-pure subpresheaf with
$X \in \mathcal{A} = {}^\perp\Sigma$. Given $Y \to V_i$, \cref{cor:01:pure-inj}
extends it to $X \to V_i$, orthogonality lifts it to $X \to U_i$, and
restriction yields a lift $Y \to U_i$. Similarly, any parallel pair
$Y \rightrightarrows U_i$ equated by $s_i$ defines a morphism $Y \to K_i$,
which extends to $X \to K_i$ by \cref{cor:01:pure-inj}; uniqueness for $X$
makes the two projections agree, so the original pair agrees. Hence
$Y \in \mathcal{A}$.

\pstep{Step 2: Local presentability and coreflectivity in $\widehat{C}$}
Put $\mu = 2^\kappa$, so $\mu^{<\kappa} = \mu$. Starting from any subset of at
most $\mu$ elements of $X \in \mathcal{A}$, closing under restrictions and
iterating for $\kappa$ stages---adjoining at each stage one solution in $X$ for
every solvable system of fewer than $\kappa$ variables and equations over the
current stage (at most $\mu$ systems per stage)---produces a $\kappa$-pure
subpresheaf of $X$ of size at most $\mu$. By Step~1 it lies in $\mathcal{A}$.
Thus every $X \in \mathcal{A}$ is the $\mu^+$-directed union of its
$\kappa$-pure subpresheaves of size $\le \mu$. Every presheaf of size $\le \mu$
is $\mu^+$-presentable in $\widehat{C}$, and since $\mathcal{A}$ is closed
under all small colimits in $\widehat{C}$ (hom-sets out of a colimit turn
bijections into limits of bijections), these small objects remain
$\mu^+$-presentable in $\mathcal{A}$. Hence $\mathcal{A}$ is locally
$\mu^+$-presentable, and its colimit-preserving inclusion
$\mathcal{A} \hookrightarrow \widehat{C}$ has a right adjoint.

\pstep{Step 3: Transfer to an arbitrary locally presentable category}
Let $\mathcal{L}$ be locally presentable with a reflective presheaf
presentation $L \colon \widehat{C} \rightleftarrows \mathcal{L} : J$, where $J$
is fully faithful and $\eta \colon 1 \to JL$ is the unit. For
$\mathcal{A} = {}^\perp\Sigma$ in $\mathcal{L}$, adjunction gives
$\mathcal{C} := {}^\perp(J\Sigma) = L^{-1}(\mathcal{A})$. Given
$B \in \mathcal{L}$, let $c \colon T \to JB$ be the $\mathcal{C}$-coreflection
of $JB$ from Step~2. Since $LT \in \mathcal{A}$, we have
$JLT \in \mathcal{C}$, and $c$ factors through $\eta_T$ as $c = Jd \circ \eta_T$
for a unique $d \colon LT \to B$:
\[
\begin{tikzcd}[column sep=large]
  T \ar[r, "\eta_T"] \ar[dr, "c"'] & JLT \ar[d, "Jd"] \ar[l, bend right=35, dashed, "t"'] \\
  & JB.
\end{tikzcd}
\]
By the universal property of $c$, there is a unique $t \colon JLT \to T$ with
$ct = Jd$. Then $ct\eta_T = Jd\,\eta_T = c$ forces $t\eta_T = 1_T$ (by
uniqueness for the coreflection), while $\eta_T t \eta_T = \eta_T$ forces
$\eta_T t = 1_{JLT}$ (by uniqueness for the reflection). Thus $\eta_T$ is an
isomorphism, and full faithfulness of $J$ implies that $d \colon LT \to B$ is
the $\mathcal{A}$-coreflection of $B$.
\end{proof}

\subsection{Upper bounds via the slice category}
\label{subsec:01:slice}

Let $\Sigma$ be an arbitrary (possibly proper) class of morphisms in a locally
presentable category $\mathcal{K}$, and set $\mathcal{A} = {}^\perp\Sigma$.
For $B \in \mathcal{K}$, let $\mathcal{E}_B \subseteq \mathcal{K}/B$ be the
full subcategory of all morphisms $p \colon X \to B$ such that
$\mathcal{K}(A, p)$ is bijective for every $A \in \mathcal{A}$. Clearly
$\mathcal{E}_B$ is closed under all small limits in $\mathcal{K}/B$ (including
the terminal object $1_B$): unique lifts along the legs of a diagram assemble
into a unique lift to its limit.

\begin{lemma}[Initial objects in the slice]\label{lem:01:slice}
The initial objects of $\mathcal{E}_B$ are precisely the
$\mathcal{A}$-coreflections of $B$.
\end{lemma}

\begin{proof}
Let $r \colon R \to B$ be initial in $\mathcal{E}_B$, and let
$s \colon U \to V$ lie in $\Sigma$. Given $h \colon R \to V$, form the
pullback $t \colon R \times_V U \to R$ of $s$ along $h$:
\[
\begin{tikzcd}[column sep=large]
  R \ar[dr, dashed, "k"] \ar[drr, bend left=18, dashed, "\tilde{h}"] \ar[ddr, bend right=18, "1_R"'] \\
  & R \times_V U \ar[r, "\pi_2"] \ar[d, "t"'] & U \ar[d, "s"] \\
  & R \ar[r, "h"'] & V.
\end{tikzcd}
\]
Because $A \perp s$ for all $A \in \mathcal{A}$, every morphism $A \to R$ lifts
uniquely along $t$, so $rt \in \mathcal{E}_B$. Initiality of $r$ yields a
unique slice morphism $k \colon r \to rt$. Then $tk$ is an endomorphism of $r$
in $\mathcal{E}_B$, hence $tk = 1_R$, so $\tilde{h} = \pi_2 k$ lifts $h$ along
$s$; conversely any lift $\tilde{h}$ defines a section $k$ of $t$ in
$\mathcal{E}_B$, which is unique. Thus $R \in \mathcal{A}$, and
$r \in \mathcal{E}_B$ is the coreflection property. The converse is immediate:
if $r \colon R \to B$ is an $\mathcal{A}$-coreflection, then $R \in \mathcal{A}$,
so $\mathcal{K}(R, p)$ is bijective for every $p \in \mathcal{E}_B$.
\end{proof}

We also record Freyd's classical initial-object criterion for repeated use.

\begin{lemma}[Freyd]\label{lem:01:freyd}
Every locally small complete category $\mathcal{D}$ with a weakly initial set
$\{W_i\}_{i\in I}$ (meaning every $D \in \mathcal{D}$ receives a morphism from
some $W_i$) has an initial object.
\end{lemma}

\begin{proof}
The product $W = \prod_{i\in I} W_i$ is weakly initial, and the simultaneous
equalizer $e \colon E \hookrightarrow W$ of all endomorphisms of $W$ with $1_W$
remains weakly initial. Given $f, g \colon E \rightrightarrows D$ with
equalizer $m \colon M \hookrightarrow E$, choose $h \colon W \to M$; then
$emhe = e$, whence $mhe = 1_E$ as $e$ is monic, and therefore
$f = fmhe = gmhe = g$.
\end{proof}

\begin{proposition}\label{prop:01:pi2}
Assume $\Pi_2\text{-}\mathrm{strong}_\infty$. Then $P_1$ holds.
\end{proposition}

\begin{proof}
By Step~3 of \cref{prop:01:asc}, it suffices to work in a presheaf category
$\widehat{C}$ with a set of tests $\Sigma = \{s_i \colon U_i \to V_i \mid i \in I\}$
and a fixed $B \in \widehat{C}$, treating $C$, $\Sigma$, and $B$ as set
parameters.

\pstep{Step 1: $\Pi_2$-definability of $\mathcal{E}_B$}
Code presheaves by their carriers and restriction graphs. Membership
$Z \in \mathcal{A}$ is $\Sigma_2$: it asserts that there exists a set $D$ of
tagged morphisms $(i, g)$ ($g \colon Z \to U_i$) such that every
$h \colon Z \to V_i$ has a lift in $D$, while universally for all
$g, g' \colon Z \to U_i$, $s_i g = s_i g'$ implies $g = g'$. When
$Z \in \mathcal{A}$, taking $D$ to be the set of all tagged morphisms witnesses
the existential quantifier, and once $D$ is fixed the lift quantifier
$(i, g) \in D$ is bounded while the remaining quantifiers over $h$ and $g, g'$
are universal (so the matrix is $\Pi_1$); hence $Z \in \mathcal{A}$ is $\Sigma_2$. Since
bijectivity of $\widehat{C}(Z, p)$ is $\Pi_2$, the condition
\[
  p \in \mathcal{E}_B \iff p \colon X \to B \text{ is a morphism and }
  \forall Z\,\bigl(Z \notin \mathcal{A} \lor \widehat{C}(Z, p) \text{ is bijective}\bigr)
\]
is $\Pi_2$-definable (using that $\Sigma$ is a set to make $Z \notin \mathcal{A}$
a $\Pi_2$ formula).

\pstep{Step 2: Product reflection in the slice}
Code each slice object $p \colon X \to B$ as a relational structure whose
universe is the disjoint union of the tagged fibers $p_c^{-1}(b)$ together with
a dummy point, equipped with unary predicates $P_{c,b}$ for the fibers and
binary relations for the restriction graphs. Validity of a code is $\Delta_0$
and decoding is $\Delta_1$, so the codes of objects in $\mathcal{E}_B$ form a
nonempty $\Pi_2$-definable class (containing $1_B$). By Bagaria and
Wilson~\cite[\S2.1, Definition~3.1, and Theorem~5.13 with $n=3$]{BagariaWilson},
$\Pi_2\text{-}\mathrm{strong}_\infty$ implies the boldface product reflection
principle $\boldsymbol{\Pi}_2\text{-}\mathrm{PRP}$: there exists a set of
structures in this class whose product admits a homomorphism to every member of
the class. In the product structure, the extension of each unary predicate
$P_{c,b}$ is precisely the product of the corresponding $(c,b)$-fibers;
restricting homomorphisms to these predicates shows that the \emph{slice
product} $P$ of the corresponding family in $\mathcal{E}_B$ is weakly initial
in $\mathcal{E}_B$. \Cref{lem:01:freyd,lem:01:slice} now yield an
$\mathcal{A}$-coreflection of $B$.
\end{proof}

\begin{proposition}\label{prop:01:wvp}
Assume $\WVP$. Then for every (possibly proper) class $\Sigma$ of morphisms in
a locally presentable category $\mathcal{K}$, the co-orthogonality class
$\mathcal{A} = {}^\perp\Sigma$ is coreflective.
\end{proposition}

\begin{proof}
Under $\WVP$, every full replete limit-closed subcategory of a locally
presentable category is reflective~\cite[Theorem~6.22]{AR}. Applying this to
$\mathcal{E}_B \subseteq \mathcal{K}/B$, the reflection of the initial object
$0 \to B$ into $\mathcal{E}_B$ is initial in $\mathcal{E}_B$, hence an
$\mathcal{A}$-coreflection of $B$ by \cref{lem:01:slice}.
\end{proof}

\subsection{A common counterexample for Problems~I and~II}
\label{subsec:01:counterexample}

We now construct the single counterexample providing the $M_\infty$ lower bound
for both \cref{prob:01,prob:02}.

\begin{theorem}\label{thm:01:counterexample}
Suppose there is no measurable cardinal strictly greater than an infinite
cardinal $\rho$. Then there exist a presheaf category $\mathcal{K}$, a regular
epimorphism $\sigma \colon U \to B$ in $\mathcal{K}$, and an object
$B \in \mathcal{K}$ such that:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $B \notin \mathcal{A} := {}^\perp\{\sigma\}$;
  \item every full replete coreflective subcategory $\mathcal{C} \subseteq \mathcal{K}$
    containing $\mathcal{A}$ also contains $B$.
\end{enumerate}
\end{theorem}

Fix $\rho$ with no measurable cardinal above it, and retain $\Omega$
($|\Omega| = \rho$), $M = \End(\Omega)$, $F(S) = \Omega^S$, and
$H(L) = \Hom_M(L, \Omega)$ from \cref{subsec:01:eval}. By \cref{lem:01:eval},
$H(F(S)) \cong S$ naturally, whence $\Hom_M(F(S), F(J)) \cong \Set(J, S)$.

Define $\mathcal{K}$ to be the category of parallel pairs
$Z = (Z_0 \overset{p_Z, q_Z}{\rightrightarrows} Z_1)$ of left $M$-sets such
that every element $z \in Z_0$ is \emph{finitely supported}: there exists a
finite set $E \subseteq \Omega$ such that $m|_E = n|_E$ implies $mz = nz$ for
all $m, n \in M$. Morphisms are commuting pairs of $M$-equivariant maps. Set
\[
  B = (\Omega \rightrightarrows 1),\qquad
  U = (\Omega^2 \overset{\pi_0,\pi_1}{\rightrightarrows} \Omega),\qquad
  \sigma = (\pi_0, !) \colon U \longrightarrow B.
\]

We break the proof of \cref{thm:01:counterexample} into five self-contained
lemmas.

\begin{lemma}\label{lem:01:presheaf}
The category $\mathcal{K}$ is equivalent to a presheaf category, $\sigma$ is a
regular epimorphism in $\mathcal{K}$,
\[
  \mathcal{A} = {}^\perp\{\sigma\}
  = \bigl\{ Z \in \mathcal{K} : H(p_Z) \colon H(Z_1) \to H(Z_0) \text{ is bijective} \bigr\},
\]
and $B \notin \mathcal{A}$.
\end{lemma}

\begin{proof}
Small colimits in $\mathcal{K}$ are computed componentwise because every
element in the zeroth component of a colimit inherits the finite support of a
representative. For each finite nonempty $E \subset \Omega$, set
$P_E = (\Omega^E \rightrightarrows \Omega^E \amalg \Omega^E)$ (with the two
coproduct injections), and set $Q = (\varnothing \rightrightarrows M)$. A
morphism $P_E \to Z$ picks an element $z \in Z_0$ supported by $E$ (sending
$t \colon E \to \Omega$ to $mz$ for any extension $m \in M$ of $t$). Fixing a
retraction $e_E \colon \Omega \to E \subseteq \Omega$, the elements supported
by $E$ are precisely the fixed points (equivalently, the image) of $e_E$, so
$\mathcal{K}(P_E, -)$ is a natural retract of the zeroth underlying-set functor
and preserves all small colimits. Similarly $\mathcal{K}(Q, -)$ is the first
underlying-set functor and preserves all small colimits, and together these
functors reflect isomorphisms. Letting $D$ be the small full subcategory on
$\{P_E\} \cup \{Q\}$, the restricted Yoneda functor
$N \colon \mathcal{K} \to \widehat{D}$ preserves colimits and reflects
isomorphisms, so its left adjoint $L$ makes $(L, N)$ an equivalence
$\mathcal{K} \simeq \widehat{D}$.

Both components of $\sigma$ are surjective, and its componentwise kernel pair
lies in $\mathcal{K}$ (the union of two finite supports supports a pair in the
zeroth component), so $\sigma$ is the coequalizer of its kernel pair and hence
regular epic. A morphism $Z \to U$ with first component $k \colon Z_1 \to \Omega$
has zeroth component $(kp_Z, kq_Z)$, while a morphism $Z \to B$ is determined
solely by its zeroth component $Z_0 \to \Omega$. Thus $Z \perp \sigma$ if and
only if $H(p_Z) \colon H(Z_1) \to H(Z_0)$ is bijective. Since
$H(1) = \varnothing$ and $H(\Omega) = \{1_\Omega\}$, we have
$B \notin \mathcal{A}$.
\end{proof}

Now fix a full replete coreflective subcategory $\mathcal{C} \subseteq \mathcal{K}$
containing $\mathcal{A}$, and let $r \colon T \to B$ be the
$\mathcal{C}$-coreflection of $B$. We have two universal properties:
\begin{enumerate}[label=\textup{(U\arabic*)}]
  \item $\mathcal{K}(Z, r)$ is bijective for every $Z \in \mathcal{A}$;
  \item since $T \in \mathcal{C}$, $\mathcal{K}(T, r)$ is bijective, so each
    $x \in H(T_0)$ determines a unique endomorphism $e_x \colon T \to T$ with
    $r_0 (e_x)_0 = x$.
\end{enumerate}

For $n \in \Omega$, write $c_n \in M$ for the constant map with value $n$. For
an element $z$ of an $M$-set $L$, its \emph{root} $\iota_z \colon \Omega \to L$,
defined by $\iota_z(n) = c_n z$, is $M$-equivariant and satisfies
$\iota_{mz} = \iota_z$; hence $\Hom_M(\Omega, L)$ bijectively indexes the
connected components of the undirected action graph of $L$.

\begin{lemma}\label{lem:01:roots}
Suppose $r \colon T \to B$ is not an isomorphism. Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $T_0$ and $T_1$ are nonempty and connected, with unique roots
    $\iota_0 \colon \Omega \to T_0$ and $\iota_1 \colon \Omega \to T_1$, where
    $r_0 \iota_0 = 1_\Omega$ and $\iota_1$ is injective;
  \item there exists an $M$-map $\ell_* \in H(T_1)$ satisfying
    $\ell_* \iota_1 = 1_\Omega$;
  \item for every $z \in T_0$,
    \begin{equation}\label{eq:01:diag}
      p_T z = q_T z \implies z = \iota_0(r_0 z).
    \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Applying~(U1) to $(\varnothing \rightrightarrows \Omega) \in \mathcal{A}$
gives a unique root $\iota_1 \colon \Omega \to T_1$, so $T_1$ is nonempty and
connected. Every root $k \colon \Omega \to T_0$ satisfies
$p_T k = q_T k = \iota_1$, so applying~(U1) to
$(\Omega \overset{1,1}{\rightrightarrows} \Omega) \in \mathcal{A}$ gives a
unique root $\iota_0 \colon \Omega \to T_0$ with $r_0 \iota_0 = 1_\Omega$. If
$\iota_1$ failed to be injective, equivariance under endomaps taking two
identified points to arbitrary pairs would make $\iota_1$ constant, producing a
fixed point in $T_1$ and hence a section $s \colon B \to T$ of $r$; property~(U2)
would then force $sr = 1_T$, contradicting non-invertibility of $r$.

(2) For any nonempty connected $M$-set $L$, we claim
$H(L \times \Omega) \cong H(L) \amalg \{\pi_2\}$. Given
$h \colon L \times \Omega \to \Omega$ and $z \in L$, the map
$h_z(m, n) = h(mz, n)$ on $M \times \Omega \cong \Omega^{\Omega \amalg \{*\}}$
is identified (via a bijection $b \colon \Omega \amalg \{*\} \xrightarrow{\sim} \Omega$)
with a map out of the regular left $M$-set, so $h_z(mb) = mh_z(b)$ is
evaluation at $b^{-1}(h_z(b))$: either $h_z(m, n) = m(k_z)$ for some
$k_z \in \Omega$, or $h_z(m, n) = n$. Because $h_{uz}(m, n) = h_z(mu, n)$ and
$L$ is connected, one case holds uniformly across $L$, giving either
$h = k \circ \pi_1$ ($k \in H(L)$) or $h = \pi_2$.

If $H(T_1) = \varnothing$, then $L := T_1 \times \Omega$ would have
$|H(L)| = 1$, placing $(\varnothing \rightrightarrows L) \in \mathcal{A}$;
property~(U1) would then force $\pi_1 = \iota_1 \circ \pi_2 \colon L \to T_1$,
contradicting injectivity of $\iota_1$. Thus we may pick $\ell_* \in H(T_1)$,
and $\ell_* \iota_1 \in H(\Omega) = \{1_\Omega\}$ gives
$\ell_* \iota_1 = 1_\Omega$.

(3) The subobject $D = \{z \in T_0 : p_T z = q_T z\}$ is finitely supported and
$(D \overset{1,1}{\rightrightarrows} D) \in \mathcal{A}$. The two morphisms
$(D \hookrightarrow T_0, p_T|_D)$ and $(\iota_0 r_0|_D, \iota_1 r_0|_D)$ into
$T$ agree after composition with $r$, so~(U1) equates them, yielding~\cref{eq:01:diag}.
\end{proof}

Next, let $W$ be the class of $M$-maps $e$ such that $H(e)$ is bijective, and
let $\mathcal{R}$ be the class of $M$-maps having the unique right lifting
property against $W$. Every power $F(S)$ is $W$-local, since
$\Hom_M(e, F(S)) \cong H(e)^S$ is bijective for $e \in W$.

\begin{lemma}[Pushout lemma]\label{lem:01:pushout}
For every $Z = (Z_0 \rightrightarrows F(S)) \in \mathcal{A}$ and every morphism
$a \colon Z \to T$ in $\mathcal{K}$, the component $a_1 \colon F(S) \to T_1$
belongs to $\mathcal{R}$.
\end{lemma}

\begin{proof}
Given $e \colon X \to Y$ in $W$ and a commutative square $a_1 u = ve$, form the
pushout $P = F(S) \amalg_X Y$:
\[
\begin{tikzcd}[column sep=large]
  X \ar[r, "u"] \ar[d, "e"'] & F(S) \ar[d, "j"'] \ar[ddr, bend left=20, "a_1"] \\
  Y \ar[r, "k"] \ar[drr, bend right=18, "v"'] & P \ar[dr, "w"] \ar[u, bend right=35, dashed, "t"'] \\
  & & T_1.
\end{tikzcd}
\]
Because $H$ converts pushouts into pullbacks, $j \in W$, so $W$-locality of
$F(S)$ gives a unique retraction $t \colon P \to F(S)$ with $tj = 1_{F(S)}$.
Then $Z' = (Z_0 \overset{jp_Z, jq_Z}{\rightrightarrows} P)$ lies in $\mathcal{A}$
(as $H(jp_Z) = H(p_Z)H(j)$ is bijective). The two morphisms $(a_0, w)$ and
$(a_0, a_1 t)$ from $Z'$ to $T$ share the same zeroth component and hence agree
after composing with $r$; property~(U1) gives $w = a_1 t$. Setting $d = tk$
gives $de = u$ and $a_1 d = v$, and uniqueness follows from $W$-locality of
$F(S)$.
\end{proof}

\begin{lemma}[Kernel lemma]\label{lem:01:kernel}
If $a \colon F(S) \to L$ belongs to $\mathcal{R}$, then there exists a subset
$I \subseteq S$ such that for all $f, g \in F(S)$,
\begin{equation}\label{eq:01:kernel}
  a(f) = a(g) \iff f|_I = g|_I.
\end{equation}
\end{lemma}

\begin{proof}
First, every $W$-local $M$-set $V$ is isomorphic to a power: by
\cref{lem:01:eval}, the evaluation map $\eta \colon V \to F(H(V))$ lies in $W$,
so $W$-locality of $V$ and $F(H(V))$ makes $\eta$ invertible.

Now the projections of the kernel pair $K = F(S) \times_L F(S)$ are pullbacks
of $a \in \mathcal{R}$, and $F(S) \to 1$ lies in $\mathcal{R}$. Since
$\mathcal{R}$ is closed under pullbacks and composition, $K \to 1$ lies in
$\mathcal{R}$, so $K$ is $W$-local and hence $K \cong F(J)$ for some set $J$.
Under $\Hom_M(F(-), F(=)) \cong \Set(=, -)$, the kernel-pair inclusion
$F(J) \hookrightarrow F(S \amalg S)$ is induced by a surjection
$q \colon S \amalg S \twoheadrightarrow J$ whose composition with the diagonal
$d \colon J \to S$ is the fold map. Thus $q$ can identify two copies only if
they lie over the same coordinate of $S$. Letting $I \subseteq S$ be the set of
coordinates whose two copies are identified by $q$, a pair $(f, g)$ factors
through $q$ if and only if $f|_I = g|_I$.
\end{proof}

\begin{lemma}[Stone duality for finitely supported $M$-sets]\label{lem:01:stone}
Equip $H(L)$ with the subspace topology from $\Omega^L$ ($\Omega$ discrete).
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item If $L$ is finitely supported, then $H(L)$ is compact Hausdorff.
  \item For every Stone space $X$, each element of
    $C(X) := \Cont(X, \Omega_{\mathrm{disc}})$ is finitely supported, and
    evaluation $\ev \colon X \to H(C(X))$ is a homeomorphism.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Choosing a finite nonempty support $E_z \subseteq \Omega$ for each
$z \in L$, every $h \in H(L)$ satisfies $h(z) \in E_z$, cutting out $H(L)$ as a
closed subspace of the compact Hausdorff product $\prod_z E_z$.

(2) Every continuous $f \colon X \to \Omega_{\mathrm{disc}}$ has finite image
by compactness of $X$, which supports $f$. Given $h \in H(C(X))$ and finitely
many $f_1, \dots, f_n \in C(X)$, encoding $(f_1, \dots, f_n)$ into $\Omega$ and
extending coordinate projections to endomaps of $\Omega$ shows via equivariance
that $\bigcap_{k=1}^n f_k^{-1}(h(f_k)) \neq \varnothing$. By compactness of $X$
there is a point realizing $h(f)$ for all $f \in C(X)$, and clopen
characteristic functions separate points, so $\ev \colon X \to H(C(X))$ is a
continuous bijection between compact Hausdorff spaces, hence a homeomorphism.
\end{proof}

\begin{proof}[Proof of \cref{thm:01:counterexample}]
Part~(1) is \cref{lem:01:presheaf}. For part~(2), assume for contradiction that
the $\mathcal{C}$-coreflection $r \colon T \to B$ is not an isomorphism, so
\cref{lem:01:roots} applies.

\pstep{Step 1: Testing with a long ordinal interval}
Choose an infinite initial ordinal
$\kappa > \max(\rho, |H(T_0)|, |T_1|, \aleph_0)$ and give $X = [0,\kappa]$ the
order topology, which is a Stone space. Define the successor map
$d \colon X \to X$ by $d(\alpha) = \alpha + 1$ ($\alpha < \kappa$) and
$d(\kappa) = \kappa$, and set
\[
  Y = \bigl( C(X) \overset{i, d^*}{\rightrightarrows} F(X) \bigr) \in \mathcal{K},
  \qquad i(f) = f,\quad d^*(f) = f \circ d.
\]
Under the evaluation identifications of \cref{lem:01:eval,lem:01:stone}, $H(i)$
is the identity on $X$, so $Y \in \mathcal{A}$. Property~(U1) factors
$(\ev_0, !) \colon Y \to B$ uniquely as $ra$ for a morphism $a \colon Y \to T$.
Let $h = H(a_0) \colon H(T_0) \to H(C(X)) \cong X$. By \cref{lem:01:stone}(1),
$E := h[H(T_0)] \subseteq X$ is compact (hence closed), contains
$h(r_0) = 0$, and has cardinality $|E| < \kappa$.

\pstep{Step 2: Concentration of $E$ on the endpoints $\{0, \kappa\}$}
For each $\beta \le \kappa$, the ordinal translation
$s_\beta(\alpha) = \min(\beta + \alpha, \kappa)$ is continuous on $X$ and
commutes with $d$, so precomposition defines an endomorphism $m_\beta$ of $Y$.
If $\beta = h(x)$ ($x \in H(T_0)$), then $re_x a$ and $ram_\beta$ both have
zeroth component $\ev_\beta$, whence $e_x a = a m_\beta$ by~(U1). Applying $H$
gives $h \circ H((e_x)_0) = s_\beta \circ h$, so $s_\beta(E) \subseteq E$ for
all $\beta \in E$. If some $0 < \beta < \kappa$ lay in $E$, transfinite
induction (using $s_{\beta\cdot\xi}$ at successors and closedness of $E$ at
limits) would put all $\beta \cdot \xi$ ($\xi < \kappa$) into $E$,
contradicting $|E| < \kappa$. Thus $E \subseteq \{0, \kappa\}$.

Now take any $\ell \in H(T_1)$. By \cref{lem:01:eval},
$\ell a_1 \colon F(X) \to \Omega$ equals $\ev_\xi$ for some $\xi \in X$. Since
$\ell p_T a_0 = \ell a_1 i$ and $\ell q_T a_0 = \ell a_1 d^*$, both $\xi$ and
$d(\xi)$ lie in $E$. As $d(0) = 1 \notin E$, we obtain
\begin{equation}\label{eq:01:endpoint}
  \ell a_1 = \ev_\kappa \qquad \text{for every } \ell \in H(T_1).
\end{equation}

\pstep{Step 3: Detecting every ordinal cut}
Applying \cref{lem:01:pushout,lem:01:kernel} to $a \colon Y \to T$ gives a
subset $I \subseteq X$ such that $a_1(f) = a_1(g) \iff f|_I = g|_I$. Fix any
$\beta < \kappa$ and let $f^+, f^- \in F(X)$ be the characteristic functions of
$(\beta, \kappa]$ and $[\beta, \kappa]$, respectively; then $f^+ \in C(X)$,
$f^+ \circ d = f^-$, and $f^+, f^-$ differ only at $\beta$. If
$\beta \notin I$, then $a_1(f^+) = a_1(f^-)$, so $z := a_0(f^+)$ satisfies
$p_T z = q_T z$ and $r_0 z = f^+(0) = 0$. By~\cref{eq:01:diag},
$p_T z = \iota_1(0)$, so $\ell_* p_T z = \ell_* \iota_1(0) = 0$ (by
\cref{lem:01:roots}(2)), whereas~\cref{eq:01:endpoint} gives
$\ell_* p_T z = \ell_* a_1(f^+) = f^+(\kappa) = 1$, a contradiction. Thus
$\beta \in I$ for all $\beta < \kappa$, and $\kappa \in I$ also follows
from~\cref{eq:01:endpoint} using $\ell_*$.

Hence $I = X$, so $a_1 \colon F(X) \to T_1$ is injective, giving the
contradiction $|T_1| \ge |\Omega^X| \ge 2^\kappa > \kappa > |T_1|$. Therefore
$r \colon T \to B$ must be an isomorphism, and repleteness yields
$B \in \mathcal{C}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:01:main}]
The upper bounds are \cref{prop:01:asc,prop:01:pi2}. For the lower bound, if
$M_\infty$ fails, pick an infinite cardinal $\rho$ bounding all measurable
cardinals and apply \cref{thm:01:counterexample}: if $P_1$ held, then
$\mathcal{A} = {}^\perp\{\sigma\}$ itself would be coreflective, forcing
$B \in \mathcal{A}$, a contradiction.
\end{proof}

\section{Coreflections and intersections of co-orthogonality classes}
\label{prob:02}

\subsection{Statement and main result}
\label{subsec:02:main}

Problem~2 of~\cite[p.~295]{AR} drops the smallness assumption on the set of
test morphisms from \cref{prob:01}. Let $\Sigma$ be an arbitrary (possibly
proper) class of morphisms in a locally presentable category $\mathcal{K}$, and
let $\mathcal{A} = {}^\perp\Sigma$. Expressed in $\mathcal{K}$ (dual to the
wording in~\cite{AR}), the problem asks:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item Is $\mathcal{A}$ always coreflective in $\mathcal{K}$? (Write $P_{2a}$.)
  \item Is $\mathcal{A}$ always an intersection of two full replete
    coreflective subcategories of $\mathcal{K}$? (Write $P_{2b}$.)
\end{enumerate}

The monograph~\cite[p.~295]{AR} notes that $\VP$ implies $P_{2a}$ (hence
$P_{2b}$) and that $P_{2a}$ implies $M_\infty$. Using \cref{prop:01:wvp} and
\cref{thm:01:counterexample}, we sharpen the upper bound to $\WVP$ and extend
the measurable-cardinal lower bound to part~(b)---in fact, to intersections of
arbitrary families of full replete coreflective subcategories, even when
$\Sigma$ is a singleton.

\begin{theorem}\label{thm:02:main}
The implications
\[
  \WVP \implies P_{2a} \implies P_{2b} \implies M_\infty
\]
hold. Consequently, both $P_{2a}$ and $P_{2b}$ are independent of $\ZFC$
relative to the consistency of $\WVP$. Moreover, whenever $M_\infty$ fails,
there is a single regular epimorphism $\sigma$ in a presheaf category such that
${}^\perp\{\sigma\}$ is not the intersection of any family of full replete
coreflective subcategories.
\end{theorem}

\subsection{Proof of parts~(a) and~(b)}
\label{subsec:02:proof}

\begin{proof}[Proof of \cref{thm:02:main}]
The implication $\WVP \Rightarrow P_{2a}$ is \cref{prop:01:wvp} (which requires
no set-sizedness on $\Sigma$), and $P_{2a} \Rightarrow P_{2b}$ is trivial via
$\mathcal{A} = \mathcal{A} \cap \mathcal{K}$.

For the lower bound, assume that $M_\infty$ fails and choose an infinite
cardinal $\rho$ bounding all measurable cardinals. Let $\mathcal{K}$,
$\sigma \colon U \to B$, and $\mathcal{A} = {}^\perp\{\sigma\}$ be supplied by
\cref{thm:01:counterexample}. If $\mathcal{A} = \bigcap_{i \in I} \mathcal{C}_i$
for any family of full replete coreflective subcategories $\mathcal{C}_i$, then
$\mathcal{A} \subseteq \mathcal{C}_i$ implies $B \in \mathcal{C}_i$ for every
$i \in I$ by \cref{thm:01:counterexample}(2), whence $B \in \mathcal{A}$,
contradicting \cref{thm:01:counterexample}(1). Thus $P_{2b} \Rightarrow M_\infty$.
\end{proof}

\begin{remark}[Why repleteness is essential in part~(b)]\label{rem:02:replete}
Without requiring the coreflective subcategories to be replete, part~(b) holds
trivially up to equivalence of the ambient category. Given any full subcategory
$\mathcal{A} \subseteq \mathcal{K}$, replace every object $X \in \mathcal{K}$
by two isomorphic copies $(X, 0)$ and $(X, 1)$ to obtain an equivalent category
$\mathcal{K}'$. Define full subcategories
\begin{align*}
  \mathcal{C}_0 &= \{(X,0), (X,1) : X \in \mathcal{A}\} \cup \{(X,0) : X \notin \mathcal{A}\},\\
  \mathcal{C}_1 &= \{(X,0), (X,1) : X \in \mathcal{A}\} \cup \{(X,1) : X \notin \mathcal{A}\}.
\end{align*}
Both inclusions $\mathcal{C}_k \hookrightarrow \mathcal{K}'$ are equivalences
(hence coreflective), and their literal intersection is the copy of
$\mathcal{A}$ in $\mathcal{K}'$. Repleteness is therefore necessary for an
equivalence-invariant formulation of part~(b).
\end{remark}

\section{Strong generators of generated objects and local presentability}
\label{prob:03}

\subsection{Statement and main results}
\label{subsec:03:main}

Recall that an object $G$ of a category $\mathcal{C}$ is
\emph{$\lambda$-generated} (for an infinite regular cardinal $\lambda$) if
$\mathcal{C}(G, -)$ preserves $\lambda$-directed colimits of monomorphisms; it
is \emph{finitely generated} when $\lambda = \aleph_0$, and \emph{generated}
if it is $\lambda$-generated for some regular $\lambda$. Problem~3
of~\cite[pp.~295--296]{AR} asks whether co-wellpoweredness can be omitted from
the definition of a locally generated category: specifically, is every
cocomplete category with a strong generating set of generated objects
necessarily locally presentable?

Two distinct formulations appear on~\cite[pp.~295--296]{AR}:
\begin{itemize}[leftmargin=1.6em]
  \item the \emph{literal formulation} above, where only cocompleteness and a
    strong generating set of generated objects are assumed; and
  \item the \emph{reflective formulation}, where the category is already given
    as a full reflective subcategory of a locally finitely presentable category
    closed under $\lambda$-directed unions.
\end{itemize}
Adámek and Rosický remark on~\cite[p.~296]{AR} (see also Positselski and
Rosický~\cite[pp.~253--254]{PositselskiRosicky}) that $\VP$ should resolve the
problem by arguing that the small-colimit closure of the strong generating set
is dense (which would reduce the literal formulation to the reflective one).
We show that the literal formulation fails in $\ZFC$---extending the
ordinal-indexed strong-quotient phenomenon of Börger and
Tholen~\cite[Example~4.3]{BorgerTholen} to a single \emph{finitely generated}
strong generator---pinpoint the failure of density in
the canonical colimit comparison, and prove positive answers under reflective,
definable, and axiomatizable hypotheses.

\begin{theorem}\label{thm:03:counterexample}
In $\ZFC$, there exists a locally small cocomplete category $\mathcal{C}$ with
a single finitely generated strong generator $G$ whose initial object admits a
proper class of pairwise nonisomorphic strong epimorphic quotients. In
particular, $\mathcal{C}$ is not co-wellpowered and hence is neither locally
presentable nor accessible.
\end{theorem}

\pstep{Idea of the counterexample}
Attach an ordinal rank $r(X) \in \Ord \cup \{\infty\}$ to every object, where
ordinal-rank objects carry two distinct points $b_X, c_X$ and rank-increasing
morphisms collapse $c_X$ onto $b_Y$. Then \emph{monomorphisms must preserve
rank}, so directed colimits of monomorphisms stay at a fixed rank and are
computed in $\Set$---making the free-point object $G$ finitely generated and
strongly generating. By contrast, \emph{coequalizers} that identify $b$ and $c$
increment the rank by $1$ and create a fresh second point, letting transfinite
colimits climb through all ordinals and produce a proper class of strong
epimorphic quotients $H \to X_\alpha$ of the initial object. Because the
directed chain approaching $X_{\omega+1}$ has non-monic transition maps, finite
generation of $G$ does not apply to it, and density fails.

\subsection{Construction of the counterexample}
\label{subsec:03:construction}

Let the class of \emph{ranks} be $\Ord \cup \{\infty\}$ with $\alpha < \infty$
for every ordinal $\alpha$. An object of $\mathcal{C}$ of ordinal rank
$\alpha < \infty$ is a tuple $X = (\alpha, |X|, b_X, c_X)$ where $|X|$ is a
set and $b_X, c_X \in |X|$ are two distinct distinguished points. An object of
rank $\infty$ is a singly pointed set $(\infty, |X|, b_X)$. Write $r(X)$ for
the rank of $X$, and write $X$ for its underlying set when no confusion arises.

A morphism $f \colon X \to Y$ exists only when $r(X) \le r(Y)$ and consists of
a function $f \colon X \to Y$ such that $f(b_X) = b_Y$ and, whenever
$r(X) < \infty$,
\begin{equation}\label{eq:03:mor}
  f(c_X) =
  \begin{cases}
    c_Y & \text{if } r(X) = r(Y),\\
    b_Y & \text{if } r(X) < r(Y).
  \end{cases}
\end{equation}
Once the rank strictly increases along a composite, the image of $c_X$ remains
at the basepoint, so identities and functional composition define a locally
small category $\mathcal{C}$.

Set $G = (0, \{b,c,x\}, b, c)$. For any $Y \in \mathcal{C}$, a morphism
$G \to Y$ is uniquely determined by the image of $x \in Y$, giving a natural
isomorphism $U \cong \mathcal{C}(G, -)$ with the underlying-set functor
$U \colon \mathcal{C} \to \Set$. Hence $U$ is faithful, and $m$ is monic if and
only if $Um$ is injective. Since any morphism strictly raising rank identifies
$b$ and $c$, \emph{every monomorphism preserves rank}. Consequently $U$ reflects
isomorphisms, and for every proper subobject $S \hookrightarrow Y$, sending $x$
to an element of $Y \setminus S$ yields a morphism $G \to Y$ not factoring
through $S$. Thus $G$ is a strong generator.

\begin{lemma}\label{lem:03:colimits}
The category $\mathcal{C}$ is cocomplete.
\end{lemma}

\begin{proof}
The object $H = (0, \{b,c\}, b, c)$ is initial because the images of $b$ and $c$
are uniquely prescribed by~\cref{eq:03:mor}. It suffices to construct nonempty
small coproducts and coequalizers.

\pstep{Nonempty coproducts}
Given a nonempty family $(X_j)_{j\in J}$ of ordinal-rank objects, put
$\delta = \sup_j r(X_j)$. In $\coprod_j X_j$, identify all basepoints $b_{X_j}$
to a point $b$ and collapse all $c_{X_j}$ from ranks $r(X_j) < \delta$ to $b$.
If some summand has rank $\delta$, identify all $c_{X_j}$ of rank $\delta$ to a
point $c$; otherwise adjoin a fresh point $c$. Equipping this quotient with
rank $\delta$ and distinguished points $b, c$ yields the coproduct: any cocone
vertex $Y$ has $r(Y) \ge \delta$, and~\cref{eq:03:mor} forces $c \mapsto c_Y$
at rank $\delta$ and $c \mapsto b_Y$ above $\delta$, with all other values
prescribed by the cocone. If some summand has rank $\infty$, every cocone
vertex has rank $\infty$, and the coproduct is the singly pointed set obtained
by identifying all $b_{X_j}$ and all ordinal-rank $c_{X_j}$ to a single
basepoint.

\pstep{Coequalizers}
For $f, g \colon X \rightrightarrows Y$, let $Q$ be the set quotient of $Y$ by
the equivalence relation generated by $f(x) \sim g(x)$ ($x \in X$).
\begin{itemize}[leftmargin=1.6em]
  \item If $r(Y) = \infty$, take $(\infty, Q, [b_Y])$.
  \item If $r(Y) = \beta < \infty$ and $[b_Y] \neq [c_Y]$, take
    $(\beta, Q, [b_Y], [c_Y])$.
  \item If $r(Y) = \beta < \infty$ and $[b_Y] = [c_Y]$, take
    $(\beta + 1, Q \amalg \{d\}, [b_Y], d)$ with canonical morphism
    $Y \to Q \hookrightarrow Q \amalg \{d\}$. Any coequalizing morphism
    $h \colon Y \to Z$ satisfies $h(b_Y) = h(c_Y)$, forcing $r(Z) > \beta$, and
    \cref{eq:03:mor} uniquely determines $h$ on $d$ ($c_Z$ if
    $r(Z) = \beta + 1$, $b_Z$ if $r(Z) > \beta + 1$).
\end{itemize}
The universal property holds in every case.
\end{proof}

\begin{lemma}\label{lem:03:fingen}
The strong generator $G$ is finitely generated.
\end{lemma}

\begin{proof}
In any small directed diagram of monomorphisms in $\mathcal{C}$, every
transition morphism preserves rank, so all stages share a common rank $\alpha$.
If $\alpha < \infty$, injectivity of the transition maps keeps the two
distinguished points distinct in the set-theoretic colimit, and assigning rank
$\alpha$ gives the colimit in $\mathcal{C}$ (any cocone vertex has rank
$\ge \alpha$, with~\cref{eq:03:mor} determining the induced map uniquely). The
case $\alpha = \infty$ is analogous. Hence $U \cong \mathcal{C}(G, -)$
preserves directed colimits of monomorphisms.
\end{proof}

\begin{proposition}\label{prop:03:quotients}
For every ordinal $\alpha$, the unique morphism
$q_\alpha \colon H \to X_\alpha := (\alpha, \{b,c\}, b, c)$ is a strong
epimorphism. Hence $H$ has a proper class of pairwise nonisomorphic strong
epimorphic quotients.
\end{proposition}

\begin{proof}
There is at most one morphism from $X_\alpha$ to any object, so $q_\alpha$ is
epic. Given any lifting square against a monomorphism $m \colon C \to D$,
\[
\begin{tikzcd}[column sep=large]
  H \ar[r] \ar[d, "q_\alpha"'] & C \ar[d, hook, "m"] \\
  X_\alpha \ar[r] \ar[ur, dashed, "d"] & D,
\end{tikzcd}
\]
rank preservation of $m$ gives $r(C) = r(D) = \gamma$, and the bottom arrow
forces $\gamma \ge \alpha$. Define $d \colon X_\alpha \to C$ by
$b \mapsto b_C$, with $c \mapsto c_C$ if $\gamma = \alpha$ and $c \mapsto b_C$
if $\gamma > \alpha$. The upper triangle commutes by initiality of $H$, and the
lower by uniqueness of maps out of $X_\alpha$. Distinct ordinals give
nonisomorphic codomains $X_\alpha$.
\end{proof}

\begin{proof}[Proof of \cref{thm:03:counterexample}]
Combine \cref{lem:03:colimits,lem:03:fingen,prop:03:quotients}. Every locally
presentable category is co-wellpowered~\cite[Theorem~1.58]{AR} (and every
accessible category is co-wellpowered for strong epimorphisms by
\cref{thm:11:strong}), so $\mathcal{C}$ is neither locally presentable nor
accessible.
\end{proof}

\subsection{Failure of density}
\label{subsec:03:density}

We now compute the density comparison map in $\mathcal{C}$ explicitly,
identifying why the density step sketched on~\cite[p.~296]{AR} breaks down.

\begin{proposition}\label{prop:03:nodensity}
In the category $\mathcal{C}$ of \cref{subsec:03:construction}:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Let $\mathcal{D}$ be a small skeleton of the closure of $\{G\}$ under
    finite colimits. For $K = X_{\omega+1}$, the canonical comparison morphism
    $\colim_{(D,t) \in (\mathcal{D} \downarrow K)} D \to K$ is not monic; in
    particular, $\mathcal{D}$ is not dense in $\mathcal{C}$.
  \item No small full subcategory of $\mathcal{C}$ is dense.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By \cref{lem:03:colimits}, finite coproducts take the maximum rank and
coequalizers raise rank by at most $1$, so every object of $\mathcal{D}$ has
finite rank and finite carrier. Conversely, $X_0 = H$ is the empty coproduct,
the coequalizer of the two maps $G \rightrightarrows X_n$ sending $x$ to $b$
and $c$ is $X_{n+1}$, and finite coproducts with $G$ adjoin any finite set of
free points; thus $\mathcal{D}$ represents all finite-rank finite-carrier
objects.

Inside $(\mathcal{D} \downarrow K)$ for $K = X_{\omega+1}$, consider the
$\omega$-chain
\[
\begin{tikzcd}[column sep=large]
  Z_0 \ar[r, "u_0"] \ar[drr, bend right=16, "h_0"']
    & Z_1 \ar[r, "u_1"] \ar[dr, "h_1"']
    & Z_2 \ar[r, "u_2"] \ar[d, "h_2"]
    & \cdots \ar[dl, bend left=12] \\
  & & K = X_{\omega+1},
\end{tikzcd}
\]
where $Z_n = (n, \{b,c,z\}, b, c)$, $h_n$ sends $b,c \mapsto b_K$ and
$z \mapsto c_K$, and $u_n \colon Z_n \to Z_{n+1}$ collapses $c$ to $b$ and
fixes $z$. This chain is final in $(\mathcal{D} \downarrow K)$: any
$t \colon D \to K$ ($D \in \mathcal{D}$) factors through $Z_n$ for any
$n > r(D)$ (sending each point to $b$ or $z$ according to its image in $K$),
and any two factorizations agree at any stage strictly above both, where $b$
and $c$ merge.

The colimit of $(Z_n)$ is $L = (\omega, \{b,d,z\}, b, d)$ (every cocone vertex
has rank $\ge \omega$, its legs prescribe the image of $z$, and~\cref{eq:03:mor}
uniquely determines the image of $d$). The canonical comparison $L \to K$ sends
both $b$ and $d$ to $b_K$ and therefore fails to be monic. Notice why finite
generation of $G$ (\cref{lem:03:fingen}) does not prevent this: the transition
maps $u_n$ are \emph{not monic}, so the point $d \in L$ arises in the colimit
without coming from any stage.

(2) Given any small full subcategory $\mathcal{S} \subseteq \mathcal{C}$,
choose ordinals $\alpha < \beta$ strictly exceeding all ordinal ranks in
$\mathcal{S}$. For $D \in \mathcal{S}$ of ordinal rank, both
$\mathcal{C}(D, X_\alpha)$ and $\mathcal{C}(D, X_\beta)$ consist of all
functions sending $b_D, c_D$ to the basepoint; for $D$ of rank $\infty$, both
sets are empty. Thus $X_\alpha$ and $X_\beta$ have naturally isomorphic
restricted Yoneda images, yet $\mathcal{C}(X_\beta, X_\alpha) = \varnothing$.
Hence $\mathcal{S}$ is not dense.
\end{proof}

\subsection{Positive results under reflective presentations}
\label{subsec:03:reflective}

We turn now to the reflective formulation on~\cite[p.~296]{AR} (compare also
Di~Liberti and Rosický~\cite[Theorem~2.26 and Remark~2.27]{DiLibertiRosicky}),
where $\mathcal{K}$ is already presented as a full reflective subcategory of a
locally presentable category. We first prove a basic lemma linking reflections
and right orthogonality that will also be used in \cref{prob:08,prob:10}.

\begin{lemma}[Reflections and right orthogonality]\label{lem:03:units}
Let $L \colon \mathcal{P} \rightleftarrows \mathcal{K} : J$ be an adjunction
with $J$ fully faithful and unit $\eta_Y \colon Y \to JLY$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item The essential image of $J$ is the right orthogonality class of all unit
    morphisms $\{\eta_Y : Y \in \mathcal{P}\}$.
  \item For any class $S$ of morphisms in $\mathcal{K}$, the essential image of
    $S^\perp$ under $J$ is the right orthogonality class in $\mathcal{P}$ of
    all unit morphisms together with $\{Js : s \in S\}$.
\end{enumerate}
If the reflection is given only by the existence of a universal arrow for each
$Y$, one may use the class of all universal arrows without global choice.
\end{lemma}

\begin{proof}
(1) By adjunction, every $JA$ is right orthogonal to every $\eta_Y$.
Conversely, if $X \in \mathcal{P}$ is right orthogonal to all units, extending
$1_X$ along $\eta_X$ gives $h \colon JLX \to X$ with $h\eta_X = 1_X$. Since
$JLX$ is right orthogonal to $\eta_X$, the identity
$\eta_X h \eta_X = \eta_X$ implies $\eta_X h = 1_{JLX}$. Hence $\eta_X$ is
invertible and $X$ lies in the essential image of $J$.

(2) Within the essential image of $J$, full faithfulness implies that $JA$ is
right orthogonal to $Js$ if and only if $A$ is right orthogonal to $s$.
\end{proof}

\begin{proposition}[Rosický--Trnková--Adámek~{\cite{RTA1990}}; cf.~{\cite{ABTCPR}}]\label{prop:03:vp}
Assume $\VP$. Every full replete reflective subcategory $\mathcal{K}$ of a
locally presentable category $\mathcal{P}$ is locally presentable (no closure
under directed unions is needed).
\end{proposition}

\begin{proof}
Let $L \dashv E$ be the reflection with inclusion
$E \colon \mathcal{K} \hookrightarrow \mathcal{P}$ and unit $\eta$, and let $F$
be the class of morphisms in $\mathcal{P}$ inverted by $L$. Every unit $\eta_X$
lies in $F$ and every $EA$ is right orthogonal to $F$, so
\cref{lem:03:units}(1) gives $\mathcal{K} = F^\perp$.

Embed the locally presentable arrow category $\mathcal{P}^\to$ into a presheaf
category via restricted Yoneda. Under $\VP$, structural
reflection~\cite[Theorem~7.5, Definition~7.7, and Theorem~8.4]{BCMR} supplies a
\emph{set} $F_0 \subseteq F$ such that every $f \in F$ is a small colimit in
$\mathcal{P}^\to$ of morphisms in $F_0$ (for definable classes,
$F = \{f : \mathcal{P}(f, EA) \text{ is bijective for all } A \in \mathcal{K}\}$
has finite Lévy complexity). Since colimits in $\mathcal{P}^\to$ are computed
in domain and codomain, $F_0^\perp \subseteq F^\perp$, whence
$\mathcal{K} = F_0^\perp$. Choosing a regular cardinal $\mu$ so that
$\mathcal{P}$ is locally $\mu$-presentable and all endpoints of $F_0$ are
$\mu$-presentable makes $E$ preserve $\mu$-directed colimits, so $L$ sends
$\mu$-presentable objects of $\mathcal{P}$ to $\mu$-presentable objects of
$\mathcal{K}$. Applying $L$ to $\mu$-directed presentations in $\mathcal{P}$
shows that $\mathcal{K}$ is locally $\mu$-presentable.
\end{proof}

\subsection{Strong-quotient bounds, definability, and axiomatizability}
\label{subsec:03:positive}

We next record a downward Löwenheim--Skolem lemma for infinitary logic that
serves here and in \cref{prob:11,prob:13,prob:14}.

\begin{lemma}[Downward Löwenheim--Skolem]\label{lem:03:ls}
Let $\chi$ be an infinite regular cardinal, $\Sigma$ a set-sized many-sorted
signature of arities $<\chi$, and $\Phi$ a set of
$L_{\chi,\chi}(\Sigma)$-formulas closed under subformulas (with $\forall$ and
$\to$ rewritten via $\neg, \exists, \lor$). Let $M$ be a $\Sigma$-structure and
$S \subseteq M$ a subset of the disjoint union of its sorts. If
$\mu \ge \max(|S|, \chi, |\Sigma|, |\Phi|)$ satisfies $\mu^{<\chi} = \mu$, then
there exists a substructure $N \subseteq M$ containing $S$, of total
cardinality at most $\mu$, that is elementary in $M$ for all formulas in
$\Phi$. If $|S| = \mu$, then $|N| = \mu$.
\end{lemma}

\begin{proof}
Start with $N_0 = S$ (adjoining one point from each sort required to be
nonempty, if any). At each successor stage $\alpha + 1 < \chi$, close under all
constants and operations of $\Sigma$, and for every existential formula
$\exists \bar{y}\,\psi(\bar{x},\bar{y}) \in \Phi$ and tuple $\bar{a}$ from
$N_\alpha$ realizing it in $M$, adjoin one witnessing tuple from $M$; take
unions at limit stages. Because $\mu^{<\chi} \cdot \mu = \mu$, each stage has
size at most $\mu$, so $N = \bigcup_{\alpha<\chi} N_\alpha$ has size at most
$\mu$. Regularity of $\chi$ places every tuple of length $<\chi$ in $N$ into a
single stage $N_\alpha$, and restricting relations gives an induced
substructure elementary for $\Phi$ by induction on formulas.
\end{proof}

\begin{corollary}\label{cor:03:strong-mod}
For any set $T$ of $L_{\chi,\chi}(\Sigma)$-sentences, every object $A$ in
$\Mod(T)$ (with all homomorphisms) has only a set of strong epimorphic
quotients up to isomorphism.
\end{corollary}

\begin{proof}
Given a strong epimorphism $e \colon A \to B$ in $\Mod(T)$, apply
\cref{lem:03:ls} to $M = B$, $S = e[A]$, and the subformula closure $\Phi$ of
$T$, with $\mu = 2^\nu$ for $\nu \ge \max(|A|, \chi, |\Sigma|, |\Phi|)$. Then
$e$ factors through an inclusion $N \hookrightarrow B$ with $N \in \Mod(T)$ and
$|N| \le \mu$. Lifting $e$ against the monomorphism $N \hookrightarrow B$ with
bottom map $1_B$ gives $N = B$, so $|B| \le \mu$, leaving only a set of
codomains up to isomorphism.
\end{proof}

\begin{proposition}\label{prop:03:criterion}
Let $\mathcal{K}$ be a locally small cocomplete category with a strong
generating set $\mathcal{G}$ of $\lambda$-generated objects.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item If every object of $\mathcal{K}$ has only a set of strong epimorphic
    quotients up to isomorphism, then $\mathcal{K}$ is locally presentable.
  \item Suppose $\mathcal{K}$ is presented as a full reflective subcategory
    $L \colon \widehat{D} \rightleftarrows \mathcal{K} : E$ of a presheaf
    category, and let $\mathcal{H}$ be a set of representatives of all
    coproducts of fewer than $\lambda$ objects of $\mathcal{G}$. If every
    $H \in \mathcal{H}$ has only a set of strong epimorphic quotients up to
    isomorphism, then $\mathcal{K}$ is locally presentable.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) For any $f \colon A \to B$, forming the wide pushout over $A$ of a set of
representatives of all strong epimorphic quotients $A \to Q$ through which $f$
factors (including $1_A$) gives a factorization
$A \xrightarrow{e} I \xrightarrow{m} B$. The universal property of the wide
pushout makes $e$ strong epic; if $m$ failed to be monic, coequalizing distinct
$u, v$ with $mu = mv$ would produce a proper strong quotient $a \colon I \to I'$
with $ae$ factoring $f$, giving a retraction $b \colon I' \to I$ of $a$ and
forcing $a$ to be invertible, a contradiction. Because the functors
$\mathcal{K}(G, -)$ ($G \in \mathcal{G}$) preserve $\lambda$-directed colimits
of monomorphisms and jointly reflect monomorphisms and equalities,
$\lambda$-directed colimits of monomorphisms are stable unions. By Di~Liberti
and Rosický~\cite[Definition~2.3 and Theorems~2.18, 2.24]{DiLibertiRosicky},
$\mathcal{K}$ is locally $\lambda$-generated and hence locally presentable.

(2) Since $E$ is a fully faithful right adjoint, $\mathcal{K}$ is complete and
wellpowered, so intersecting all subobjects of $B$ through which $f \colon A \to B$
factors produces (strong epi, mono)-factorizations. For any $X \in \mathcal{K}$,
the images $I_i \hookrightarrow X$ of all morphisms $H \to X$ ($H \in \mathcal{H}$)
form a $\lambda$-directed family whose union maps monomorphically to $X$ and
receives every map from $\mathcal{G}$, whence $X = \colim_i I_i$. Given a
strong epimorphism $q \colon X \to Y$, let $J_i \hookrightarrow Y$ be the image
of $I_i \to Y$. Every $I_i$ and $J_i$ is a strong quotient of some
$H \in \mathcal{H}$, so all lie in a fixed small full subcategory
$\mathcal{S}$. The comparison $\colim_i J_i \to Y$ is monic and $q$ factors
through it, so $Y \cong \colim_i J_i$. Thus $q$ is the colimit of a natural
transformation $(I_i \to J_i)$ in $\mathcal{S}$ over the fixed poset of images
of $X$, leaving only a set of strong quotients of $X$. Part~(1) now applies.
\end{proof}

\begin{proposition}\label{prop:03:definable}
Keep the hypotheses of \cref{prop:03:criterion}\textup{(2)}, viewing presheaves
in $\widehat{D}$ as structures for the finitary signature of $D$-sorts and
unary restriction operations. Suppose the replete essential image
$E\mathcal{K}$ is definable with a set parameter $p$ at the Lévy complexity
indicated in the table below:
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Complexity of $E\mathcal{K}$} & \textbf{Cardinal hypothesis} & \textbf{Reference~\cite{BCMR}} \\
\midrule
$\Sigma_1(p)$ & $\ZFC$ & Theorem~5.1(a) \\
$\Sigma_2(p)$ & One supercompact $\kappa$ above the data & Theorem~5.2(a) \\
$\Sigma_{n+2}(p)$ ($n \ge 1$) & One $C^{(n)}$-extendible $\kappa$ above the data & Corollary~6.6(a) \\
\bottomrule
\end{tabular}
\end{center}
Here ``above the data'' means that the signature, $p$, and
$\{EH : H \in \mathcal{H}\}$ belong to $V_\kappa$. Then $\mathcal{K}$ is
locally presentable.
\end{proposition}

\begin{proof}
In the $\Sigma_1(p)$ case, choose an uncountable regular $\kappa$ so that the
data belong to $H(\kappa)$; in the other two cases, $\kappa$ is strongly
inaccessible so $V_\kappa = H(\kappa)$. By the cited structural reflection
theorems of~\cite{BCMR}, for every strong epimorphism $q \colon H \to B$
($H \in \mathcal{H}$), the morphism $Eq \colon EH \to EB$ factors as
$EH \to N \xrightarrow{m} EB$ with $N \in E\mathcal{K} \cap H(\kappa)$ and $m$
elementary (hence sortwise injective). Full faithfulness of $E$ pulls this back
to a factorization of $q$ through a monomorphism in $\mathcal{K}$, which strong
epicity forces to be an isomorphism. Thus $|EB| < \kappa$ uniformly for all
$H \in \mathcal{H}$, and \cref{prop:03:criterion}(2) applies.
\end{proof}

\begin{corollary}\label{cor:03:axiomatizable}
In $\ZFC$, every cocomplete category $\mathcal{K}$ with a strong generating set
of generated objects that is equivalent to $\Mod(T)$ for a set $T$ of
$L_{\chi,\chi}(\Sigma)$-sentences is locally presentable.
\end{corollary}

\begin{proof}
Combine \cref{cor:03:strong-mod} with \cref{prop:03:criterion}(1).
\end{proof}

\section{Reflectivity, small limits, and directed unions}
\label{prob:04}

\subsection{Statement and main result}
\label{subsec:04:main}

Problem~4 of~\cite[p.~296]{AR} asks whether, in every locally presentable
category, every full replete subcategory closed under ambient small limits and
directed unions (colimits of directed diagrams of monomorphisms) is reflective.
Write $P_4$ for this assertion. From~\cite[Theorem~6.22]{AR}, $\WVP$ implies
$P_4$ even without closure under directed unions. We drop the upper bound to
$M_\infty$, construct a parameter-free definable counterexample in $L$ without
uncountable strongly inaccessible cardinals, determine the universe-relative
thresholds $V_\iota$ and $V_{\kappa(\omega)}$, and prove that in $\Ab$ the
assertion holds unconditionally in $\ZFC$.

\begin{theorem}\label{thm:04:main}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item If $M_\infty$ holds, then $P_4$ holds; in fact, for any fixed locally
    presentable category, a single measurable cardinal above the size of its
    presentation suffices.
  \item If $V = L$ and there is no uncountable strongly inaccessible cardinal,
    then $P_4$ fails, witnessed by a parameter-free definable subcategory of
    $\Set^G$ for a finite category $G$.
\end{enumerate}
Consequently, $P_4$ is independent of $\ZFC$ relative to the consistency of
$M_\infty$.
\end{theorem}

\pstep{Strategy}
For the upper bound (\cref{subsec:04:partition,subsec:04:upper}), closure under
$\lambda$-directed unions lets us glue any directed back-and-forth family of
partial maps of size $<\lambda$ into a global morphism out of a generated
$\mathcal{A}$-subobject (\cref{lem:04:extension}). Encoding partial maps as
labeled trees and applying Shelah's labeled-tree theorem under a measurable
cardinal $\Theta$ bounds the size of every generated $\mathcal{A}$-subobject
below $\Theta$, supplying a solution set and hence a reflection.

For the lower bound (\cref{subsec:04:lower}), when no uncountable strongly
inaccessible cardinal exists, every ordinal $\xi$ can be uniquely coded by its
intersections with smaller ordinals (\cref{lem:04:codes}). Inside $\Set^G$ for
a five-sort finite quiver $G$, we define $\mathcal{A}$ by forcing a unique
transfinite tower of rows $(t_\xi(x))_{\xi\in\Ord}$ over each root $x$ matching
those codes. Closure under limits and directed unions follows from uniqueness,
yet truncated models $B_\gamma \in \mathcal{A}$ contain $\gamma$ distinct
forced rows over a single root for arbitrarily large $\gamma$, ruling out any
weak reflection of the one-root representable.

\subsection{Extension of partial maps and a partition bound}
\label{subsec:04:partition}

Fix a small category $D$ and set $\mathcal{P} = \widehat{D}$. For
$M \in \mathcal{P}$, write $UM = \coprod_{d \in \Ob(D)} M(d)$ and $|M| = |UM|$.
Let $\lambda$ be an infinite regular cardinal and let
$\mathcal{A} \subseteq \mathcal{P}$ be a full replete subcategory closed under
small limits and $\lambda$-directed unions.

For $B \in \mathcal{A}$ and $S \subseteq UB$, let $\cl_B(S)$ be the
intersection of all $\mathcal{A}$-subpresheaves of $B$ containing $S$; by limit
closure $\cl_B(S) \in \mathcal{A}$. Whenever $M = \cl_B(S)$, any two morphisms
$M \rightrightarrows N$ ($N \in \mathcal{A}$) agreeing on $S$ coincide
everywhere, because their equalizer is an $\mathcal{A}$-subobject containing
$S$.

\begin{lemma}[Extension lemma]\label{lem:04:extension}
Let $M = \cl_B(S)$, let $N \in \mathcal{A}$, and prescribe for each $s \in S$
an element $t_s \in UN$ of the same sort. Let $\mathcal{J}$ be a nonempty set
of partial functions $q \colon UM \rightharpoonup UN$ with $|\dom(q)| < \lambda$
such that:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item every $q \in \mathcal{J}$ preserves sorts, preserves every restriction
    operation $M(u)$ whenever both $x$ and $M(u)x$ lie in $\dom(q)$, and
    satisfies $q(s) = t_s$ whenever $s \in S \cap \dom(q)$;
  \item $\mathcal{J}$ is closed under restriction to subsets of domains; and
  \item for every $q \in \mathcal{J}$ and every $G \in [UM]^{<\lambda}$, there
    exists $q' \in \mathcal{J}$ extending $q$ with $G \subseteq \dom(q')$.
\end{enumerate}
Then there exists a unique morphism $j \colon M \to N$ extending every
$q \in \mathcal{J}$.
\end{lemma}

\begin{proof}
For each $F \in [UM]^{<\lambda}$, set $J_F = \{q \in \mathcal{J} : \dom(q) = F\}$.
By~(ii) and~(iii), every $J_F$ is nonempty and every restriction map
$J_G \twoheadrightarrow J_F$ ($F \subseteq G$) is surjective. Precomposition
therefore produces a $\lambda$-directed diagram of sortwise monomorphisms
$N^{J_F} \hookrightarrow N^{J_G}$ in $\mathcal{A}$, whose union
$Z = \bigcup_{F} N^{J_F}$ lies in $\mathcal{A}$. Since $|J_\varnothing| = 1$,
stage $F = \varnothing$ gives the constant-table inclusion
$\Delta \colon N \hookrightarrow Z$.

Define $e \colon M \to Z$ by letting $e(x)$ be represented at stage $F = \{x\}$
by the table $q \mapsto q(x)$ ($q \in J_{\{x\}}$); testing at stages
$\{x, M(u)x\}$ shows that $e$ is a presheaf morphism. Because
$e(s) = \Delta(t_s)$ for every $s \in S$, the pullback $M \times_Z N \hookrightarrow M$
is an $\mathcal{A}$-subobject of $M$ containing $S$, hence all of $M$:
\[
\begin{tikzcd}[column sep=large]
  M \ar[r, dashed, "j"] \ar[dr, "e"'] & N \ar[d, hook, "\Delta"] \\
  & Z = \bigcup_{F \in [UM]^{<\lambda}} N^{J_F}.
\end{tikzcd}
\]
Thus $e = \Delta \circ j$ for a morphism $j \colon M \to N$. Since
$N^{J_{\{x\}}} \hookrightarrow Z$ is injective, $q(x) = j(x)$ for every
$q \in J_{\{x\}}$, and restricting any $q \in \mathcal{J}$ to $\{x\}$ shows
that $j$ extends $q$. Uniqueness follows from the equalizer remark above.
\end{proof}

\begin{proposition}\label{prop:04:partition}
Set $\tau = \max(\aleph_0, \lambda, |\Mor(D)|)$, and assume that a cardinal
$\Theta$ satisfies the partition relation
$\Theta \to (\omega)^{<\omega}_{2^\tau}$. Then for every $B \in \mathcal{A}$
and every $S \subseteq UB$ with $|S| < \lambda$,
\begin{equation}\label{eq:04:bound}
  |\cl_B(S)| < \Theta.
\end{equation}
\end{proposition}

\begin{proof}
Put $M = \cl_B(S)$. Expand $UM$ with unary sort predicates, binary relations for
all restriction graphs, constants naming all elements of $S$, and for each
$a \in UM$ one additional constant naming $a$. Define a labeled tree $T_a$
whose nodes are finite sequences of moves, each move choosing a tuple from $UM$
of length $<\lambda$, ordered by initial segment. The label of a node records
the finite sequence of move lengths together with all atomic formulas
(including equalities) satisfied by the chosen positions and named constants.
Indexing positions in $\omega \times \lambda$ gives at most $\tau$ symbols,
constants, and positions, hence at most $2^\tau$ possible labels.

Any height-, initial-segment-, and label-preserving map $T_a \to T_b$ induces
at each node of $T_a$ a partial function $UM \rightharpoonup UM$ sending each
chosen entry to the corresponding entry at its image node, preserving sorts,
restrictions, $S$, and sending $a \mapsto b$. Closing under restrictions yields
a family $\mathcal{J}$ satisfying \cref{lem:04:extension} (to cover a set of
size $<\lambda$, append it as one further move). Thus \cref{lem:04:extension}
gives an endomorphism $j \colon M \to M$ fixing $S$ pointwise with $j(a) = b$.
Since $M = \cl_B(S)$, $j = 1_M$ and hence $a = b$.

If $|UM| \ge \Theta$, taking the trees $T_a$ for $\Theta$ distinct elements
$a \in UM$ contradicts Shelah's labeled-tree theorem~\cite{Shelah1982} (in the
formulation of Wilson~\cite[Theorem~1.1]{WilsonTrees}), which under
$\Theta \to (\omega)^{<\omega}_{2^\tau}$ produces a height-, initial-segment-,
and label-preserving map from an earlier tree to a later one.
\end{proof}

\subsection{Upper bound from measurable cardinals}
\label{subsec:04:upper}

\begin{proposition}\label{prop:04:upper}
Let $\mathcal{K}$ be a locally $\lambda$-presentable category with small
skeleton $D$ of $\lambda$-presentable objects, and put
$\tau = \max(\aleph_0, \lambda, |\Mor(D)|)$. If there exists a measurable
cardinal $\Theta > \tau$, then every full replete subcategory
$\mathcal{C} \subseteq \mathcal{K}$ closed under small limits and directed
unions is reflective.
\end{proposition}

\begin{proof}
Under the restricted Yoneda embedding $N \colon \mathcal{K} \hookrightarrow \widehat{D}$
(which preserves small limits and $\lambda$-filtered colimits), the replete
essential image $\mathcal{A} \subseteq \widehat{D}$ of $\mathcal{C}$ is closed
under small limits and $\lambda$-directed unions: transporting a
$\lambda$-directed diagram of monomorphisms in $\mathcal{A}$ back to
$\mathcal{C}$, taking its colimit in $\mathcal{K}$, and applying $N$ yields the
componentwise union, showing that the colimit in $\mathcal{K}$ is itself a
directed union of monomorphisms and thus lies in $\mathcal{C}$.

Since $\Theta > \tau$ is measurable, it is strongly inaccessible, so
$2^\tau < \Theta$. Rowbottom's theorem for a normal measure on
$\Theta$~\cite[Chapter~10]{Jech} gives $\Theta \to (\omega)^{<\omega}_{2^\tau}$,
so \cref{prop:04:partition} establishes~\cref{eq:04:bound} for $\mathcal{A}$.

For any $X \in \widehat{D}$ and $f \colon X \to B$ ($B \in \mathcal{A}$), the
subobjects $\cl_B(f[S])$ ($S \in [UX]^{<\lambda}$) form a $\lambda$-directed
family whose union belongs to $\mathcal{A}$ and equals $\cl_B(f[UX])$.
By~\cref{eq:04:bound}, $|\cl_B(f[UX])| \le b_X := \max(\Theta, |[UX]^{<\lambda}|)$.
Thus every $f \colon X \to B$ factors through an $\mathcal{A}$-object of size
$\le b_X$, providing a solution set. Forming the product $P$ of codomains of
all morphisms from $X$ to a set of representatives of these objects, letting
$u \colon X \to P$ be the diagonal, and setting $R = \cl_P(u[UX])$ gives an
$\mathcal{A}$-reflection of $X$. Applying this to $NX$ and using full
faithfulness of $N$ reflects $X$ into $\mathcal{C}$.
\end{proof}

\subsection{A definable counterexample without uncountable inaccessibles}
\label{subsec:04:lower}

\begin{lemma}[Ordinal coding]\label{lem:04:codes}
Assume either that $V = L$ has no uncountable strongly inaccessible cardinal
(setting $\Omega_{\mathrm{all}} = \Ord$), or work in $\ZFC$ with
$\Omega_{\mathrm{all}} = \iota$, the least uncountable strongly inaccessible
cardinal. Then to each $\xi \in \Omega_{\mathrm{all}}$ one can assign a color
$n_\xi < 5$ and subsets $C_\xi^0, C_\xi^1 \subseteq \xi$ such that
\begin{equation}\label{eq:04:code-sep}
  \xi < \eta \implies
  (n_\xi, C_\xi^0, C_\xi^1) \neq (n_\eta, C_\eta^0 \cap \xi, C_\eta^1 \cap \xi)
\end{equation}
for all $\xi, \eta \in \Omega_{\mathrm{all}}$. In $L$, the coding is
parameter-free definable.
\end{lemma}

\begin{proof}
Give $0, 1, \omega$ colors $0, 1, 2$ with $C_\xi^0 = C_\xi^1 = \varnothing$. For
every remaining $\xi \in \Omega_{\mathrm{all}}$ with $\theta = \cf(\xi) < \xi$,
set $n_\xi = 3$, $C_\xi^0 = \{\theta\}$, and let $C_\xi^1 \subseteq \xi$ be the
range of a strictly increasing cofinal sequence of order type $\theta$
($\{\alpha\}$ if $\xi = \alpha + 1$). If $\xi < \eta$ both have color~$3$,
different cofinalities are distinguished by $C^0$, while equal cofinalities are
distinguished by $C^1$ because $C_\eta^1 \cap \xi$ has order type $<\theta$.

Every remaining $\xi \in \Omega_{\mathrm{all}}$ is an uncountable regular
cardinal that is not a strong limit. Give it color $n_\xi = 4$, and let
$\rho_\xi < \xi$ be the least infinite cardinal with $2^{\rho_\xi} \ge \xi$.
For each infinite cardinal $\rho$, the set $J_\rho = \{\xi : \rho_\xi = \rho\}$
has size $\le 2^\rho$; choose an injection
$e_\rho \colon J_\rho \hookrightarrow \mathcal{P}(\rho)$ and set
$C_\xi^0 = \{\rho_\xi\}$ and $C_\xi^1 = e_{\rho_\xi}(\xi)$. Distinct values of
$\rho_\xi$ are separated by $C^0$, and equal values by $C^1 \subseteq \rho_\xi$.
In $L$, taking canonical-well-order least choices makes the coding
parameter-free definable; for $\Omega_{\mathrm{all}} = \iota$, the choices are
set-indexed.
\end{proof}

\begin{proposition}\label{prop:04:lower}
If $V = L$ and there is no uncountable strongly inaccessible cardinal, then
there exist a finite category $G$ and a parameter-free definable full replete
subcategory $\mathcal{A} \subseteq \Set^G$ closed under small limits and
directed unions that is not even weakly reflective.
\end{proposition}

\begin{proof}
Let $G$ be the free category on the finite acyclic quiver
\[
\begin{tikzcd}[column sep=large, row sep=large]
  & Z \ar[dl, shift left=3pt, "p_1"] \ar[dl, shift right=3pt, "p_2"']
      \ar[dr, shift left=3pt, "m_0"] \ar[dr, shift right=3pt, "m_1"'] \\
  W \ar[d, "c"'] \ar[r, "r"] \ar[rr, bend right=16, "q"']
    & R \ar[dl, "{d_0,\dots,d_4}"] \ar[r, "v"]
    & V \\
  D.
\end{tikzcd}
\]
Then $\Set^G$ is locally finitely presentable. Call elements of $R$ \emph{roots}
and elements of $W$ \emph{rows}. Let $(n_\xi, C_\xi^0, C_\xi^1)$ be the
parameter-free definable coding of \cref{lem:04:codes}, and define
$\mathcal{A} \subseteq \Set^G$ to consist of those functors $A$ satisfying:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $(p_1, p_2)$ identifies $Z \cong W \times_R W$, so $m_0, m_1$ act as
    binary operations $F_0, F_1$ on pairs of rows over a common root;
  \item for every root $x \in A(R)$ and every ordinal $\xi$, there exists a
    sequence $(t_\zeta(x))_{\zeta \le \xi}$ in $A(W)$ such that for every
    $\zeta \le \xi$, $t_\zeta(x)$ is the \emph{unique} row $w \in A(W)$
    satisfying
    \begin{equation}\label{eq:04:row}
      r(w) = x,\quad c(w) = d_{n_\zeta}(x),\quad
      F_j(w, t_\alpha(x)) =
      \begin{cases}
        q(t_\alpha(x)) & \text{if } \alpha \in C_\zeta^j,\\
        v(x) & \text{if } \alpha \notin C_\zeta^j,
      \end{cases}
      \quad (\alpha < \zeta,\ j \in \{0,1\}).
    \end{equation}
\end{enumerate}
Uniqueness makes the sequences cohere on initial segments, so $t_\xi^A(x)$ is
defined for every $\xi \in \Ord$, and $\mathcal{A}$ is parameter-free definable
in first-order set theory.

\pstep{Step 1: Closure under limits and directed unions}
By transfinite induction on $\xi$, every morphism $h \colon A \to B$ in
$\mathcal{A}$ satisfies $h(t_\xi^A(x)) = t_\xi^B(hx)$ (applying uniqueness
of~\cref{eq:04:row} in $B$). It follows immediately that $\mathcal{A}$ is
closed under small limits in $\Set^G$, since both~(a) and~\cref{eq:04:row} hold
coordinatewise. For a directed union $U = \bigcup_i A_i$ of monomorphisms in
$\mathcal{A}$, condition~(a) holds because any two rows appear at a common
stage. For any root $x \in U(R)$, pick a stage $i$ containing $x$. By induction
on $\xi$, $t_\xi^{A_i}(x)$ satisfies~\cref{eq:04:row} in $U$. If another row
$w \in U(W)$ also satisfies~\cref{eq:04:row} in $U$, choose a common upper
bound $k \ge i$ containing $w$; since $A_k \hookrightarrow U$ is sortwise
injective and contains all $t_\alpha^{A_i}(x)$, $w$ satisfies~\cref{eq:04:row}
in $A_k$, forcing $w = t_\xi^{A_k}(x) = t_\xi^{A_i}(x)$. Thus $\mathcal{A}$ is
closed under directed unions.

\pstep{Step 2: Truncated models $B_\gamma$ refuting weak reflectivity}
For any infinite cardinal $\gamma$, form the set of truncated codes
\[
  a_\xi = (n_\xi, C_\xi^0 \cap \gamma, C_\xi^1 \cap \gamma),\qquad
  W_\gamma = \{a_\xi : \xi \in \Ord\} \subseteq 5 \times \mathcal{P}(\gamma)^2.
\]
By~\cref{eq:04:code-sep}, for every $\zeta < \gamma$ and every $\eta \neq \zeta$,
$a_\zeta \neq a_\eta$ (the smaller ordinal lies below $\gamma$, so the
difference survives truncation). Define a one-root object $B_\gamma \in \Set^G$
by $R = \{x\}$, $W = W_\gamma$, $D = 5$, $d_i(x) = i$, $c(n, S_0, S_1) = n$,
$V = \{*\} \amalg \{u_\zeta : \zeta < \gamma\}$, $v(x) = *$,
$q(a_\zeta) = u_\zeta$ ($\zeta < \gamma$) and $q = *$ elsewhere, $Z = W^2$, and
\[
  F_j\bigl((n, S_0, S_1),\, t\bigr) =
  \begin{cases}
    u_\zeta & \text{if } t = a_\zeta \text{ with } \zeta < \gamma \text{ and } \zeta \in S_j,\\
    * & \text{otherwise.}
  \end{cases}
\]
By induction on $\xi$, $B_\gamma \in \mathcal{A}$ with $t_\xi^{B_\gamma}(x) = a_\xi$:
for $\zeta < \min(\xi, \gamma)$, the distinct values $u_\zeta \neq *$ read off
whether $\zeta \in C_\xi^j$, while for $\gamma \le \zeta < \xi$ both
$q(a_\zeta)$ and $F_j(a_\xi, a_\zeta)$ equal $*$; uniqueness holds for
$\xi < \gamma$ by~\cref{eq:04:code-sep} and for $\xi \ge \gamma$ because all
bits below $\gamma$ completely determine $(n, S_0, S_1)$.

Now let $X = G(R, -)$ be the representable on one root. Given any candidate
weak reflection $f \colon X \to A$ ($A \in \mathcal{A}$) picking a root
$x_A \in A(R)$, choose an infinite cardinal $\gamma > |A(W)|$. Any morphism
$h \colon A \to B_\gamma$ sending $x_A \mapsto x$ must satisfy
$h(t_\zeta^A(x_A)) = a_\zeta$ for all $\zeta < \gamma$, contradicting
$|A(W)| < \gamma$. Hence $X$ has no weak reflection in $\mathcal{A}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:04:main}]
Combine \cref{prop:04:upper,prop:04:lower}. Note that $V = L + \text{``no
uncountable strongly inaccessible cardinal''}$ is consistent relative to $\ZFC$
(in $L$, either no such cardinal exists or $L_\iota$ for the least one models
the theory).
\end{proof}

\subsection{Smallness relative to large-cardinal universes}
\label{subsec:04:universes}

When ``small'' is interpreted relative to a Grothendieck universe $U = V_\kappa$
and arbitrary externally specified subcategories are allowed, the boundary for
$P_4$ lies between the first uncountable strongly inaccessible cardinal $\iota$
and the first $\omega$-Erdős cardinal $\kappa(\omega)$.

\begin{proposition}\label{prop:04:universes}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item If $\iota$ is the least uncountable strongly inaccessible cardinal and
    smallness means membership in $V_\iota$, then $P_4$ fails.
  \item If $\theta = \kappa(\omega)$ is the first $\omega$-Erdős cardinal and
    smallness means membership in $V_\theta$, then $P_4$ holds (even for
    externally specified subcategories).
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Apply \cref{lem:04:codes} with $\Omega_{\mathrm{all}} = \iota$ and repeat
\cref{prop:04:lower} indexing rows by $\xi < \iota$. For every $V_\iota$-small
candidate $A$, choosing $\gamma < \iota$ above $|A(W)|$ keeps $B_\gamma$ (of
size $\le 2^\gamma$) inside $V_\iota$, refuting weak reflectivity.

(2) Fix a presheaf presentation $\mathcal{A} \subseteq \widehat{D}$ as in
\cref{prop:04:upper} and a $V_\theta$-small object $X \in \widehat{D}$. Suppose
for contradiction that $X$ has no $V_\theta$-small solution set. By external
transfinite recursion of length $\theta$, build morphisms
$f_\alpha \colon X \to M_\alpha$ ($\alpha < \theta$) in $V_\theta$ with
$M_\alpha = \cl_{M_\alpha}(f_\alpha[UX])$ such that no $f_\beta$ factors
through $f_\alpha$ for $\alpha < \beta$ (regularity of $\theta$ keeps every
initial segment $V_\theta$-small).

For each $\alpha < \theta$, construct the labeled tree $T_\alpha$ on $M_\alpha$
as in \cref{prop:04:partition}, naming $f_\alpha(x)$ for all $x \in UX$ by
constants; there are at most $2^{\max(\aleph_0,\lambda,|\Mor(D)|,|UX|)} < \theta$
labels. A height-, initial-segment-, and label-preserving map
$T_\alpha \to T_\beta$ would give, via \cref{lem:04:extension}, a morphism
$M_\alpha \to M_\beta$ carrying $f_\alpha$ to $f_\beta$ (in
\cref{lem:04:extension}, the set $S$ of marks need not have size $<\lambda$
since each mark is verified at its singleton stage). Thus no such map
$T_\alpha \to T_\beta$ exists for $\alpha < \beta$.

To rule out reverse maps, let $L_\alpha$ be the tree of finite strictly
decreasing sequences of ordinals below $\alpha$, which has root rank $\alpha$,
so any height- and initial-segment-preserving map $L_\alpha \to L_\beta$ forces
$\alpha \le \beta$. Gluing $T_\alpha$ and $L_\alpha$ under a new root with
distinct branch labels yields trees $P_\alpha$ ($\alpha < \theta$) forming an
antichain of size $\theta$ with fewer than $\theta$ labels (including height in
the labels with equality order), contradicting Eklof and
Shelah~\cite[Theorem~2.1]{EklofShelah}. Hence $X$ has a $V_\theta$-small
solution set, and the product and generated-subobject construction of
\cref{prop:04:upper} produces its $\mathcal{A}$-reflection.
\end{proof}

\subsection{Contrast: the abelian group case in \texorpdfstring{$\ZFC$}{ZFC}}
\label{subsec:04:ab}

The set-theoretic independence in \cref{thm:04:main} cannot be realized inside
$\Ab$: in contrast to the nonreflective limit-closed subcategories of $\Ab$
arising in \cref{prob:05}, adding closure under unions of countable ascending
chains of subgroups already forces reflectivity unconditionally in $\ZFC$.

\begin{proposition}\label{prop:04:ab}
In $\ZFC$, let $\mathcal{A} \subseteq \Ab$ be a full replete subcategory
closed under small limits and under unions of countable ascending chains of
subgroups. Then $\mathcal{A}$ is reflective in $\Ab$. Moreover, for every
$X \in \Ab$, its $\mathcal{A}$-reflection has cardinality at most
$\mu^{\aleph_0}$, where $\mu = \max(\aleph_0, |X|)$.
\end{proposition}

\begin{proof}
We use the classical structure theorems for abelian groups~\cite{Fuchs}:
bounded-exponent groups are direct sums of finite cyclic groups; pure subgroups
of bounded exponent are direct summands; divisible groups are injective and
decompose as direct sums of copies of $\mathbb{Q}$ and Prüfer groups
$C_{p^\infty}$; and every abelian group embeds essentially in an injective
envelope.

\pstep{Step 1: Classifying the divisible groups in $\mathcal{A}$}
Limit closure places $0$, products, kernels, pullbacks, and direct summands
(as equalizers of idempotents with the identity) in $\mathcal{A}$. If a nonzero
torsion-free group $K$ lies in $\mathcal{A}$, then
$\mathbb{Q} \otimes K = \bigcup_{n\ge 1} \frac{1}{n!} K \in \mathcal{A}$ as a
countable ascending union of copies of $K$, so $\mathbb{Q} \in \mathcal{A}$ as
a direct summand. Likewise, any set-indexed direct sum of divisible groups in
$\mathcal{A}$ is divisible and therefore splits out of their product, placing
it in $\mathcal{A}$.

Partition the primes into $B$ (those primes $p$ for which the $p$-primary
subgroups of all $G \in \mathcal{A}$ share a uniform exponent bound $p^{n_p}$)
and $U$ (the remaining primes). For each $p \in U$ and $n \ge 1$, some
$G \in \mathcal{A}$ has an element of order $p^n$, so $G[p^n] \in \mathcal{A}$
has $C_{p^n}$ as a direct summand; hence
$C_{p^\infty} = \bigcup_n C_{p^n} \in \mathcal{A}$. The countable product
$(C_{p^\infty})^{\mathbb{N}} \in \mathcal{A}$ is divisible and non-torsion,
giving $\mathbb{Q}$ as a direct summand. Thus $U \neq \varnothing$ implies
$\mathbb{Q} \in \mathcal{A}$.

\pstep{Step 2: Embedding any $G \in \mathcal{A}$ into a divisible-by-bounded product}
Fix $G \in \mathcal{A}$. For each $p \in B$, the $p$-primary subgroup
$T_p(G) = G[p^{n_p}] \in \mathcal{A}$ is pure in $G$ (if $ny \in T_p(G)$ for
$n \ge 1$, then $y$ is torsion and its $p$-primary part $y_p$ satisfies
$ny = ny_p$). Being pure of bounded exponent, $T_p(G)$ admits a retraction
$r_p \colon G \to T_p(G)$ that annihilates all other primary components; hence
$(r_p)_{p\in B}$ separates elements of $T_B := \bigoplus_{p\in B} T_p(G)$.

If $\mathbb{Q} \notin \mathcal{A}$, then $U = \varnothing$ and
$\ker\bigl((r_p)_{p\in B}\bigr) \in \mathcal{A}$ is torsion-free, hence $0$, so
$j = (r_p)_{p\in B} \colon G \hookrightarrow \prod_{p\in B} T_p(G)$ is
injective. If $\mathbb{Q} \in \mathcal{A}$, let $E$ be an injective envelope of
$G/T_B$. Because $G/T_B$ has no $p$-torsion for $p \in B$ and is essential in
$E$, neither does $E$; thus $E$ is a direct sum of copies of $\mathbb{Q}$ and
$C_{p^\infty}$ ($p \in U$) and lies in $\mathcal{A}$ by Step~1. Letting
$q \colon G \to G/T_B \hookrightarrow E$, we obtain an injection
\[
  j = \bigl(q, (r_p)_{p\in B}\bigr) \colon G \hookrightarrow
  E \times \prod_{p\in B} T_p(G)
\]
(omitting the factor $E$ when $\mathbb{Q} \notin \mathcal{A}$).

\pstep{Step 3: Local cardinality bound and reflection}
Given any subset $S \subseteq G$ with $|S| \le \mu$, decompose each $T_p(G)$
into finite cyclic summands and let $H_p \in \mathcal{A}$ be the sum of the at
most $\mu$ summands meeting the supports of $r_p(S)$, so $|H_p| \le \mu$. When
$E$ is present, iteratively adjoining one solution of $ny = x$ ($n \ge 1$) for
$\omega$ steps starting from $\langle q(S) \rangle$ builds a divisible subgroup
$E_0 \subseteq E$ of size $\le \mu$ containing $q(S)$; having no $p$-torsion
for $p \in B$, $E_0 \in \mathcal{A}$. Then
$P_0 = E_0 \times \prod_{p\in B} H_p \in \mathcal{A}$ has cardinality at most
$\mu^{\aleph_0}$ (since $B$ is countable), and its pullback
$H = j^{-1}(P_0) \in \mathcal{A}$ contains $S$ and satisfies
$|H| \le \mu^{\aleph_0}$.

Applying this bound to $S = f[X]$ for every $f \colon X \to G$ ($G \in \mathcal{A}$)
gives a solution set of $\mathcal{A}$-objects of size $\le \mu^{\aleph_0}$.
Taking the product $P$ of their codomains and intersecting all
$\mathcal{A}$-subgroups of $P$ containing the image of the diagonal $X \to P$
yields the $\mathcal{A}$-reflection $R$ of $X$, and applying the same local
bound to the diagonal image gives $|R| \le \mu^{\aleph_0}$.
\end{proof}

\section{Limit-closed and product-retract-closed subcategories of abelian groups}
\label{prob:05}

\subsection{Statement and equivalence with weak Vopěnka's principle}
\label{subsec:05:main}

Problem~5 of~\cite[p.~296]{AR} asks two questions in the category $\Ab$ of
abelian groups:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item Is every full replete subcategory of $\Ab$ closed under small limits
    reflective? (Write $P_{5a}$.)
  \item Is every full replete subcategory of $\Ab$ closed under small products
    and split subobjects (retracts) weakly reflective? (Write $P_{5b}$.)
\end{enumerate}

Part~(a) is Isbell's problem~\cite[pp.~619--620]{Isbell1966}, resolved by
Przeździecki~\cite{Prz} as an equivalence with $\WVP$; part~(b) follows from
$\WVP$ by combining
Adámek--Rosický~\cite[Theorem~6.26 and Remark~6.27(2)]{AR} with
Wilson~\cite[Theorem~1.4]{WilsonWeak}. Adding the elementary implication
$P_{5b} \Rightarrow P_{5a}$ (via Freyd's lemma) places all three statements
in a single equivalence cycle:
\[
\begin{tikzcd}[column sep=large]
  \WVP \ar[r, Rightarrow, "{\text{\cite{AR,WilsonWeak}}}"]
    & P_{5b} \ar[r, Rightarrow, "\text{\cref{cor:05:solution-set}}"]
    & P_{5a} \ar[ll, bend left=22, Rightarrow, "\text{\cref{prop:05:prz}}"].
\end{tikzcd}
\]

\begin{theorem}\label{thm:05:main}
The assertions $P_{5a}$, $P_{5b}$, and $\WVP$ are equivalent.
\end{theorem}

We record the two auxiliary ingredients before completing the cycle.

\begin{corollary}\label{cor:05:solution-set}
Let $\mathcal{A}$ be a full subcategory of a locally small complete category
$\mathcal{K}$ closed under small limits. If every $X \in \mathcal{K}$ admits a
solution set $\{X \to A_i\}_{i\in I}$ ($A_i \in \mathcal{A}$), then
$\mathcal{A}$ is reflective in $\mathcal{K}$.
\end{corollary}

\begin{proof}
For each $X \in \mathcal{K}$, small limits in the comma category
$(X \downarrow \mathcal{A})$ are computed in $\mathcal{A}$ and assemble the
compatible maps from $X$. Thus $(X \downarrow \mathcal{A})$ is complete and
locally small with a weakly initial set, so \cref{lem:01:freyd} yields an
initial object---that is, an $\mathcal{A}$-reflection of $X$.
\end{proof}

\begin{proposition}[Przeździecki~{\cite[Proposition~6.8]{Prz}}]\label{prop:05:prz}
Under $\neg\WVP$, there exists a class $S$ of morphisms in $\Ab$ whose right
orthogonality class $\mathcal{A} = S^\perp \subseteq \Ab$ is not reflective.
\end{proposition}

\begin{proof}[Proof of \cref{thm:05:main}]
($\WVP \Rightarrow P_{5b}$) By Wilson~\cite[Theorem~1.4]{WilsonWeak}, $\WVP$ is
equivalent to $\SWVP$. By Adámek and Rosický~\cite[Theorem~6.26 and
Remark~6.27(2)]{AR}, $\SWVP$ implies that in every locally presentable category
(in particular $\Ab$), every full replete subcategory closed under small
products and retracts is weakly reflective.

($P_{5b} \Rightarrow P_{5a}$) Any full replete subcategory
$\mathcal{A} \subseteq \Ab$ closed under small limits is closed under small
products and under retracts (if $ri = 1_B$ for $i \colon B \to A$ and
$r \colon A \to B$, then $i$ is the equalizer of $ir$ and $1_A$). By $P_{5b}$,
every $X \in \Ab$ has a weak reflection, which is a singleton solution set;
\cref{cor:05:solution-set} then gives a reflection.

($P_{5a} \Rightarrow \WVP$) Under $\neg\WVP$, the nonreflective right
orthogonality class $\mathcal{A} = S^\perp \subseteq \Ab$ of
\cref{prop:05:prz} is closed under small limits (for any diagram $(A_j)$ in
$\mathcal{A}$ and any $u \in S$, $\Ab(u, \lim_j A_j)$ is a limit of bijections
and hence bijective), refuting $P_{5a}$.
\end{proof}

\begin{remark}\label{rem:05:cgr}
Two connections with neighboring problems illuminate the boundary of
\cref{thm:05:main}:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item By \cref{prop:04:ab}, every nonreflective limit-closed subcategory
    $\mathcal{A} \subseteq \Ab$ (such as the one in \cref{prop:05:prz}) must
    fail to be closed under unions of countable ascending chains of subgroups.
  \item Under the stronger assumption that no uncountable measurable cardinal
    exists, Casacuberta, Gutiérrez, and Rosický~\cite[Proposition~2.6]{CGR}
    refute $P_{5b}$ explicitly: the closure under small products and direct
    summands of $Q_\kappa = \mathbb{Z}^\kappa / \mathbb{Z}^{(<\kappa)}$
    ($\kappa \ge \aleph_0$) admits no weak reflection of $\mathbb{Z}$. This
    example is reused in \cref{rem:07:ab}.
\end{enumerate}
\end{remark}

\section{Directed colimits and cone-reflectivity}
\label{prob:06}

\subsection{Equivalence with Vopěnka's principle}
\label{subsec:06:main}

Problem~6 of~\cite[p.~296]{AR} asks whether, for every infinite regular
cardinal $\lambda$ and every locally $\lambda$-presentable category
$\mathcal{K}$, every full replete subcategory $\mathcal{C} \subseteq \mathcal{K}$
closed under $\lambda$-directed colimits is \emph{cone-reflective}---meaning
that every $X \in \mathcal{K}$ admits a solution set $\{X \to C_i\}_{i\in I}$
($C_i \in \mathcal{C}$) through which every morphism from $X$ to $\mathcal{C}$
factors. Denote this assertion by $P_6$.

The monograph~\cite[Corollary~6.7 and Exercise~6.f]{AR} establishes
$\VP \Rightarrow P_6 \Rightarrow \WVP$. A short observation closes the gap:
under $\neg\VP$, the isomorphism closure of a rigid proper class of graphs
forces every directed diagram inside it to collapse to a constant diagram, so
it is automatically closed under directed colimits in $\Gra$ while failing
cone-reflectivity at the empty graph.

\begin{theorem}\label{thm:06:main}
The assertion $P_6$ is equivalent to $\VP$. In fact, $P_6 \Rightarrow \VP$
already holds when restricted to $\lambda = \aleph_0$ and $\mathcal{K} = \Gra$.
\end{theorem}

\begin{proof}
($\VP \Rightarrow P_6$) Under $\VP$, every full subcategory of an accessible
category (in particular, every locally $\lambda$-presentable category) is
cone-reflective~\cite[Corollary~6.7]{AR}.

($P_6 \Rightarrow \VP$) Assume $\neg\VP$. By the graph formulation of $\VP$
(\cite[Definition~6.1, Remark~6.2, and the remark following
Corollary~6.7]{AR}; see also Wilson~\cite{WilsonWeak}),
there exists a proper class $\mathcal{D}$ of directed graphs with
$\Gra(G, H) = \varnothing$ for distinct $G, H \in \mathcal{D}$ and
$\Gra(G, G) = \{1_G\}$ for every $G \in \mathcal{D}$. Let
$\mathcal{C} \subseteq \Gra$ be the isomorphism closure of $\mathcal{D}$.

The category $\Gra$ is locally finitely presentable (every graph is the
directed union of its finite subgraphs). Let $F \colon J \to \mathcal{C}$ be
any small directed diagram. Because $J$ is nonempty and directed, any two
indices $j, k \in J$ map into a common $F\ell$; rigidity of $\mathcal{D}$ then
forces all $Fj$ to be isomorphic to a single graph $G := Fj_0 \in \mathcal{C}$.
For each $j \in J$, there is a unique isomorphism
$\phi_j \colon Fj \xrightarrow{\sim} G$, and since $\Gra(G, G) = \{1_G\}$, the
family $(\phi_j)_{j\in J}$ is a natural isomorphism from $F$ to the constant
diagram at $G$. Because $J$ is nonempty and connected, the colimit of the
constant diagram at $G$ is $G \in \mathcal{C}$. Thus $\mathcal{C}$ is closed
under directed colimits in $\Gra$.

If the empty graph $0 \in \Gra$ had a solution set $\{0 \to C_i\}_{i\in I}$ for
$\mathcal{C}$, then for every $G \in \mathcal{D}$ the unique map $0 \to G$
would factor through some $C_i \to G$, forcing $C_i \cong G$. Since $I$ is a
set and each $C_i$ matches a unique member of $\mathcal{D}$, replacement would
force $\mathcal{D}$ to be a set, contradicting that $\mathcal{D}$ is a proper
class.
\end{proof}

\section{Injectivity classes and closure under products and retracts}
\label{prob:07}

\subsection{Statement and main results}
\label{subsec:07:main}

Problem~7 of~\cite[p.~296]{AR} asks whether, in every locally presentable
category $\mathcal{K}$, every full replete subcategory $\mathcal{C}$ closed
under small products (including the empty product) and retracts is an
injectivity class $\Inj(H)$ for some class $H$ of morphisms. Write $P_7$ for
this assertion.

\begin{theorem}\label{thm:07:main}
The implications
\[
  \WVP \implies P_7,\qquad \ASC_\infty \implies P_7 \implies M_\infty
\]
hold. In particular, $P_7$ is independent of $\ZFC$ relative to the consistency
of $\ASC_\infty$ (or $\WVP$). Moreover, if $\ZFC + \ASC_\infty$ is
consistent, then $P_7$ does not imply $\WVP$.
\end{theorem}

\pstep{Strategy}
Testing whether $\mathcal{C}$ is an injectivity class comes down to whether
every $X \in \Inj(H(\mathcal{C}))$ is a retract of a product of objects in
$\mathcal{C}$ (\cref{lem:07:criterion}). Two dual tools govern the problem and
ultimately merge into an exact set-theoretic characterization:
\begin{itemize}[leftmargin=1.6em]
  \item \emph{Lower bound (\cref{subsec:07:lower})}: in left $\End(\Omega)$-sets,
    the reduced powers $Q_\kappa = \Omega^\kappa / \text{co-}<\!\kappa$
    generate a product-retract-closed class $\mathcal{C}$ that cannot map to
    $\Omega$ when no measurable cardinal exceeds $|\Omega|$ (by
    \cref{lem:01:eval}), yet $\Omega$ passes every common injectivity test by
    picking one coordinate satisfying $<\kappa$ equations.
  \item \emph{Upper bound (\cref{subsec:07:asc})}: in $\ZFC$, any
    $X \in \Inj(H(\mathcal{C}))$ admits a single morphism $p \colon X \to P$
    ($P \in \mathcal{C}$) that splits \emph{locally} on every subpresheaf of
    $NP$ of size $<\kappa$ (\cref{lem:07:local}). Under $\ASC_\infty$, a
    $\delta$-complete ultrafilter glues these local retractions into a global
    retraction, putting $X \in \mathcal{C}$.
  \item \emph{Exact equivalence and separation (\cref{subsec:07:char,subsec:07:sep})}:
    playing reduced powers on $P_\kappa(\lambda_\kappa)$ against local
    retractions characterizes $P_7$ \emph{precisely} by a fine-ultrafilter
    principle on disjoint unions of $P_\kappa(\lambda_\kappa)$
    (\cref{thm:07:char}), while Wilson's ``$\Ord$ is Woodin'' characterization
    of $\WVP$ separates $\ASC_\infty + P_7$ from $\WVP$ via Gödel's second
    incompleteness theorem.
\end{itemize}

For any full replete subcategory $\mathcal{C} \subseteq \mathcal{K}$, let
$H(\mathcal{C})$ be the class of all morphisms in $\mathcal{K}$ with respect to
which every object of $\mathcal{C}$ is injective.

\begin{lemma}\label{lem:07:criterion}
A full replete subcategory $\mathcal{C} \subseteq \mathcal{K}$ is an
injectivity class if and only if $\mathcal{C} = \Inj(H(\mathcal{C}))$.
\end{lemma}

\begin{proof}
Always $\mathcal{C} \subseteq \Inj(H(\mathcal{C}))$; conversely, if
$\mathcal{C} = \Inj(H)$, then $H \subseteq H(\mathcal{C})$ gives
$\Inj(H(\mathcal{C})) \subseteq \Inj(H) = \mathcal{C}$.
\end{proof}

\begin{proposition}\label{prop:07:wvp}
$\WVP$ implies $P_7$.
\end{proposition}

\begin{proof}
Under $\WVP$ (equivalent to $\SWVP$ by~\cite[Theorem~1.4]{WilsonWeak}), every
$X \in \mathcal{K}$ has a weak $\mathcal{C}$-reflection
$w \colon X \to C_X$~\cite[Theorem~6.26 and Remark~6.27(2)]{AR}. By definition
of a weak reflection, $w \in H(\mathcal{C})$. If
$X \in \Inj(H(\mathcal{C}))$, extending $1_X$ along $w$ yields a retraction
$r \colon C_X \to X$ with $rw = 1_X$, so $X \in \mathcal{C}$ by retract
closure. Now apply \cref{lem:07:criterion}.
\end{proof}

\subsection{Measurable-cardinal lower bound}
\label{subsec:07:lower}

\begin{proposition}\label{prop:07:lower}
For every infinite cardinal $\rho$, if there is no measurable cardinal strictly
greater than $\rho$, then $P_7$ fails. Hence $P_7 \Rightarrow M_\infty$.
\end{proposition}

\begin{proof}
Let $|\Omega| = \rho$, set $M = \End(\Omega)$, and work in the presheaf
category of left $M$-sets. For each infinite regular cardinal $\kappa$, let
$Q_\kappa$ be the quotient of $\Omega^\kappa$ identifying sequences that agree
outside fewer than $\kappa$ coordinates, and let $\mathcal{C}$ consist of all
retracts of small products of the $Q_\kappa$. Then $\mathcal{C}$ is closed
under small products and retracts.

\pstep{Step 1: $\Omega \notin \mathcal{C}$}
It suffices to show that no $M$-map $\prod_{j\in J} Q_{\kappa_j} \to \Omega$
exists. For $J = \varnothing$, the trivial singleton admits no $M$-map to
$\Omega$. For $J \neq \varnothing$, precomposing with the product of quotient
maps yields an $M$-map $\Omega^{\coprod_j \kappa_j} \to \Omega$. By
\cref{lem:01:eval} and the absence of measurable cardinals above $\rho$, this
map evaluates at a single coordinate; altering that single coordinate preserves
the image in $\prod_j Q_{\kappa_j}$ while changing the value in $\Omega$, a
contradiction.

\pstep{Step 2: $\Omega \in \Inj(H(\mathcal{C}))$}
Let $u \colon U \to V$ belong to $H(\mathcal{C})$ and let
$f \colon U \to \Omega$ be an $M$-map. Choose a regular cardinal
$\kappa > \max(|M|, |U|, |V|, \aleph_0)$ and let $d \colon \Omega \to Q_\kappa$
be the constant-sequence map. Since $Q_\kappa \in \mathcal{C}$, $df$ extends
along $u$ to an $M$-map $g \colon V \to Q_\kappa$. Pick a representative
sequence $t_v \in \Omega^\kappa$ for each $g(v)$. Each equivariance equation
$t_{mv}(i) = m(t_v(i))$ ($(m,v) \in M \times V$) and each extension equation
$t_{u(a)}(i) = f(a)$ ($a \in U$) fails at fewer than $\kappa$ indices $i$.
Since there are fewer than $\kappa$ equations in total and $\kappa$ is regular,
some coordinate $i < \kappa$ satisfies all of them simultaneously. Setting
$h(v) = t_v(i)$ gives an $M$-map $h \colon V \to \Omega$ with $hu = f$. Thus
$\Omega \in \Inj(H(\mathcal{C})) \setminus \mathcal{C}$, refuting $P_7$ by
\cref{lem:07:criterion}.
\end{proof}

\begin{remark}\label{rem:07:ab}
When there is no uncountable measurable cardinal, the same coordinate-selection
argument applied to the abelian groups
$Q_\kappa = \mathbb{Z}^\kappa / \mathbb{Z}^{(<\kappa)}$ of
\cref{rem:05:cgr}(2) shows $\mathbb{Z} \in \Inj(H(\mathcal{C})) \setminus \mathcal{C}$
in the fixed ambient category $\Ab$. Allowing $\rho$ to vary in
\cref{prop:07:lower} strengthens the lower bound to $M_\infty$.
\end{remark}

\subsection{Local retractions and the almost strongly compact upper bound}
\label{subsec:07:asc}

\begin{lemma}[Local retractions]\label{lem:07:local}
Let $\mathcal{K}$ be presented inside a presheaf category $\widehat{D}$ by a
reflective embedding $L \colon \widehat{D} \rightleftarrows \mathcal{K} : N$
with $N$ fully faithful. Let $\mathcal{C} \subseteq \mathcal{K}$ be closed
under small products and retracts, and fix $X \in \Inj(H(\mathcal{C}))$. For
every regular cardinal $\kappa > \max(|NX|, |\Mor(D)|, \aleph_0)$, there exist
$P \in \mathcal{C}$ and $p \colon X \to P$ such that for every subpresheaf
$B \hookrightarrow NP$ of total cardinality $|B| < \kappa$ containing
$\im(Np)$, the corestriction $b \colon NX \to B$ admits a left inverse
$r_B \colon B \to NX$:
\[
\begin{tikzcd}[column sep=large]
  NX \ar[r, "b"] \ar[dr, "Np"'] & B \ar[d, hook] \ar[l, bend right=35, dashed, "r_B"'] \\
  & NP.
\end{tikzcd}
\]
\end{lemma}

\begin{proof}
Isomorphism types of morphisms $NX \to B$ with $|B| < \kappa$ form a set $S$.
To each $f \colon X \to C$ ($C \in \mathcal{C}$), assign the subset
$T(f) \subseteq S$ of types through which $Nf$ factors. For each realized
$T \subseteq S$, choose a representative $f_T \colon X \to C_T$ (of minimal
set-theoretic rank, avoiding global choice), set
$P = \prod_T C_T \in \mathcal{C}$, and let $p \colon X \to P$ have components
$f_T$.

Given $B \hookrightarrow NP$ of size $<\kappa$ containing $\im(Np)$ with
corestriction $b \colon NX \to B$, every $Nf_T$ factors through $b$ via
$B \hookrightarrow NP \to NC_T$, so $[b] \in T$ for every realized $T$. Hence
$Nf$ factors through $b$ for \emph{every} $f \colon X \to C$ with
$C \in \mathcal{C}$. By $L \dashv N$ and $LNX \cong X$, the morphism
$Lb \colon X \to LB$ lies in $H(\mathcal{C})$. Injectivity of $X$ extends
$1_X$ along $Lb$ to a morphism $LB \to X$, whose transpose
$r_B \colon B \to NX$ satisfies $r_B b = 1_{NX}$.
\end{proof}

\begin{proposition}\label{prop:07:asc}
Assume $\ASC_\infty$. Then $P_7$ holds.
\end{proposition}

\begin{proof}
Keep the notation of \cref{lem:07:local}, and choose a regular cardinal
$\delta$ strictly larger than $\max(|NX|, |\Mor(D)|, \aleph_0)$. By
$\ASC_\infty$~\cite[Definition~2.3 and Proposition~2.4]{BTR}, pick a regular
$\kappa > \delta$ such that every proper $\kappa$-complete filter extends to a
$\delta$-complete ultrafilter, and apply \cref{lem:07:local} to obtain
$p \colon X \to P$ ($P \in \mathcal{C}$).

Let $I$ be the poset of all subpresheaves $B \hookrightarrow NP$ of size
$<\kappa$ containing $\im(Np)$, ordered by inclusion. Closing fewer than
$\kappa$ elements together with $\im(Np)$ under restrictions stays of size
$<\kappa$, so $I$ is $\kappa$-directed and covers $NP$. The upper cones
$\{B \in I : B_0 \subseteq B\}$ generate a proper $\kappa$-complete filter on
$I$, which extends to a $\delta$-complete ultrafilter $\mathcal{U}$. Pick a
left inverse $r_B \colon B \to NX$ for each $B \in I$. For each sort $d$ and
$y \in NP(d)$, the set $\{B \in I : y \in B(d)\}$ lies in $\mathcal{U}$, and
$|NX(d)| < \delta$, so $\delta$-completeness picks a unique
$\mathcal{U}$-almost-everywhere value $r(y) \in NX(d)$ (as in
\cref{lem:01:gluing}). Intersecting two $\mathcal{U}$-large sets checks
naturality of $r \colon NP \to NX$, and $r_B(Np(x)) = x$ for every $B$ yields
$r \circ Np = 1_{NX}$. By full faithfulness of $N$, $p$ has a left inverse, so
$X \in \mathcal{C}$.
\end{proof}

\subsection{Exact set-theoretic characterization}
\label{subsec:07:char}

Write $P_\kappa(\lambda) = [\lambda]^{<\kappa}$. Consider the following
set-theoretic principle $(*)$ (with class functions definable from set
parameters):
\begin{quote}
  \emph{For every infinite cardinal $\rho$, every cardinal $\tau > \rho$, and
  every class function assigning a cardinal $\lambda_\kappa \ge \kappa$ to each
  regular cardinal $\kappa \ge \tau$, there exist a nonempty \emph{set}
  $J \subseteq [\tau,\Ord)$ of regular cardinals and a $\rho^+$-complete
  ultrafilter $\mathcal{U}$ on
  $I_J = \coprod_{\kappa \in J} P_\kappa(\lambda_\kappa)$ such that for every
  family $(a_\kappa)_{\kappa \in J}$ with $a_\kappa \in P_\kappa(\lambda_\kappa)$,}
  \begin{equation}\label{eq:07:fine}
    \bigl\{ (\kappa, s) \in I_J : a_\kappa \subseteq s \bigr\} \in \mathcal{U}.
  \end{equation}
\end{quote}

\begin{theorem}\label{thm:07:char}
$P_7$ holds if and only if $(*)$ holds.
\end{theorem}

\begin{proof}
($P_7 \Rightarrow (*)$) Given $\rho$, $\tau$, and $\kappa \mapsto \lambda_\kappa$,
take $|\Omega| = \rho$ and $M = \End(\Omega)$. For each regular
$\kappa \ge \tau$, let $F_\kappa$ be the proper $\kappa$-complete filter on
$I_\kappa = P_\kappa(\lambda_\kappa)$ generated by upper cones, set
$Q_\kappa = \Omega^{I_\kappa}/F_\kappa$, and let $\mathcal{C}$ be the class of
retracts of small products of the $Q_\kappa$ ($\kappa \ge \tau$ regular).
Repeating Step~2 of \cref{prop:07:lower} (picking regular
$\kappa > \max(|M|, |U|, |V|, \tau)$ and intersecting $<\kappa$ members of
$F_\kappa$) shows $\Omega \in \Inj(H(\mathcal{C}))$. By $P_7$,
$\Omega \in \mathcal{C}$, giving an $M$-map
$\prod_{j\in K} Q_{\kappa_j} \to \Omega$ with $K \neq \varnothing$.

Precomposing with the quotient maps and applying \cref{lem:01:eval} yields a
$\rho^+$-complete ultrafilter on $\coprod_{j\in K} I_{\kappa_j}$. For any
choice of upper cones across the components, their disjoint union $E$ has
characteristic function agreeing with the constant $1$ in every $Q_{\kappa_j}$,
so evaluation returns $1$ and places $E$ in the ultrafilter. Pushing forward
along the map identifying repeated copies of each $\kappa$ yields a
$\rho^+$-complete ultrafilter on $I_J$ ($J = \{\kappa_j : j \in K\}$)
satisfying~\cref{eq:07:fine}.

($(*) \Rightarrow P_7$) Given $X \in \Inj(H(\mathcal{C}))$ and a presheaf
presentation $L \dashv N$ into $\widehat{D}$, set
$\rho = \max(\aleph_0, |NX|, |\Mor(D)|)$ and $\tau = \rho^+$. For each regular
$\kappa \ge \tau$, \cref{lem:07:local} guarantees some $p \colon X \to C$
($C \in \mathcal{C}$) admitting local retractions on all subpresheaves of size
$<\kappa$ containing $\im(Np)$; let $\lambda_\kappa \ge \kappa$ be the least
cardinal for which such a $p$ exists with $|NC| \le \lambda_\kappa$.

Apply $(*)$ to obtain $J$ and $\mathcal{U}$. For each $\kappa \in J$, pick a
witness $p_\kappa \colon X \to C_\kappa$ and injectively code $NC_\kappa$ in
$\lambda_\kappa$. For $s \in P_\kappa(\lambda_\kappa)$, let $B_{\kappa,s}$ be
the subpresheaf generated by $\im(Np_\kappa)$ and the elements coded by $s$,
and pick a local left inverse $r_{\kappa,s} \colon B_{\kappa,s} \to NX$. Put
$P = \prod_{\kappa \in J} C_\kappa \in \mathcal{C}$. For each sort $d$ and
$y = (y_\kappa)_\kappa \in NP(d)$, applying~\cref{eq:07:fine} to the singletons
coding $y_\kappa$ places $y_\kappa \in B_{\kappa,s}(d)$ on a $\mathcal{U}$-large
set. By $\rho^+$-completeness of $\mathcal{U}$ and $|NX(d)| \le \rho$,
$r_{\kappa,s}(y_\kappa)$ has a unique $\mathcal{U}$-almost-everywhere value
$r(y)$, giving a left inverse $r \colon NP \to NX$ of
$N\langle p_\kappa \rangle$. Full faithfulness of $N$ yields $X \in \mathcal{C}$.
\end{proof}

\begin{example}[Disjoint unions beating every single component]\label{ex:07:first-meas}
Let $\mu$ be the first measurable cardinal above $\rho$, suppose
$\rho < \tau < \mu$, and let $J$ be the set of all regular cardinals in
$[\tau, \mu)$. When $\lambda_\kappa = \kappa$, \emph{no single component}
$P_\kappa(\kappa)$ ($\kappa \in J$) carries a $\rho^+$-complete ultrafilter
containing all upper cones (since $|P_\kappa(\kappa)| \le 2^\kappa < \mu$,
every $\rho^+$-complete ultrafilter on it is principal). Nevertheless, $I_J$
satisfies~\cref{eq:07:fine}, and $|J| = \mu$ is minimal: let $D$ be a normal
measure on $\mu$ (which concentrates on $J$) and push forward the product
measure $D \otimes (D|J)$ on $\mu \times J$ along
$(t,\kappa) \mapsto (\kappa, s_{t,\kappa})$, where $s_{t,\kappa} = t + 1$ if
$t < \kappa$ and $\varnothing$ otherwise. Given $a_\kappa \in P_\kappa(\kappa)$,
the regressive function $\kappa \mapsto \sup\{\xi + 1 : \xi \in a_\kappa\} < \kappa$
is constant with value $b$ on a $D$-large set, so for $t \ge b$ and $D$-almost
all $\kappa$ we have $a_\kappa \subseteq t + 1 = s_{t,\kappa}$. Conversely, any
solution on $J'$ with no single component working projects to a nonprincipal
$\rho^+$-complete ultrafilter on $J'$, forcing $|J'| \ge \mu$.
\end{example}

\begin{remark}\label{rem:07:varying}
If $\mu$ in \cref{ex:07:first-meas} is not $L_{\rho^+,\omega}$-compact, there
exists $\Lambda \ge \mu$ such that no $\rho^+$-complete ultrafilter on
$P_\mu(\Lambda)$ contains all upper cones. Setting $\lambda_\kappa = \Lambda$
for all $\kappa \in J' \subseteq J$ then blocks~\cref{eq:07:fine} on $I_{J'}$:
the projection to $J'$ would be nonprincipal and hence concentrate on cofinal
tails of $\mu$, so pushing forward along $(\kappa,s) \mapsto s$ to
$P_\mu(\Lambda)$ would produce a $\rho^+$-complete ultrafilter containing all
upper cones (taking $a_\kappa = a$ when $\kappa > |a|$ and $\varnothing$
otherwise), a contradiction.
\end{remark}

\subsection{Relative separation from weak Vopěnka's principle}
\label{subsec:07:sep}

\begin{lemma}\label{lem:07:club}
Assume $\WVP$. Every closed unbounded class $E$ of ordinals contains a
measurable cardinal (for definable closed unbounded classes $E$ under the
definable-class schema of $\WVP$).
\end{lemma}

\begin{proof}
By Wilson~\cite[Definitions~1.3--1.5 and Theorem~1.6]{WilsonStrength}, $\WVP$
is equivalent to ``$\Ord$ is Woodin'': for every class $E$ there exists an
$E$-strong cardinal $\eta$, meaning that for every ordinal $\beta$ there is an
elementary embedding $j \colon V \to M$ into a transitive class with critical
point $\eta$ such that $V_\beta \subseteq M$ and
$j(E \cap V_\beta) \cap V_\beta = E \cap V_\beta$. In particular $\eta$ is
measurable via $\{X \subseteq \eta : \eta \in j(X)\}$.

Suppose for contradiction that $\eta \notin E$. Since $E$ is closed, $E \cap \eta$
is bounded below $\eta$, so there exists $\alpha_0 < \eta$ with
$E \cap [\alpha_0, \eta] = \emptyset$. As $E$ is unbounded,
$\gamma := \min(E \setminus \alpha_0) > \eta$. Choose $\beta = \gamma + 3$ and
a witness $j \colon V \to M$ as above. Since $\alpha_0 < \eta = \operatorname{crit}(j)$,
$j(\alpha_0) = \alpha_0$, and by elementarity
$j(\gamma) = \min(j(E \cap V_\beta) \setminus \alpha_0)$. Because
$\gamma \in E \cap V_\beta = j(E \cap V_\beta) \cap V_\beta$, we have
$j(\gamma) \le \gamma \le j(\gamma)$, so $j(\gamma) = \gamma$. Putting
$\lambda := \sup_{n < \omega} j^n(\eta)$, induction gives $j^n(\eta) < \gamma$
for all $n < \omega$, hence $\lambda \le \gamma$ and
$j(\lambda + 2) = \lambda + 2 < \beta$. Since $V_{\lambda+2} \subseteq V_\beta
\subseteq M$, the restriction
$j \upharpoonright V_{\lambda+2} \colon V_{\lambda+2} \to V_{\lambda+2}$
is a nontrivial elementary embedding, contradicting Kunen's inconsistency
theorem~\cite[Chapter~17]{Jech}. Thus $\eta \in E$.
\end{proof}

\begin{proposition}\label{prop:07:sep}
Let $A$ be the first-order sentence $\ASC_\infty$, and put $T = \ZFC + A$.
If $\Con(T)$, then there is a model of $\ZFC + A + P_7$ in which an instance
of the definable-class schema of $\WVP$ fails.
\end{proposition}

\begin{proof}
Choose a finite $n$ large enough that $A$ is absolute for $\Sigma_n$-elementary
substructures, and let $E = \{\alpha \in \Ord : V_\alpha \prec_{\Sigma_n} V\}$.
By Lévy reflection, $E$ is a definable closed unbounded class. Under
$T + \WVP$, \cref{lem:07:club} supplies a measurable (hence strongly
inaccessible) cardinal $\eta \in E$, giving $V_\eta \models T$. Thus
$T + \WVP$ proves $\Con(T)$. By Gödel's second incompleteness theorem,
$\Con(T)$ implies $\Con(T + \neg\Con(T))$. Any model of $T + \neg\Con(T)$
satisfies $A$ (hence $P_7$ by \cref{prop:07:asc}) while refuting the $\WVP$
instance for $E$.
\end{proof}

\begin{proof}[Proof of \cref{thm:07:main}]
Combine \cref{prop:07:wvp,prop:07:lower,prop:07:asc,prop:07:sep}.
\end{proof}

\section{Injectivity and orthogonality in topological spaces}
\label{prob:08}

\subsection{Statement and main results}
\label{subsec:08:main}

Problem~8 of~\cite[p.~296]{AR} asks two questions in the category $\Top$ of
topological spaces and continuous maps (compare Herrlich~\cite{Herrlich}):
\begin{enumerate}[label=\textup{(\alph*)}]
  \item Is every full replete subcategory of $\Top$ closed under small products
    and directed colimits an injectivity class?
  \item Is every full replete subcategory of $\Top$ closed under small limits a
    right orthogonality class?
\end{enumerate}

Write $D_2 = \{0,1\}$ for the two-point discrete space. Both parts fail in
$\ZFC$; by contrast, restricting part~(b) to the category $\CompHaus$ of
compact Hausdorff spaces yields an exact equivalence with $\VP$.

\begin{theorem}\label{thm:08:main}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Both parts~\textup{(a)} and~\textup{(b)} of \cref{prob:08} have
    negative answers in $\ZFC$.
  \item In $\CompHaus$, the assertion that every full replete limit-closed
    subcategory is a right orthogonality class is equivalent to $\VP$.
\end{enumerate}
\end{theorem}

\pstep{Idea of the constructions}
Part~(a) is refuted by the class of connected spaces: any space $T$ with the
co-$<\!\kappa$ topology is connected, yet every subspace of size $<\kappa$ is
discrete, allowing $D_2$ to slip past every common injectivity test.

For part~(b), we need a \emph{limit-closed} class $\mathcal{C}$ of connected
spaces with the same small-subspace separation property for $D_2$. Taking
products of a \emph{stiff} class $\mathcal{T}$ of connected Hausdorff spaces
automatically gives closure under equalizers (\cref{lem:08:limit-closure}).
Trnková's construction (presented in Koubek~\cite[pp.~662--663]{Koubek})
supplies a stiff proper class $\mathcal{M}$ of
paracompact Hausdorff spaces in $\ZFC$, and under $\neg\VP$ Rosický and
Trnková~\cite{RosickyTrnkova} supply one inside $\CompHaus$. If $\mathcal{M}$
already separates two marked points in small subspaces, we are done; otherwise,
we string $\theta = \kappa + \kappa$ distinct pieces from $\mathcal{M}$ into a
\emph{long circle} $Y$ (\cref{subsec:08:circles}). Any subspace of $Y$ of size
$<\kappa$ must miss an open piece $U_i$ on the upper semicircle and an open
piece $U_j$ on the lower semicircle, cutting the circle into two clopen arcs
separating $v_0$ from $v_\kappa$ while preserving stiffness and compactness.

\subsection{Part~(a): connected spaces}
\label{subsec:08:a}

As recorded in Adámek, Herrlich, and Strecker~\cite[Remark~9.26]{AHS}, every
injectivity class in $\Top$ containing all connected spaces is all of $\Top$.
We give a direct proof (following Carlson and Olschok~\cite{CarlsonOlschok})
showing that $D_2$ witnesses the failure of part~(a).

\begin{proposition}\label{prop:08:a}
The full subcategory of $\Top$ consisting of all connected spaces (including
$\varnothing$) is closed under small products and directed colimits, but is not
an injectivity class.
\end{proposition}

\begin{proof}
Closure under small products is standard, and a directed colimit of connected
spaces is connected because any two points come from a common connected stage
and therefore have the same image under any continuous map to $D_2$.

Let $u \colon A \to B$ be any morphism in $\Top$ with respect to which every
connected space is injective, and let $f \colon A \to D_2$ be continuous. Pick
$\kappa > \max(\aleph_0, |B|)$ and equip a set $T$ of cardinality $\kappa$ with
the co-$<\!\kappa$ topology (open sets are $\varnothing$ and complements of
sets of size $<\kappa$). Any two nonempty open subsets of $T$ meet, so $T$ is
connected, whereas every subspace $S \subseteq T$ of cardinality $<\kappa$ is
discrete (for $E \subseteq S$, $T \setminus (S \setminus E)$ is open and meets
$S$ in $E$). Choose an injection $i \colon D_2 \hookrightarrow T$ and extend
$if$ along $u$ to a continuous map $g \colon B \to T$. Since
$S := g[B] \cup i[D_2]$ has size $<\kappa$, it is discrete, so $i$ admits a
continuous retraction $r \colon S \to D_2$, and $rg$ extends $f$. Thus $D_2$
passes every common injectivity test despite being disconnected.
\end{proof}

\subsection{Part~(b): rigidity criteria and the \texorpdfstring{$\ZFC$}{ZFC} counterexample}
\label{subsec:08:b}

For a full replete subcategory $\mathcal{C} \subseteq \Top$, let
$H_\perp(\mathcal{C})$ be the class of all morphisms in $\Top$ to which every
member of $\mathcal{C}$ is right orthogonal. As in \cref{lem:07:criterion},
$\mathcal{C}$ is a right orthogonality class if and only if
$\mathcal{C} = H_\perp(\mathcal{C})^\perp$.

Call a class $\mathcal{T}$ of nondegenerate (at least two-point) connected
Hausdorff spaces \emph{stiff} if every continuous map between distinct members
of $\mathcal{T}$ is constant and every continuous self-map of a member of
$\mathcal{T}$ is either the identity or constant.

\begin{lemma}[Limit closure from stiffness]\label{lem:08:limit-closure}
Let $\mathcal{T}$ be a stiff class of nondegenerate connected Hausdorff spaces,
and let $\mathcal{C} \subseteq \Top$ consist of $\varnothing$ together with all
homeomorphic copies of set-indexed products of members of $\mathcal{T}$. Then
$\mathcal{C}$ is closed under small limits in $\Top$ and
$D_2 \notin \mathcal{C}$.
\end{lemma}

\begin{proof}
Closure under small products and $D_2 \notin \mathcal{C}$ (by connectedness)
are immediate. For equalizers, consider any continuous map
$f \colon \prod_{i\in I} T_i \to N$ with $T_i, N \in \mathcal{T}$. For each
$i \in I$:
\begin{itemize}[leftmargin=1.6em]
  \item if $T_i \neq N$, stiffness forces every $i$th slice of $f$ to be
    constant;
  \item if $T_i = N$, pick distinct $a, b \in N$. As the other coordinates vary
    over the connected product $\prod_{k \neq i} T_k$, the pair of values of
    the $i$th slice at $(a,b)$ lies in $\Delta_N \cup \{(a,b)\}$, a disjoint
    union of two closed subsets of $N \times N$ (since $N$ is Hausdorff).
    Connectedness forces either every $i$th slice to be the identity (so $f$ is
    the $i$th projection) or every $i$th slice to be constant.
\end{itemize}
If every slice in every coordinate is constant, then $f$ is constant on the
dense subset of points differing from a fixed basepoint at finitely many
coordinates, hence constant everywhere by Hausdorffness of $N$.

Thus every continuous map between nonempty products of members of $\mathcal{T}$
has each coordinate equal to a projection or a constant. The equalizer of two
parallel maps between nonempty products is therefore defined by coordinatewise
equations identifying variables of the same type, fixing variables to
constants, or equating constants: if inconsistent, it is $\varnothing \in \mathcal{C}$;
otherwise projecting onto one coordinate per unfixed equivalence class is a
homeomorphism onto a product of members of $\mathcal{T}$. Equalizers involving
$\varnothing$ or the empty product are trivial.
\end{proof}

\begin{lemma}[Separation in small subspaces]\label{lem:08:separation}
In the setting of \cref{lem:08:limit-closure}, suppose that for every infinite
cardinal $\lambda$ there exist $T \in \mathcal{T}$ and distinct points
$a, b \in T$ such that every subspace $S \subseteq T$ with
$\{a,b\} \subseteq S$ and $|S| \le \lambda$ has a clopen subset separating $a$
and $b$. Then $D_2 \in H_\perp(\mathcal{C})^\perp$.
\end{lemma}

\begin{proof}
Given $u \colon A \to B$ in $H_\perp(\mathcal{C})$ and continuous
$f \colon A \to D_2$, choose $T \in \mathcal{T}$ and $a, b \in T$ for
$\lambda = \max(\aleph_0, |B|)$, and let $i \colon D_2 \hookrightarrow T$ send
$0 \mapsto a$, $1 \mapsto b$. Right orthogonality of $T$ to $u$ extends $if$ to
a unique $g \colon B \to T$. Since $S := g[B] \cup \{a,b\}$ has size
$\le \lambda$, a clopen separation gives a continuous retraction
$r \colon S \to D_2$ with $ri = 1_{D_2}$, so $rg$ extends $f$. For uniqueness,
any two extensions $h_1, h_2 \colon B \to D_2$ of $f$ give extensions
$ih_1, ih_2$ of $if$, whence $ih_1 = ih_2$ and thus $h_1 = h_2$ by injectivity
of $i$.
\end{proof}

\begin{theorem}\label{thm:08:top}
In $\ZFC$, there exists a full replete limit-closed subcategory
$\mathcal{C} \subseteq \Top$ such that
$D_2 \in H_\perp(\mathcal{C})^\perp \setminus \mathcal{C}$. In particular,
$\mathcal{C}$ is not a right orthogonality class.
\end{theorem}

\begin{proof}
By Trnková's construction as presented in Koubek~\cite[pp.~662--663]{Koubek},
$\ZFC$ supplies a stiff proper class $\mathcal{M}$ of paracompact Hausdorff spaces. Discard $\varnothing$ and
one-point spaces; every remaining $M \in \mathcal{M}$ is connected (a clopen
bipartition would yield a nonconstant nonidentity self-map) and completely
regular (being paracompact Hausdorff). If $\mathcal{M}$ satisfies the
separation hypothesis of \cref{lem:08:separation}, apply
\cref{lem:08:limit-closure,lem:08:separation} directly; otherwise, apply them
to the new stiff proper class produced by \cref{prop:08:circles} below.
\end{proof}

\subsection{Long circles from a stiff family}
\label{subsec:08:circles}

\begin{proposition}\label{prop:08:circles}
Let $\mathcal{M}$ be a stiff proper class (definable with set parameters) of
nondegenerate connected completely regular Hausdorff spaces. If $\mathcal{M}$
fails the separation condition of \cref{lem:08:separation}, then there exists a
stiff proper class $\mathcal{T}$ of connected Hausdorff spaces satisfying that
condition. If every member of $\mathcal{M}$ is compact, every member of
$\mathcal{T}$ can also be taken compact.
\end{proposition}

Failure of the separation condition provides an infinite cardinal $\mu$ such
that for every $M \in \mathcal{M}$ and distinct $x, y \in M$, there exists a
subspace $\{x, y\} \subseteq S \subseteq M$ of size $|S| \le \mu$ in which no
clopen set separates $x$ and $y$.

Fix an infinite cardinal $\kappa > \mu$ and put $\theta = \kappa + \kappa$.
Given pairwise distinct spaces $M_\alpha \in \mathcal{M}$ ($\alpha < \theta$)
with distinct marked points $a_\alpha, b_\alpha \in M_\alpha$, define in
$P = \prod_{\alpha < \theta} M_\alpha$ the vertices $v_\gamma$ ($\gamma \le \theta$)
by $(v_\gamma)_\alpha = b_\alpha$ for $\alpha < \gamma$ and
$(v_\gamma)_\alpha = a_\alpha$ for $\alpha \ge \gamma$. The \emph{$\alpha$th
piece} is the copy of $M_\alpha$ in $P$ obtained by varying only coordinate
$\alpha$ of $v_\alpha$ (joining $v_\alpha$ to $v_{\alpha+1}$). Let
$L \subseteq P$ be the union of all pieces and vertices with the subspace
topology, and let $Y$ be the quotient of $L$ identifying $v_0$ with $v_\theta$.

Notice that $L$ is closed in $P$:
\begin{equation}\label{eq:08:L-closed}
  L = \bigcap_{\alpha < \beta < \theta}
  \bigl( \{x \in P : x_\alpha = b_\alpha\} \cup \{x \in P : x_\beta = a_\beta\} \bigr).
\end{equation}
Each interval $[v_\xi, v_\zeta] \subseteq L$ is closed and connected (by
transfinite induction, using $v_\gamma \to v_\delta$ as $\gamma \uparrow \delta$
at limits), and any continuous map from $[v_\xi, v_\zeta]$ to a Hausdorff space
that is constant on every piece is constant on the whole interval. Because
$\{v_0, v_\theta\}$ is finite in the Hausdorff space $L$, the quotient map
$L \to Y$ is closed, $Y$ is connected and Hausdorff, each piece embeds as a
closed subspace, and $Y$ is compact whenever all $M_\alpha$ are compact.

Let $U_i \subseteq Y$ be the $i$th piece with its endpoints removed; the $U_i$
are pairwise disjoint and open in $Y$. For any $0 < i < \kappa < j < \theta$,
removing $U_i \cup U_j$ disconnects $Y$ into two clopen arcs separating
$v_0 = v_\theta$ from $v_\kappa$:
\begin{equation}\label{eq:08:arcs}
  Y \setminus (U_i \cup U_j)
  = [v_{i+1}, v_j] \;\amalg\; \bigl([v_{j+1}, v_\theta] \cup [v_0, v_i]\bigr).
\end{equation}
\begin{center}
\begin{tikzpicture}[scale=1.05, every node/.style={font=\small}]
  \draw[very thick, LinkBlue] (70:1.65) arc (70:-70:1.65);
  \draw[very thick, CiteGreen] (110:1.65) arc (110:250:1.65);
  \draw[dashed, gray!70, thick] (70:1.65) arc (70:110:1.65);
  \draw[dashed, gray!70, thick] (-70:1.65) arc (-70:-110:1.65);
  \fill (180:1.65) circle (2.2pt) node[left=4pt] {$v_0 = v_\theta$};
  \fill (0:1.65) circle (2.2pt) node[right=4pt] {$v_\kappa$};
  \node[above=4pt, gray!80!black] at (90:1.65) {omitted $U_i$ ($0 < i < \kappa$)};
  \node[below=4pt, gray!80!black] at (-90:1.65) {omitted $U_j$ ($\kappa < j < \theta$)};
  \node[CiteGreen!85!black, left=14pt] at (145:1.65) {$[v_{j+1}, v_\theta] \cup [v_0, v_i]$};
  \node[LinkBlue, right=14pt] at (35:1.65) {$[v_{i+1}, v_j]$};
\end{tikzpicture}
\end{center}

For each $i < \theta$, the cut chain $K_i := Y \setminus U_i$ is the union of
the closed intervals $[v_{i+1}, v_\theta]$ and $[v_0, v_i]$ glued at
$v_\theta = v_0$. For each $j \neq i$, define a continuous map
$p^i_j \colon K_i \to M_j$ by $\pi_j$ on $[v_{i+1}, v_\theta]$ and constant
$b_j$ on $[v_0, v_i]$ if $j > i$, and by constant $a_j$ on
$[v_{i+1}, v_\theta]$ and $\pi_j$ on $[v_0, v_i]$ if $j < i$. The family
$(p^i_j)_{j \neq i}$ separates points of $K_i$, and for any
$z \in M_j \setminus \{a_j, b_j\}$, the unique point of $K_i$ mapped to $z$ by
$p^i_j$ is the copy of $z$ in $U_j$.

\begin{lemma}\label{lem:08:claimA}
For any $M \in \mathcal{M}$, a nonconstant continuous map $h \colon M \to Y$
exists only when $M = M_j$ for some $j < \theta$, in which case $h$ is the
canonical inclusion of the $j$th piece.
\end{lemma}

\begin{proof}
If $h[M]$ met both $U_0$ and $U_\kappa$, pick $x, y \in M$ mapping into $U_0$
and $U_\kappa$, and take a subspace $\{x, y\} \subseteq S \subseteq M$ of size
$\le \mu$ with no clopen separation of $x$ and $y$. Because
$|h[S]| \le \mu < \kappa$ and the $U_i$ are disjoint, some
$0 < i < \kappa < j < \theta$ satisfy $h[S] \cap (U_i \cup U_j) = \varnothing$;
pulling back~\cref{eq:08:arcs} separates $x$ and $y$ in $S$, a contradiction.
Hence $h[M] \subseteq K_i$ for $i = 0$ or $i = \kappa$.

By stiffness, $p^i_j h \colon M \to M_j$ ($j \neq i$) is constant whenever
$M_j \neq M$. Since $(p^i_j)_{j\neq i}$ separates points and $h$ is
nonconstant, $M = M_j$ for some $j \neq i$ with $p^i_j h = 1_{M_j}$. Thus $h$
matches the canonical inclusion on $M_j \setminus \{a_j, b_j\}$, which is dense
in the nondegenerate connected Hausdorff space $M_j$; Hausdorffness of $Y$
forces equality everywhere.
\end{proof}

\begin{lemma}\label{lem:08:claimB}
Every continuous map $g \colon Y \to M$ with $M \in \mathcal{M}$ is constant.
\end{lemma}

\begin{proof}
If $M \neq M_i$ for all $i < \theta$, then $g$ is constant on every piece and
hence on $Y$. If $M = M_i$, then $g$ is constant on every piece of $K_i$, hence
constant on $K_i$, so $g(v_i) = g(v_{i+1})$; because $a_i \neq b_i$,
$g|_{M_i}$ cannot be the identity and is therefore constant by stiffness.
\end{proof}

\begin{proof}[Proof of \cref{prop:08:circles}]
Assign to all positions $(\kappa, i)$ ($\kappa > \mu$ infinite cardinal,
$i < \kappa + \kappa$) distinct set-theoretic ranks realized in $\mathcal{M}$
via a definable ordinal pairing, ensuring that no homeomorphism type in
$\mathcal{M}$ appears at two positions. For each $\kappa > \mu$, the choices at
each position $i < \kappa + \kappa$ of a space $M_i \in \mathcal{M}$ of the
prescribed rank and distinct marked points $a_i, b_i \in M_i$ form a nonempty
set. Define $\mathcal{T}$ to consist of the circles $Y$ built from \emph{all}
such candidate sequences across all $\kappa > \mu$ (avoiding global choice).

Any subspace of a circle $Y$ of length $\theta = \kappa + \kappa$ of
cardinality $<\kappa$ misses some $U_i$ and $U_j$ with
$0 < i < \kappa < j < \theta$, so~\cref{eq:08:arcs} separates $v_0 = v_\theta$
from $v_\kappa$. Varying $\kappa > \mu$ verifies the separation hypothesis of
\cref{lem:08:separation}.

To prove stiffness, let $h \colon Y \to Y'$ be a continuous map between circles
of lengths $\theta, \theta'$. By \cref{lem:08:claimA}, each piece of $Y$ maps
either constantly or by the identity onto a piece of $Y'$ of the same type. If
$\theta \neq \theta'$, the circles share no piece types, so $h$ is constant.
Suppose $\theta = \theta'$ and $h$ is nonconstant; then at least one piece maps
by the identity. If some target piece at position $i$ were missed by all
identity-mapped source pieces, then for any $z \in U'_i$, complete regularity
of $M'_i$ would give a continuous $w \colon Y' \to [0,1]$ equal to $1$ at $z$
and $0$ on $K'_i$. Then $wh$ is constant on every piece of $Y$ and vanishes on
the identity-mapped piece, so $wh \equiv 0$ and $z \notin h[Y]$. Varying
$z \in U'_i$ yields $h[Y] \subseteq K'_i$; by \cref{lem:08:claimB}, every
$p^{\prime i}_j h$ is constant, forcing $h$ to be constant, a contradiction.

Thus every target piece receives the identity from the source piece at the same
position, so $M_i = M'_i$ for all $i$. Every successor vertex $v_{\alpha+1}$ is
the unique intersection of adjacent pieces and maps to $v'_{\alpha+1}$, and
taking limits fixes all limit vertices including $v_\theta = v_0$. Hence the
markings coincide, $Y = Y'$, and $h = 1_Y$. Distinct lengths give
non-homeomorphic circles, so $\mathcal{T}$ is a stiff proper class, compact
whenever $\mathcal{M}$ is.
\end{proof}

\subsection{The compact Hausdorff variant}
\label{subsec:08:comphaus}

\begin{theorem}\label{thm:08:comphaus}
In $\CompHaus$, every full replete limit-closed subcategory is a right
orthogonality class if and only if $\VP$ holds.
\end{theorem}

\begin{proof}
($\VP \Rightarrow$) By Marra and Reggio~\cite{MarraReggio}, $\CompHaus^\op$ is
algebraic with countable arities and therefore locally presentable. Limit
closure of $\mathcal{C} \subseteq \CompHaus$ dualizes to colimit closure of
$\mathcal{C}^\op \subseteq \CompHaus^\op$, which under $\VP$ makes
$\mathcal{C}^\op$ coreflective~\cite[Theorem~6.28]{AR}, hence $\mathcal{C}$
reflective in $\CompHaus$. \Cref{lem:03:units}(1) then presents $\mathcal{C}$
as the right orthogonality class of its reflection units.

($\neg\VP \Rightarrow$) Under $\neg\VP$, the rigid proper class of graphs from
\cref{thm:06:main} transfers via Rosický and
Trnková~\cite[Remarks~2--3]{RosickyTrnkova} to a stiff proper class
$\mathcal{M}$ of nondegenerate compact Hausdorff spaces. Replacing
$\mathcal{M}$ via \cref{prop:08:circles} if needed yields a stiff proper class
$\mathcal{T}$ of compact Hausdorff spaces satisfying \cref{lem:08:separation}.
Applying \cref{lem:08:limit-closure} gives a limit-closed
$\mathcal{C} \subseteq \CompHaus$ with $D_2 \notin \mathcal{C}$. In
\cref{lem:08:separation}, for any $u \colon A \to B$ in $\CompHaus$, the
subspace $S = g[B] \cup \{a,b\}$ is compact Hausdorff and $r \colon S \to D_2$
is continuous, so $D_2 \in H_\perp(\mathcal{C})^\perp \setminus \mathcal{C}$ in
$\CompHaus$.
\end{proof}

\begin{remark}\label{rem:08:comphaus-wvp}
Applying \cref{prop:01:wvp} to $\CompHaus^\op$ shows that under $\WVP$, every
subcategory of $\CompHaus$ \emph{already given as a right orthogonality class}
is reflective; starting only from limit closure raises the exact strength to
$\VP$. Note also that in \cref{thm:08:top}, the existence half of
\cref{lem:08:separation} shows that $D_2$ passes all common injectivity tests
for $\mathcal{C}$ as well, so $\mathcal{C}$ is not an injectivity class and
cannot be used for \cref{prob:10}.
\end{remark}

\begin{proof}[Proof of \cref{thm:08:main}]
Combine \cref{prop:08:a,thm:08:top,thm:08:comphaus}.
\end{proof}

\section{Duplicate of Problem~V}
\label{prob:09}

\subsection{Identification with Problem~V}
\label{subsec:09:main}

As recorded in the authors' errata~\cite{ARErrata}, Problem~9 on page~297
of~\cite{AR} is a verbatim repetition of Problem~5 on page~296: both ask
whether, in $\Ab$, every full replete limit-closed subcategory is reflective
and every full replete subcategory closed under small products and retracts is
weakly reflective. Both parts are equivalent to $\WVP$ by \cref{thm:05:main} in
\cref{prob:05}.

\section{From injectivity classes to orthogonality classes}
\label{prob:10}

\subsection{Statement and equivalence with weak Vopěnka's principle}
\label{subsec:10:main}

Problem~10 of~\cite[p.~297]{AR} asks whether, in every locally presentable
category $\mathcal{K}$, every injectivity class $\mathcal{C} \subseteq \mathcal{K}$
closed under ambient equalizers is a right orthogonality class $S^\perp$ (for
some possibly different class $S$ of morphisms). Write $P_{10}$ for this
assertion. The implication $\WVP \Rightarrow P_{10}$ is an immediate
consequence of~\cite[Theorem~6.22]{AR}; we prove the converse, establishing an
exact equivalence with $\WVP$.

\begin{theorem}\label{thm:10:main}
The assertion $P_{10}$ is equivalent to $\WVP$.
\end{theorem}

\pstep{Idea of the converse}
Under $\neg\WVP$, Przeździecki's nonreflective orthogonality class in $\Ab$
(\cref{prop:05:prz}) yields, inside a presheaf category $\mathcal{P}$, a right
orthogonality class $\mathcal{E}$ with \emph{no weakly initial object}
(\cref{lem:10:no-weak-init}). In a presheaf category $\mathcal{K}$ of
set-indexed families of $\mathcal{E}$-objects equipped with transition objects
$q_{ij} \colon Q_{ij} \to P_i$, we carve out a right orthogonality class
$\mathcal{O}$ whose axioms force every nonempty-index object $Y$ to carry a
\emph{canonical distinguished index} $j_Y \in I_Y$ preserved by all morphisms
(\cref{lem:10:distinguished}). Imposing a single injectivity test excludes the
empty-index object $0$ to form $\mathcal{C} = \mathcal{O} \setminus \{0\}$.
The distinguished index survives in every equalizer, so $\mathcal{C}$ is an
injectivity class closed under equalizers. Yet the only morphisms that could
exclude $0$ by orthogonality are $0 \to B$ ($I_B \neq \varnothing$), which
would require $|\mathcal{K}(B, Z)| = 1$ for every $Z \in \mathcal{C}$---an
impossibility because $\mathcal{E}$ has no weakly initial object
(\cref{lem:10:no-test}).

\begin{proof}[Proof of $\WVP \Rightarrow P_{10}$]
Every injectivity class is closed under small products, so adding equalizer
closure gives closure under all small limits. Under $\WVP$, every full replete
limit-closed subcategory of a locally presentable category is
reflective~\cite[Theorem~6.22]{AR}, and \cref{lem:03:units}(1) presents it as
the right orthogonality class of its reflection units.
\end{proof}

\subsection{A right orthogonality class with no weakly initial object}
\label{subsec:10:no-weak-init}

\begin{lemma}\label{lem:10:no-weak-init}
Assume $\neg\WVP$. There exist a small category $D$ and a right orthogonality
class $\mathcal{E} \subseteq \mathcal{P} := \widehat{D}$ (hence closed under
all small limits, including the terminal presheaf $1$) such that
\begin{equation}\label{eq:10:no-weak-init}
  \forall R \in \mathcal{E} \quad \exists P \in \mathcal{E} \quad
  \mathcal{P}(R, P) = \varnothing.
\end{equation}
\end{lemma}

\begin{proof}
By \cref{prop:05:prz}, take a right orthogonality class
$\mathcal{A} = S^\perp \subseteq \Ab$ and an abelian group $X$ with no
$\mathcal{A}$-reflection. In the coslice $\mathcal{B} = (X \downarrow \Ab)$, an
object $a \colon X \to A$ is right orthogonal to $X \amalg u$ ($u \in S$) if
and only if $A \in \{u\}^\perp$, so $(X \downarrow \mathcal{A})$ is a complete
right orthogonality class in $\mathcal{B}$ with no initial object (which would
be an $\mathcal{A}$-reflection of $X$) and hence no weakly initial object by
\cref{lem:01:freyd}.

Since $\mathcal{B}$ is the category of models of the finitary equational theory
of abelian groups with constants $\{c_x : x \in X\}$ obeying $c_0 = 0$ and
$c_{x+y} = c_x + c_y$, it is locally finitely presentable and embeds as a full
reflective subcategory $N \colon \mathcal{B} \hookrightarrow \mathcal{P} = \widehat{D}$.
By \cref{lem:03:units}(2), the replete essential image $\mathcal{E}$ of
$(X \downarrow \mathcal{A})$ is a right orthogonality class in $\mathcal{P}$
satisfying~\cref{eq:10:no-weak-init}.
\end{proof}

\subsection{The counterexample in a presheaf category}
\label{subsec:10:counterexample}

Keep $\mathcal{E} \subseteq \mathcal{P} = \widehat{D}$ from
\cref{lem:10:no-weak-init}. Define $\mathcal{K}$ to be the category whose
objects are triples
\[
  Y = \bigl(I_Y,\ (P_i^Y)_{i \in I_Y},\ (q_{ij}^Y \colon Q_{ij}^Y \to P_i^Y)_{(i,j) \in I_Y^2}\bigr),
\]
where $I_Y$ is a set, $P_i^Y, Q_{ij}^Y \in \mathcal{P}$, and
$q_{ij}^Y \in \Mor(\mathcal{P})$; morphisms $Y \to Z$ consist of a function
$h \colon I_Y \to I_Z$ together with presheaf morphisms
$P_i^Y \to P_{h(i)}^Z$ and $Q_{ij}^Y \to Q_{h(i),h(j)}^Z$ commuting with $q$.

The category $\mathcal{K}$ is equivalent to a presheaf category (hence locally
finitely presentable): introduce an index sort $I$ and sorts $P_d, Q_d$
($d \in \Ob(D)$) representing $\coprod_i P_i(d)$ and $\coprod_{i,j} Q_{ij}(d)$,
with unary projections $P_d \to I$, $Q_d \to P_d$, $Q_d \to I$, and restriction
maps along arrows of $D$. Small limits in $\mathcal{K}$ are therefore computed
sortwise, and the object $0$ with $I_0 = \varnothing$ is strictly initial.

Let $\mathcal{O} \subseteq \mathcal{K}$ be the full subcategory of objects $Y$
satisfying:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $P_i^Y \in \mathcal{E}$ for every $i \in I_Y$;
  \item for every $R \in \mathcal{E}$, all $i, k \in I_Y$, and all morphisms
    $a \colon R \to P_i^Y$ and $b \colon R \to P_k^Y$, there exists a
    \emph{unique} triple $(j, s, t)$ with $j \in I_Y$ making both triangles
    commute:
    \begin{equation}\label{eq:10:lift}
    \begin{tikzcd}[column sep=large, row sep=small, baseline=(current bounding box.center)]
      & Q_{ij}^Y \ar[d, "q_{ij}^Y"] & & Q_{kj}^Y \ar[d, "q_{kj}^Y"] \\
      R \ar[ur, dashed, "s"] \ar[r, "a"'] & P_i^Y, &
      R \ar[ur, dashed, "t"] \ar[r, "b"'] & P_k^Y.
    \end{tikzcd}
    \end{equation}
\end{enumerate}
Set $\mathcal{C} = \{Y \in \mathcal{O} : I_Y \neq \varnothing\}$.

\begin{lemma}\label{lem:10:inj}
The subcategory $\mathcal{O}$ is a right orthogonality class in $\mathcal{K}$,
and $\mathcal{C}$ is an injectivity class in $\mathcal{K}$.
\end{lemma}

\begin{proof}
For $U \in \mathcal{P}$, let $J(U) \in \mathcal{K}$ have a single index $*$,
$P_* = U$, and $Q_{**} = 0_{\mathcal{P}}$ (initial presheaf). Then
$\mathcal{K}(J(U), Y) \cong \coprod_{i \in I_Y} \mathcal{P}(U, P_i^Y)$, so if
$\mathcal{E} = S^\perp$, right orthogonality to $\{J(u) : u \in S\}$ expresses
condition~(1) fiber by fiber.

For condition~(2), for each $R \in \mathcal{E}$ define an inclusion
$d_R \colon A_R \to B_R$ in $\mathcal{K}$ where $A_R$ has indices $\{0,1\}$,
$P_0 = P_1 = R$, and all $Q$-components initial, while $B_R$ adds index $2$
with $P_2 = 0_{\mathcal{P}}$ and sets $Q_{02} = Q_{12} = R$ with
$q_{02} = q_{12} = 1_R$ (all other $Q$-components initial). Morphisms
$A_R \to Y$ correspond bijectively to tuples $(i, k, a, b)$, and extensions to
$B_R$ correspond bijectively to triples $(j, s, t)$ solving~\cref{eq:10:lift}.
Thus $\mathcal{O} = (\{J(u) : u \in S\} \cup \{d_R : R \in \mathcal{E}\})^\perp$.

Since right orthogonality to any morphism $w \colon A \to B$ in a category with
pushouts is equivalent to injectivity with respect to $w$ and the codiagonal
$\nabla \colon B \amalg_A B \to B$, $\mathcal{O}$ is an injectivity class.
Adding $v \colon 0 \to J(0_{\mathcal{P}})$ enforces $I_Y \neq \varnothing$
(as $\mathcal{K}(0, Y)$ is a singleton and
$\mathcal{K}(J(0_{\mathcal{P}}), Y) \cong I_Y$), presenting $\mathcal{C}$ as an
injectivity class.
\end{proof}

\begin{lemma}\label{lem:10:distinguished}
Every $Y \in \mathcal{C}$ carries a distinguished index $j_Y \in I_Y$ preserved
by every morphism in $\mathcal{C}$. Consequently, $\mathcal{C}$ is closed under
ambient equalizers in $\mathcal{K}$.
\end{lemma}

\begin{proof}
Setting $k = i$ and $b = a$ in~\cref{eq:10:lift}, symmetry forces $s = t$, so
every $a \colon R \to P_i^Y$ ($R \in \mathcal{E}$) has a unique lift $(j, s)$
with $q_{ij}^Y s = a$. For each $i \in I_Y$, take $R = P_i^Y$ and
$a = 1_{P_i^Y}$ to obtain $(j_i, s_i)$. Given $i, k \in I_Y$, apply
\cref{eq:10:lift} to $R = P_i^Y \times P_k^Y \in \mathcal{E}$ with the
projections $\pi_i, \pi_k$; their unique individual lifts $(j_i, s_i \pi_i)$
and $(j_k, s_k \pi_k)$ must share the same index $j$, forcing $j_i = j_k$.
Since $I_Y \neq \varnothing$, this defines a single index $j_Y \in I_Y$.

For any morphism $h \colon Y \to Z$ in $\mathcal{C}$ and $i \in I_Y$ with
component $a \colon P_i^Y \to P_{h(i)}^Z$, both the image of $s_i^Y$ under $h$
(index $h(j_Y)$) and $s_{h(i)}^Z a$ (index $j_Z$) lift $a$; uniqueness gives
$h(j_Y) = j_Z$. Hence the equalizer of the index functions of any parallel pair
in $\mathcal{C}$ contains $j_Y$ and is nonempty. Since $\mathcal{O}$ is closed
under small limits and the index set of an equalizer in $\mathcal{K}$ is the
equalizer of the index functions, $\mathcal{C}$ is closed under equalizers.
\end{proof}

\begin{lemma}\label{lem:10:no-test}
For every $B \in \mathcal{K}$ with $I_B \neq \varnothing$, there exists
$Z \in \mathcal{C}$ such that $|\mathcal{K}(B, Z)| \neq 1$.
\end{lemma}

\begin{proof}
For each $P \in \mathcal{E}$, let $M_P \in \mathcal{C}$ have a single index
$*$ with $P_* = Q_{**} = P$ and $q_{**} = 1_P$. If
$\mathcal{K}(B, M_P) = \varnothing$ for some $P \in \mathcal{E}$, we are done.
Assume otherwise that $\mathcal{K}(B, M_P) \neq \varnothing$ for every
$P \in \mathcal{E}$. Then
\begin{equation}\label{eq:10:no-hom}
  \mathcal{P}(R, P_i^B) = \varnothing \qquad (i \in I_B,\ R \in \mathcal{E}),
\end{equation}
since composing a morphism $R \to P_i^B$ with the $i$th component of a morphism
$B \to M_P$ would contradict~\cref{eq:10:no-weak-init}.

Fix $i_0 \in I_B$ and define $Z \in \mathcal{K}$ with
$I_Z = I_B \amalg \{*\}$ and $P_z^Z = 1 \in \mathcal{E}$ for all $z \in I_Z$.
Put $W_i = P_i^B$ ($i \in I_B$) and $W_* = P_{i_0}^B$, and set
$Q_{z,*}^Z = 1$ and $Q_{z,j}^Z = W_z$ for $j \neq *$, with all maps $q$ the
unique maps to $1$. By~\cref{eq:10:no-hom}, no $R \in \mathcal{E}$ maps into
$W_z$, so~\cref{eq:10:lift} is solved uniquely at $j = *$ by the terminal maps
$R \to 1$; hence $Z \in \mathcal{C}$. Now $\mathcal{K}(B, Z)$ contains at least
two distinct morphisms:
\begin{itemize}[leftmargin=1.6em]
  \item the constant-index morphism sending $i \mapsto *$ on indices with
    terminal maps on all components;
  \item the inclusion-index morphism sending $i \mapsto i$ on indices,
    $P_i^B \to 1$ on $P$-components, and
    $Q_{ij}^B \xrightarrow{q_{ij}^B} P_i^B = W_i$ on $Q$-components.
\end{itemize}
Because $I_B \neq \varnothing$, these two morphisms have distinct index
functions.
\end{proof}

\begin{proof}[Completion of the proof of \cref{thm:10:main}]
Assuming $\neg\WVP$, $\mathcal{C} \subseteq \mathcal{K}$ is an injectivity
class closed under equalizers (\cref{lem:10:inj,lem:10:distinguished}). Up to
isomorphism, the only morphisms in $\mathcal{K}$ to which the strict initial
object $0$ fails to be right orthogonal are $0 \to B$ with
$I_B \neq \varnothing$. For $0 \to B$ to belong to the common orthogonality
tests of $\mathcal{C}$, every $Z \in \mathcal{C}$ would need
$|\mathcal{K}(B, Z)| = 1$, ruled out by \cref{lem:10:no-test}. Thus
$0 \notin \mathcal{C}$ passes every common orthogonality test of $\mathcal{C}$,
refuting $P_{10}$.
\end{proof}

\section{Epimorphic quotients in accessible categories}
\label{prob:11}

\subsection{Statement and main results}
\label{subsec:11:main}

A \emph{quotient} of an object $A$ in a category $\mathcal{K}$ is an
epimorphism $e \colon A \to B$, with two quotients $e, e'$ identified if
$e' = ie$ for an isomorphism $i$. Problem~11 of~\cite[p.~297]{AR} asks:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item Is every accessible category co-wellpowered with respect to strong
    epimorphisms? (Write $P_{11a}$.)
  \item What is the status of the assertion that every accessible category is
    co-wellpowered with respect to all epimorphisms? (Write $P_{11b}$.)
\end{enumerate}

For part~(a), \cite[Corollary~6.8]{AR} records $\VP \Rightarrow P_{11a}$; we
show that $P_{11a}$ holds unconditionally in $\ZFC$. For part~(b), the known
bounds are $\SC_\infty \Rightarrow P_{11b} \Rightarrow M_\infty$
(see~\cite[Example~A.19]{AR}, Makkai--Paré~\cite[Proposition~6.2.2 and Theorem~6.3.8]{MakkaiPare},
and the discussion following~\cite[Corollary~7.6]{BCMR}, where Corollary~7.6
itself is stated for supercompact cardinals); we sharpen the
upper bound to $\ASC_\infty$.

\begin{theorem}\label{thm:11:main}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $P_{11a}$ holds in $\ZFC$ (and extends to all extremal epimorphisms).
  \item $\ASC_\infty \implies P_{11b} \implies M_\infty$.
\end{enumerate}
\end{theorem}

\pstep{Strategy}
Part~(a) is immediate from the pure-monomorphism factorization
$A \xrightarrow{u} C \xrightarrow{m} B$ (\cref{subsec:11:strong}): if $e = mu$
is extremal (or strong) epic, then $m$ must be an isomorphism, bounding $B$ by
the set of $\gamma$-presentable objects. For general epimorphisms in part~(b),
we use a positive-atomic analogue of Beth definability (\cref{subsec:11:bound}):
if $e \colon A \to B$ is epic in $\Mod(T)$, then two copies $D^0, D^1$ of the
positive atomic diagram of $B$ identifying $e[A]$ cannot disagree at any
$b \in B$. Under compactness for $L_{\theta,\theta}$ (supplied by
$\ASC_\infty$), an unsatisfiable subset of size $<\kappa$ yields an
existential conjunction of $<\kappa$ atoms over $<\kappa$ parameters from $A$
that uniquely defines $b$ in $B$. Counting such descriptions bounds $|B|$, and
the same descriptions show that sufficiently high-rank pure epimorphisms are
isomorphisms (\cref{cor:11:rank}).

\subsection{Part~(a): strong epimorphic quotients in \texorpdfstring{$\ZFC$}{ZFC}}
\label{subsec:11:strong}

Let $\mathcal{K}$ be $\lambda$-accessible and fix $A \in \mathcal{K}$. By
Adámek and Rosický~\cite[Proposition~2.29 and the remark after
Theorem~2.33]{AR}, there is a regular cardinal $\gamma \ge \lambda$ (chosen
so that $A$ is $\gamma$-presentable and $\mathcal{K}$ is $\gamma$-accessible)
such that every morphism $e \colon A \to B$ factors as
\begin{equation}\label{eq:11:pure-fac}
  A \xrightarrow{\ u\ } C \xrightarrow{\ m\ } B,
\end{equation}
where $C$ is $\gamma$-presentable and $m$ is a $\lambda$-pure monomorphism.

\begin{theorem}\label{thm:11:strong}
In $\ZFC$, every object of an accessible category has only a set of strong
(indeed, extremal) epimorphic quotients up to isomorphism.
\end{theorem}

\begin{proof}
Factor an extremal (in particular, strong) epimorphism $e \colon A \to B$ as
$e = mu$ in~\cref{eq:11:pure-fac}. Since $m$ is monic, extremality of $e$
forces $m$ to be an isomorphism (for strong epimorphisms, lifting $e$ against
$m$ with bottom map $1_B$ yields a right inverse $d$ to $m$, whence
$dm = 1_C$). Thus $B \cong C$ is $\gamma$-presentable. Because the
$\gamma$-presentable objects form a set up to isomorphism and $\mathcal{K}$ is
locally small, $A$ has only a set of extremal epimorphic quotients.
\end{proof}

\begin{remark}\label{rem:11:alt}
Alternatively, \cref{thm:11:strong} for strong epimorphisms follows from
\cref{cor:03:strong-mod} combined with the basic-theory presentation of
accessible categories~\cite[Theorem~5.35]{AR}.
\end{remark}

\begin{lemma}\label{lem:11:pure}
In a $\lambda$-accessible category, every object has only a set of epimorphic
quotients if and only if every object has only a set of $\lambda$-pure
epimorphic quotients.
\end{lemma}

\begin{proof}
One direction is trivial. Conversely, in~\cref{eq:11:pure-fac}, if $e = mu$ is
epic then $m$ is a $\lambda$-pure epimorphism. There are only a set of
isomorphism classes of pairs $(C, u)$ with $C$ $\gamma$-presentable, and
composing $u$ with representatives of the $\lambda$-pure epimorphic quotients
of $C$ accounts for all epimorphic quotients of $A$.
\end{proof}

\subsection{Part~(b): compactness and cardinal bounds for codomains}
\label{subsec:11:bound}

Let $\theta$ be a regular cardinal, $\Sigma$ a one-sorted finitary relational
signature, and $T$ an $L_{\theta,\theta}(\Sigma)$-theory; we consider nonempty
models of $T$ and all homomorphisms. Suppose a regular cardinal
$\kappa \ge \theta$ satisfies the following compactness property (including
after expansion by arbitrary sets of constants): every unsatisfiable set of
$L_{\theta,\theta}$-sentences has an unsatisfiable subset of cardinality
$<\kappa$.

\begin{lemma}[Positive-atomic implicit definability]\label{lem:11:description}
Under the compactness assumption above, let $e \colon A \to B$ be an
epimorphism in $\Mod(T)$. For every $b \in B$, there exist a subset
$P \subseteq A$ of size $<\kappa$, auxiliary variables $\bar{z}$ of length
$<\kappa$, and a set $D(\bar{x}, y, \bar{z})$ of fewer than $\kappa$ atomic
formulas such that in every $Z \in \Mod(T)$, for any homomorphism
$h \colon A \to Z$, there is at most one $y \in Z$ satisfying
$\exists \bar{z}\,\bigwedge D(h[P], y, \bar{z})$, and in $B$ (for $h = e$)
this unique element is $y = b$.
\end{lemma}

\begin{proof}
If $b = e(a)$ for some $a \in A$, take $D$ to be the single equation $y = x$.
Assume $b \notin e[A]$. Introduce two disjoint copies $\{c_x^0 : x \in B\}$ and
$\{c_x^1 : x \in B\}$ of constant symbols for $B$, and let $D^\ell$
($\ell \in \{0,1\}$) be the positive atomic diagram of $B$ in $c^\ell$. An
interpretation of $c^\ell$ in a $T$-model $Z$ satisfies $D^\ell$ if and only if
it defines a homomorphism $B \to Z$. Because $e$ is epic in $\Mod(T)$, the set
of sentences
\[
  \Gamma := T \cup D^0 \cup D^1
  \cup \{c_{e(a)}^0 = c_{e(a)}^1 : a \in A\} \cup \{c_b^0 \neq c_b^1\}
\]
is unsatisfiable.

By compactness, $\Gamma$ has an unsatisfiable subset $H$ of size $<\kappa$. Let
$F \subseteq B$ consist of $b$ and all indices $x$ of constants $c_x^\ell$
appearing in $H$, let $Q \subseteq B$ be the set of indices of cross-copy
equations $c_q^0 = c_q^1$ in $H$ (picking for each $q \in Q$ a preimage
$a_q \in A$ with $e(a_q) = q$, and setting $P = \{a_q : q \in Q\}$), and let
$D$ be the set of atoms obtained by stripping copy superscripts from
$H \cap (D^0 \cup D^1)$. Then $|F|, |P|, |D| < \kappa$. Assigning variables
$\bar{x}$ to $Q$, $y$ to $b$, and $\bar{z}$ to $F \setminus (Q \cup \{b\})$,
the expression $\exists \bar{z}\,\bigwedge D(\bar{x}, y, \bar{z})$ is witnessed
at $y = b$ in $B$ by the elements of $F$ themselves. If any $Z \in \Mod(T)$
admitted two realizations with identical values on $\bar{x}$ and distinct
outputs $y_0 \neq y_1$, interpreting $c^0$ and $c^1$ by those two assignments
would produce a model of $H$, a contradiction.
\end{proof}

\begin{theorem}\label{thm:11:bound}
Under the compactness hypothesis of \cref{lem:11:description}, every
epimorphism $e \colon A \to B$ in $\Mod(T)$ satisfies
\[
  |B| \le \bigl(\max(|A|, |\Sigma|, \kappa)\bigr)^{<\kappa}.
\]
\end{theorem}

\begin{proof}
Index the variables of each description in \cref{lem:11:description} by
ordinals below $\kappa$, and record the list of atoms, the input positions with
their parameters in $A$, and the output position. Each record is a sequence of
length $<\kappa$ over an alphabet of size at most $\max(|A|, |\Sigma|, \kappa)$.
For fixed $e$, assigning to each $b \in B$ one such record is injective by
uniqueness of the output in $B$; counting records yields the bound.
\end{proof}

\begin{corollary}\label{cor:11:asc}
Assume $\ASC_\infty$. Then $P_{11b}$ holds.
\end{corollary}

\begin{proof}
Every accessible category $\mathcal{K}$ is equivalent to $\Mod(T)$ for an
$L_{\theta,\theta}$-theory $T$ in a one-sorted finitary relational signature
$\Sigma$ with nonempty models~\cite[\S7]{BCMR}: embed $\mathcal{K}$ via
restricted Yoneda into a presheaf category, replace restriction maps by their
graphs, collapse sorts into their disjoint union plus a distinguished singleton
sort, and axiomatize the sort partition and typing.

Under $\ASC_\infty$~\cite[Definition~2.3 and Proposition~2.4]{BTR}, choose a
regular $\kappa \ge \theta$ such that every proper $\kappa$-complete filter
extends to a $\theta$-complete ultrafilter. Then $L_{\theta,\theta}$ has the
compactness property required in \cref{thm:11:bound}: if every subset of
$\Gamma$ of size $<\kappa$ has a model, extending the $\kappa$-complete
upper-cone filter on $[\Gamma]^{<\kappa}$ to a $\theta$-complete ultrafilter
$U$ and applying Łoś's theorem to the ultraproduct produces a model of
$\Gamma$. By \cref{thm:11:bound}, codomains of epimorphisms out of any fixed
$A \in \Mod(T)$ have bounded cardinality, leaving only a set of epimorphic
quotients up to isomorphism.
\end{proof}

\subsection{Lower bound and higher-rank pure epimorphisms}
\label{subsec:11:lower}

\begin{proposition}[Adámek--Rosický~{\cite[Example~A.19]{AR}}]\label{prop:11:lower}
$P_{11b}$ implies $M_\infty$.
\end{proposition}

\begin{proof}
Suppose no measurable cardinal exists at or above an uncountable regular
cardinal $\lambda$. Adjoining a formal initial object $I$ to the category of
transitive models of Zermelo set theory with choice and $\lambda$-elementary
embeddings produces an accessible category in which, for a proper class of
limit cardinals $\eta$, there is at most one morphism from $V_\eta$ to any
target~\cite[Appendix~A.15--A.19]{AR} (any nontrivial $\lambda$-elementary
embedding $j \colon V_\eta \to M$ with critical point $\xi$ induces a
nonprincipal $\lambda$-complete ultrafilter $\{S \subseteq \xi : \xi \in j(S)\}$,
whose least-incompleteness partition yields a measurable cardinal $\ge \lambda$).
Every $I \to V_\eta$ is therefore epic, giving a proper class of quotients of
$I$.
\end{proof}

\begin{corollary}\label{cor:11:rank}
Assume $\ASC_\infty$. For every $\lambda$-accessible category $\mathcal{K}$,
there exists a regular cardinal $\nu \ge \lambda$ such that every $\nu$-pure
epimorphism in $\mathcal{K}$ is an isomorphism.
\end{corollary}

(Compare Kanalas~\cite[Theorem~24]{Kanalas}, who proves that under $\SC_\infty$
all sufficiently high-rank pure morphisms in any accessible category are strict
monomorphisms, and in particular every high-rank pure epimorphism is an
isomorphism.)

\begin{proof}
Present $\mathcal{K}$ via restricted Yoneda on $\lambda$-presentable objects
and pass to the one-sorted relational presentation $\Mod(T)$ of
\cref{cor:11:asc} with compactness cardinal $\kappa$. Choose a regular
$\nu \ge \kappa$ sharply larger than $\lambda$, so $\mathcal{K}$ is
$\nu$-accessible~\cite[Chapter~2]{AR}.

Let $f \colon A \to B$ be a $\nu$-pure epimorphism. Given any $b \in B$, take
its description $\exists \bar{z}\,\bigwedge D(f(\bar{a}), y, \bar{z})$ from
\cref{lem:11:description}, involving fewer than $\kappa \le \nu$ parameters
$\bar{a}$ in $A$, witnesses in $B$, and atoms. Writing $A$ and $B$ as
$\nu$-directed colimits of $\nu$-presentable objects, lift $\bar{a}$ to a stage
$s \colon A_i \to A$ and factor $fs$ through a stage $t \colon B_j \to B$ via
$u \colon A_i \to B_j$ that also lifts all witnesses (including $b$) and
realizes all $<\nu$ atoms:
\[
\begin{tikzcd}[column sep=large]
  A_i \ar[r, "s"] \ar[d, "u"'] & A \ar[d, "f"] \\
  B_j \ar[r, "t"'] \ar[ur, dashed, "v"] & B.
\end{tikzcd}
\]
By $\nu$-purity of $f$, there exists $v \colon B_j \to A$ with $vu = s$. The
image $a' \in A$ under $v$ of the lifted witness for $b$ satisfies the same
description in $A$, so $f(a')$ satisfies the same description in $B$ as $b$,
forcing $f(a') = b$. Thus $Nf$ is componentwise surjective; being pure (hence
monic), $Nf$ is also componentwise injective, hence an isomorphism, and so is
$f$ by full faithfulness.
\end{proof}

\begin{proof}[Proof of \cref{thm:11:main}]
Combine \cref{thm:11:strong,cor:11:asc,prop:11:lower}.
\end{proof}

\section{Pure morphisms and regular monomorphisms}
\label{prob:12}

\subsection{Statement and two-chain construction}
\label{subsec:12:main}

Problem~12 of~\cite[p.~297]{AR} asks whether every $\lambda$-pure morphism in a
$\lambda$-accessible category is a regular monomorphism. Adámek, Hu, and
Tholen~\cite[pp.~6--8]{AHT} answered this negatively in $\ZFC$. We give an
explicit two-chain category in which directed colimits, finite presentability,
and purity can be checked directly by inspection.

\begin{theorem}[Adámek--Hu--Tholen~{\cite{AHT}}]\label{thm:12:main}
In $\ZFC$, there exists a small finitely accessible category $\mathcal{K}$
containing a noninvertible morphism $f \colon A_\omega \to B_\omega$ that is
both $\aleph_0$-pure and epic, and therefore not a regular monomorphism.
\end{theorem}

\pstep{Construction of $\mathcal{K}$}
Take objects $A_i, B_i$ for $i \in \{0, 1, \dots, \omega\}$, with no morphisms
from a higher index to a lower one. For $i \le j$, put
$[i,j) = \{k \in \mathbb{N} : i \le k < j\}$. With $\ast$ a distinguished
symbol, define the hom-sets by
\[
  \mathcal{K}(A_i, A_j) = \{\bullet\},\quad
  \mathcal{K}(A_i, B_j) = \{\bullet\},\quad
  \mathcal{K}(B_i, A_j) = [i,j),\quad
  \mathcal{K}(B_i, B_j) = [i,j) \amalg \{\ast\}.
\]
Composition is uniquely forced out of $A_i$; out of $B_i$, a numerical label
$k$ is \emph{absorbing} under postcomposition, while $\ast$ acts as a
\emph{pass-through} label taking the label of the second arrow (so the
composite along any path out of $B_i$ records the first numerical label
encountered, or $\ast$ if all arrows are $\ast$). Identities are $\bullet$ on
$A_i$ and $\ast$ on $B_i$. Schematically, $\mathcal{K}$ consists of two
parallel $\omega$-chains with diagonal ``switching'' arrows from the lower
chain to the upper chain:
\[
\begin{tikzcd}[column sep=large, row sep=large]
  A_0 \ar[r, "\bullet"] \ar[d, "\bullet"']
    & A_1 \ar[r, "\bullet"] \ar[d, "\bullet"']
    & A_2 \ar[r, "\bullet"] \ar[d, "\bullet"']
    & \cdots \ar[r]
    & A_\omega \ar[d, "f = \bullet"] \\
  B_0 \ar[r, "\ast"'] \ar[ur, "0" description]
    & B_1 \ar[r, "\ast"'] \ar[ur, "1" description]
    & B_2 \ar[r, "\ast"'] \ar[ur, "2" description]
    & \cdots \ar[r]
    & B_\omega.
\end{tikzcd}
\]
Here $f \colon A_\omega \to B_\omega$ is epic (the only arrow out of $B_\omega$
is $1_{B_\omega}$), noninvertible ($\mathcal{K}(B_\omega, A_\omega) = \varnothing$),
and yet $\aleph_0$-pure because any finite-stage arrow into $B_\omega$ carrying
a numerical label $k$ can already switch up to $A_\omega$ using the same label
$k$.

\subsection{Directed colimits, finite presentability, and purity}
\label{subsec:12:proof}

\begin{lemma}\label{lem:12:colimits}
The category $\mathcal{K}$ has all small directed colimits.
\end{lemma}

\begin{proof}
Let $D \colon I \to \mathcal{K}$ be indexed by a nonempty directed poset $I$.
Indices are nondecreasing along $I$. If a maximum index $n \le \omega$ is
attained, then $D$ has a cofinal tail at index $n$; since the only nonidentity
arrow at index $n$ is $A_n \to B_n$, the tail is eventually constant at either
$B_n$ or $A_n$, which is the colimit.

Suppose instead that the indices in $D$ are finite and unbounded.
\begin{itemize}[leftmargin=1.6em]
  \item \emph{All-$\ast$ tail.} If some $B$-stage $d \in I$ has only
    $\ast$-transitions leaving it, then all stages $d' \ge d$ are of type $B$
    with $\ast$-transitions. The colimit is $B_\omega$: no finite-index vertex
    admits a cocone; no cocone to $A_\omega$ exists because any numerical label
    $k$ at stage $d$ cannot factor through stages of index $>k$; and every leg
    to $B_\omega$ must have label $\ast$, matching $\mathcal{K}(B_\omega, -)$.
  \item \emph{Eventual numerical labels.} Otherwise, every $B$-stage $d \in I$
    has a transition with a numerical label $k_d$, which is unique (two
    distinct numerical labels would persist to a common upper bound, violating
    functoriality). Then $A_\omega$ is the colimit, with legs $k_d$ on
    $B$-stages and $\bullet$ on $A$-stages: for any cocone to $A_\omega$ or
    $B_\omega$, factoring through a finitely labeled transition forces every
    $B$-leg at $d$ to carry label $k_d$.
\end{itemize}
\end{proof}

\begin{lemma}\label{lem:12:fp}
The finitely presentable objects of $\mathcal{K}$ are precisely $A_i, B_i$
($i < \omega$), and they generate $\mathcal{K}$ under directed colimits. Hence
$\mathcal{K}$ is finitely accessible.
\end{lemma}

\begin{proof}
Eventually constant diagrams are trivially preserved. For an unbounded
finite-index diagram $D$:
\begin{itemize}[leftmargin=1.6em]
  \item for $A_i$ ($i < \omega$), $\mathcal{K}(A_i, D(-))$ is eventually a
    singleton, matching $\mathcal{K}(A_i, A_\omega)$ and
    $\mathcal{K}(A_i, B_\omega)$;
  \item for $B_i$ ($i < \omega$), each numerical label $k \ge i$ appears once
    the stage index exceeds $k$ and persists without merging; the label $\ast$
    survives in $\colim \mathcal{K}(B_i, D(-))$ if and only if $D$ has an
    all-$\ast$ tail, yielding $[i,\omega) \amalg \{\ast\} = \mathcal{K}(B_i, B_\omega)$
    in the first case and $[i,\omega) = \mathcal{K}(B_i, A_\omega)$ in the
    second.
\end{itemize}
Thus every $A_i, B_i$ ($i < \omega$) is finitely presentable. The chains
$(A_n)_{n<\omega}$ and $(B_n)_{n<\omega}$ (with $\ast$-transitions) have
colimits $A_\omega$ and $B_\omega$, and neither identity at index $\omega$
factors through a finite stage, so $A_\omega$ and $B_\omega$ are not finitely
presentable.
\end{proof}

\begin{proof}[Proof of \cref{thm:12:main}]
Consider any lifting square for $f \colon A_\omega \to B_\omega$ against a
morphism $g \colon P \to Q$ between finitely presentable objects:
\[
\begin{tikzcd}[column sep=large]
  P \ar[r, "u"] \ar[d, "g"'] & A_\omega \ar[d, "f"] \\
  Q \ar[r, "v"'] \ar[ur, dashed, "t"] & B_\omega.
\end{tikzcd}
\]
\begin{itemize}[leftmargin=1.6em]
  \item If $P = A_i$, choose any morphism $t \colon Q \to A_\omega$ (which
    exists since $Q$ has finite index); uniqueness out of $A_i$ gives $tg = u$.
  \item If $P = B_i$, let $k \in [i,\omega)$ be the numerical label of $u$, so
    $fu$ also has label $k$. If $g$ has a numerical label, then $vg$ keeps that
    label, which must equal $k$, so again any $t \colon Q \to A_\omega$ gives
    $tg = u$. If $g$ has label $\ast$, then $Q = B_j$ ($j \ge i$) and $vg$ has
    the label of $v$, which therefore equals $k \in [j,\omega)$; taking $t$
    with label $k$ gives $tg = u$.
\end{itemize}
Thus $f$ is $\aleph_0$-pure. As noted in \cref{subsec:12:main}, $f$ is epic and
noninvertible; since an epic regular monomorphism is an isomorphism, $f$ is not
a regular monomorphism.
\end{proof}

\begin{remark}\label{rem:12:comparison}
By contrast, every $\lambda$-pure morphism is a regular monomorphism in every
locally $\lambda$-presentable category~\cite[Proposition~2.31]{AR} and in every
$\lambda$-accessible category with pushouts~\cite[Corollary~1]{AHT}. Compare
also \cref{cor:11:rank}, where raising the rank $\nu$ eliminates noninvertible
$\nu$-pure epimorphisms under $\ASC_\infty$.
\end{remark}

\section{Local presentability of complete axiomatizable categories}
\label{prob:13}

\subsection{Statement, proof architecture, and conventions}
\label{subsec:13:main}

Problem~13 of~\cite[p.~297]{AR} asks whether every complete axiomatizable
category is locally presentable, where \emph{axiomatizable} means equivalent to
the category $\Mod(T)$ of all models of a set $T$ of sentences in some
infinitary logic $L_{\lambda,\lambda}(\Sigma)$ (for a set-sized signature
$\Sigma$) with all homomorphisms. Positive answers were previously established
under $\VP$~\cite[p.~297]{AR} (see also Adámek and
Rosický~\cite[p.~412]{AR1996}, which in $\ZFC$ already extracts a small dense
full subcategory via downward Löwenheim--Skolem) and under $\SC_\infty$
(Rosický~\cite[Theorem~1 and Remark~1(2)]{RosickyColimits}). We prove that the
answer is affirmative in $\ZFC$, using no large cardinals, ultrafilters, or
compactness principles.
(For comparison, a short independent proof under $\ASC_\infty$ is given in
\cref{subsec:13:asc}.)

\begin{theorem}\label{thm:13:main}
In $\ZFC$, let $\Sigma$ be a set-sized signature and $T$ a set of infinitary
first-order sentences over $\Sigma$. If $\mathcal{C} = \Mod(T)$ (with all
homomorphisms) is complete, then $\mathcal{C}$ is locally presentable.
\end{theorem}

For a small category $G$, let $\Sigma_G$ be the purely operational signature
whose sorts are $\Ob(G)$ and whose symbols are unary restriction operations
$p^* \colon h \to g$ for all $p \in G(g, h)$. Presheaves
$P \in \widehat{G} = \Set^{G^\op}$ are $\Sigma_G$-structures, and
$\Sigma_G$-homomorphisms between them are precisely natural transformations.
\Cref{thm:13:main} reduces to the following theorem inside $\widehat{G}$.

\begin{theorem}\label{thm:13:presheaf}
Let $G$ be a small category and let $\mathcal{D} \subseteq \widehat{G}$ be a
full replete subcategory satisfying:
\begin{enumerate}[label=\textup{(B\arabic*)}]
  \item $\mathcal{D}$ is closed under all small limits in $\widehat{G}$;
  \item there exist a regular cardinal $\chi$ and a set-sized
    $L_{\chi,\chi}(\Sigma_G)$-theory $S$ with $\Mod(S) = \mathcal{D}$.
\end{enumerate}
Then there exists a regular cardinal $\kappa$ such that $\mathcal{D}$ is closed
in $\widehat{G}$ under $\kappa$-directed colimits. Consequently, $\mathcal{D}$
is locally $\kappa$-presentable.
\end{theorem}

\pstep{Proof architecture}
The proof of \cref{thm:13:main} proceeds in five clean stages, with no
ultrafilters or large cardinals at any step:
\begin{center}
\begin{tikzpicture}[
  box/.style={draw=LinkBlue!55, fill=LinkBlue!4, rounded corners=3pt,
              align=center, font=\footnotesize, inner sep=4pt,
              minimum width=3.25cm, minimum height=1.05cm},
  arr/.style={-Latex, thick, LinkBlue!80},
  lbl/.style={font=\scriptsize, text=black!85}
]
  \node[box] (n1) at (0, 2.0) {Complete\\ $\mathcal{C} = \Mod(T)$};
  \node[box] (n2) at (5.3, 2.0) {$\mathcal{D} \subseteq \widehat{G}$\\ satisfying (B1)--(B2)};
  \node[box] (n3) at (10.6, 2.0) {Subalgebras\\ $H \subseteq (A^+)^J \Rightarrow H|_G \in \mathcal{D}$};
  \node[box] (n4) at (10.6, 0) {Reduced powers\\ $A^I/F \in \mathcal{D}$ ($\kappa_A$-compl.)};
  \node[box] (n5) at (5.3, 0) {$\kappa$-directed colimits\\ as equalizers in $\mathcal{D}$};
  \node[box] (n6) at (0, 0) {$\mathcal{D}$ locally\\ $\kappa$-presentable};

  \draw[arr] (n1) -- node[above=2pt, lbl]{\ref{subsec:13:rep}} (n2);
  \draw[arr] (n2) -- node[above=2pt, lbl]{\ref{subsec:13:powers}} (n3);
  \draw[arr] (n3) -- node[right=3pt, lbl]{\ref{subsec:13:redpow}} (n4);
  \draw[arr] (n4) -- node[above=2pt, lbl]{\ref{subsec:13:uniform}--\ref{subsec:13:colim}} (n5);
  \draw[arr] (n5) -- node[above=2pt, lbl]{\cite[Thm.~2.48]{AR}} (n6);
\end{tikzpicture}
\end{center}
First (\cref{subsec:13:rep}), restricted Yoneda on small submodels embeds
$\mathcal{C}$ fully faithfully into $\widehat{G}$, and tag-based translations
axiomatize its essential image $\mathcal{D}$ in $L_\chi(\Sigma_G)$ while
preserving completeness, giving~(B1) and~(B2). Second (\cref{subsec:13:powers}),
expanding any $A \in \mathcal{D}$ by \emph{all} small-arity functions into
$A^+$, every subalgebra $H \subseteq (A^+)^J$ is recovered as the equalizer of
a permutation group acting on an $L_\chi$-elementary thickening
$W \subseteq A^{J \times U}$, forcing $H|_G \in \mathcal{D}$. Third
(\cref{subsec:13:redpow}), for any sufficiently complete filter $F$, a small
$L_\chi$-elementary subalgebra of $(A^+)^I/F$ embeds into a genuine power
$(A^+)^J$, showing $A^I/F \in \mathcal{D}$ for every $\kappa_A$-complete $F$.
Fourth (\cref{subsec:13:uniform}), ranked back-and-forth types partition any
reduced product $\prod^F A_i$ into a \emph{set} of cells each equivalent to a
reduced power of a fixed representative $A(t)$, making the completeness bound
$\kappa$ uniform across all families in $\mathcal{D}$. Finally
(\cref{subsec:13:colim}), every $\kappa$-directed colimit in $\widehat{G}$
embeds as the equalizer of two morphisms between reduced products modulo the
$\kappa$-complete tail filter, putting the colimit in $\mathcal{D}$ by~(B1).

\subsubsection*{Logical and reduced-product conventions}
Write $L_\lambda$ for $L_{\lambda,\lambda}$. For a regular cardinal $\lambda$,
a \emph{$\lambda$-ary signature} $\Sigma$ has a set of sorts and sets of
operation and relation symbols of arities $<\lambda$; structures may have empty
sorts, and homomorphisms commute with operations and preserve relations forward.
Rewriting $\forall, \to$ via $\neg, \exists, \lor$, and replacing every
operation by its graph relation plus totality/functionality axioms, produces an
isomorphic model category in a purely relational signature, where every
sortwise subset carries an \emph{induced substructure} reflecting all relations.

For a family $(A_i)_{i\in I}$ of structures in a purely operational signature
and a proper filter $F$ on $I \neq \varnothing$, the \emph{reduced product}
$\prod^F_{i\in I} A_i$ has sort-$s$ elements given by equivalence classes $[f]$
of \emph{partial sections} $f$ with $\dom(f) \in F$ and $f(i) \in (A_i)_s$,
modulo agreement on some $X \in F$ contained in $\dom(f) \cap \dom(f')$. When
$F$ is $\theta$-complete, operations of arity $<\theta$ act coordinatewise on
the intersection of domains (unary operations need no extra completeness).
Partial sections gracefully handle empty sorts $(A_i)_s = \varnothing$ at some
coordinates.

\begin{remark}\label{rem:13:reduced-power}
When every $A_i$ equals a fixed structure $A$, $\prod^F A$ is naturally
isomorphic to the usual reduced power $A^I/F$ of total functions modulo $F$:
if $A_s = \varnothing$, both sides are empty in sort $s$ (since
$\varnothing \notin F$); if $A_s \neq \varnothing$, every partial section
extends arbitrarily to a total function $I \to A_s$.
\end{remark}

\subsection{Reduction to a presheaf category}
\label{subsec:13:rep}

Throughout this subsection, let $\Sigma$ be a purely relational $\lambda$-ary
signature, $T \subseteq L_\lambda(\Sigma)$ a set of sentences, and
$\mathcal{C} = \Mod(T)$. Let $\Phi_T$ be the set of all subformulas of
sentences in $T$. Choose an infinite cardinal
$\nu \ge \max(\lambda, |\Phi_T|, |\Sigma|)$ and set $\mu = 2^\nu$, so
$\mu^{<\lambda} = \mu$.

\begin{lemma}\label{lem:13:ls}
For every $\Sigma$-structure $X$ and subset $Z \subseteq X$ of size $\le \mu$,
there is an induced substructure $Y \subseteq X$ containing $Z$, of total size
$\le \mu$, elementary in $X$ for $\Phi_T$. In particular, $X \models T$ implies
$Y \models T$.
\end{lemma}

\begin{proof}
Apply \cref{lem:03:ls} with $\chi = \lambda$ and $\Phi = \Phi_T$.
\end{proof}

Let $G$ be a small skeleton of the full subcategory of $\mathcal{C}$ on models
of size $\le \mu$, and define the restricted Yoneda functor
$N \colon \mathcal{C} \to \widehat{G}$ by $N(X)(g) = \mathcal{C}(g, X)$.

\begin{lemma}[Common factorization]\label{lem:13:factor}
Let $X \in \mathcal{C}$. Given a family $(x_k \colon g_k \to X)_{k\in K}$ of at
most $\mu$ morphisms with $g_k \in G$ and a subset $Z \subseteq X$ of size
$\le \mu$, there exist $h \in G$, a morphism $z \colon h \to X$, and morphisms
$p_k \colon g_k \to h$ in $G$ such that:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $z p_k = x_k$ for every $k \in K$;
  \item $Z \subseteq \im(z)$;
  \item $z$ is injective and reflects all relations of $\Sigma$.
\end{enumerate}
\end{lemma}

\begin{proof}
Apply \cref{lem:13:ls} to $Z' = Z \cup \bigcup_{k\in K} \im(x_k)$ (of size
$\le \mu$) to get an induced submodel $Y \subseteq X$ of size $\le \mu$ with
$Y \models T$, pick an isomorphism $\iota \colon h \xrightarrow{\sim} Y$ with
$h \in G$, and set $z = (Y \hookrightarrow X) \circ \iota$ and
$p_k = \iota^{-1} x_k$.
\end{proof}

Taking $K = \varnothing$ and $Z = \{c\}$ in \cref{lem:13:factor} shows that
every element $c \in X$ has the form $c = x(a)$ for some $g \in G$,
$x \colon g \to X$, and $a \in g$.

\begin{proposition}\label{prop:13:yoneda}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $N \colon \mathcal{C} \to \widehat{G}$ is fully faithful and preserves
    all limits that exist in $\mathcal{C}$.
  \item If $\mathcal{C}$ is complete, the replete essential image
    $\mathcal{D} \subseteq \widehat{G}$ of $N$ is closed under all small limits
    in $\widehat{G}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Faithfulness follows since every $c \in X$ has the form $x(a)$. For
fullness, given a natural transformation $\eta \colon NX \to NX'$, define
$f(x(a)) = \eta_g(x)(a)$ for $x \colon g \to X$ and $a \in g$. If
$x(a) = x'(a')$, \cref{lem:13:factor} supplies $z \colon h \to X$ and $p, p'$
with $zp = x$, $zp' = x'$, and $p(a) = p'(a')$, whence naturality gives
$\eta_g(x)(a) = \eta_h(z)(p(a)) = \eta_h(z)(p'(a')) = \eta_{g'}(x')(a')$; thus
$f$ is well-defined. If $X \models R((x_k(a_k))_{k<\beta})$ ($\beta < \lambda$),
\cref{lem:13:factor}(iii) yields $z \colon h \to X$ and $p_k$ with
$h \models R((p_k(a_k))_k)$; since $\eta_h(z)$ is a homomorphism,
$X' \models R((f(x_k(a_k)))_k)$. Clearly $Nf = \eta$. Preservation of limits is
immediate from pointwise computation of limits in $\widehat{G}$.

(2) Given a small diagram $\Delta \colon \mathcal{J} \to \mathcal{D}$, choose
for each $j \in \mathcal{J}$ a pair $(X_j, \Delta(j) \cong NX_j)$ of minimal
set-theoretic rank. Full faithfulness lifts $\Delta$ to a diagram
$\Delta' \colon \mathcal{J} \to \mathcal{C}$ with $\Delta \cong N\Delta'$, and
completeness of $\mathcal{C}$ plus~(1) gives
$\lim \Delta \cong N(\lim \Delta') \in \mathcal{D}$.
\end{proof}

We now axiomatize $\mathcal{D}$ inside $\widehat{G}$. For each sort $s$ of
$\Sigma$, define the set of \emph{tags} $\Tag_s = \{(g, a) : g \in G,\ a \in g_s\}$.
Pairing a tag $t = (g, a)$ with a variable $x$ of sort $g$ represents $x(a)$
when $P = NX$. Define the basic $\Sigma_G$-formulas (with $z$ of sort $h$):
\begin{align*}
  \Eq_{t,t'}(x, x')
    &:= \bigvee_{(h, p, p')} \exists z\,\bigl(p^* z = x \land p'^* z = x'\bigr),\\
  \Rel^R_{\bar{t}}(\bar{x})
    &:= \bigvee_{(h, (p_k)_k)} \exists z\,\bigwedge_{k<\beta} p_k^* z = x_k,
\end{align*}
where the first disjunction ranges over all $h \in G$, $p \in G(g, h)$,
$p' \in G(g', h)$ with $p(a) = p'(a')$, and the second over all $h \in G$ and
$p_k \in G(g_k, h)$ ($k < \beta$) with $h \models R((p_k(a_k))_k)$.

Given a $\Sigma$-formula $\varphi(\bar{v})$ with $v_k$ of sort $s_k$ and a
matching tag tuple $\bar{t} = ((g_k, a_k))_k$, define its translation
$\varphi^{\bar{t}}(\bar{x})$ recursively by
$(v_k = v_l)^{\bar{t}} := \Eq_{t_k, t_l}(x_k, x_l)$,
$R(\bar{v})^{\bar{t}} := \Rel^R_{\bar{t}}(\bar{x})$, commuting with $\neg$,
$\bigwedge$, $\bigvee$, and setting
\[
  \bigl(\exists \bar{w}\,\psi(\bar{v}, \bar{w})\bigr)^{\bar{t}}(\bar{x})
  := \bigvee_{\bar{u} \in \prod_m \Tag_{s'_m}} \exists \bar{y}\; \psi^{\bar{t}\bar{u}}(\bar{x}, \bar{y})
\]
(interpreted as $\bot$ if some $\Tag_{s'_m} = \varnothing$).

\begin{lemma}\label{lem:13:interp}
For every $X \in \mathcal{C}$, every $\Sigma$-formula $\varphi(\bar{v})$,
matching tags $\bar{t} = ((g_k, a_k))_k$, and $x_k \in NX(g_k) = \mathcal{C}(g_k, X)$,
\[
  NX \models \varphi^{\bar{t}}[\bar{x}] \iff X \models \varphi[(x_k(a_k))_k].
\]
\end{lemma}

\begin{proof}
Induct on $\varphi$ using $p^* z = zp$ in $NX$: atomic equivalences follow from
\cref{lem:13:factor}, Boolean connectives are direct, and existential
quantification uses that every element of $X$ has the form $y(b)$.
\end{proof}

Let $S$ be the set of $\Sigma_G$-sentences consisting of:
\begin{enumerate}[label=\textup{(S\arabic*)},start=0]
  \item \emph{Presheaf identities}: $\forall x\,(\id_g^* x = x)$ and
    $\forall z\,(p^* q^* z = (qp)^* z)$ for all $g \in G$ and composable
    $p, q$ in $G$.
  \item \emph{Transitivity}: for all $t, t', t'' \in \Tag_s$,
    $\forall x\,x'\,x''\,(\Eq_{t,t'}(x,x') \land \Eq_{t',t''}(x',x'') \to \Eq_{t,t''}(x,x''))$.
  \item \emph{Relation congruence}: for each relation symbol $R$ and matching
    tuples $\bar{t}, \bar{t}'$,
    \[
      \forall \bar{x}\,\bar{x}'\;\Bigl(\bigwedge_k \Eq_{t_k, t'_k}(x_k, x'_k)
      \land \Rel^R_{\bar{t}}(\bar{x}) \longrightarrow \Rel^R_{\bar{t}'}(\bar{x}')\Bigr).
    \]
  \item \emph{Translation of $T$}: $\sigma^\varnothing$ for every $\sigma \in T$.
  \item \emph{Injectivity}: for each $g \in G$,
    $\forall x\,x'\,\bigl(\bigwedge_{a\in g} \Eq_{(g,a),(g,a)}(x,x') \to x = x'\bigr)$.
  \item \emph{Surjectivity}: for each $g \in G$ and each assignment
    $a \mapsto t_a = (g_a, b_a)$ ($a \in g_s \mapsto t_a \in \Tag_s$),
    \[
      \forall (y_a)_{a\in g}\;\Bigl(
        \bigwedge_{(R,\bar{a}) : g \models R(\bar{a})} \Rel^R_{(t_{a_k})_k}\bigl((y_{a_k})_k\bigr)
        \longrightarrow
        \exists x \bigwedge_{a\in g} \Eq_{(g,a), t_a}(x, y_a)
      \Bigr).
    \]
\end{enumerate}
Choose a regular cardinal $\chi > \lambda$ above the sizes of all conjunctions,
disjunctions, and quantifier blocks occurring in $S$; then
$S \subseteq L_\chi(\Sigma_G)$.

Whenever $P$ satisfies (S0)--(S2), $\Eq$ defines an equivalence relation on
triples $(g, a, x)$ with $(g, a) \in \Tag_s$ and $x \in P(g)$ (reflexivity from
(S0), symmetry by definition, transitivity from (S1)). Define a
$\Sigma$-structure $X_P$ with sort-$s$ carrier $\{[g, a, x]\}$ and relations
$X_P \models R(([t_k, x_k])_k) \iff P \models \Rel^R_{\bar{t}}[\bar{x}]$
(well-defined by (S2)). An immediate structural induction gives the following
correspondence.

\begin{lemma}\label{lem:13:xp}
If $P$ satisfies~\textup{(S0)--(S2)}, then for every $\Sigma$-formula
$\varphi(\bar{v})$, matching tags $\bar{t} = ((g_k, a_k))_k$, and
$x_k \in P(g_k)$,
\[
  X_P \models \varphi\bigl[([t_k, x_k])_k\bigr] \iff P \models \varphi^{\bar{t}}[\bar{x}].
\]
\end{lemma}

For $P$ satisfying (S0)--(S2), define $\varepsilon_g(x) \colon g \to X_P$ by
$a \mapsto [g, a, x]$. By~(S0), $\varepsilon_g(x)$ is a homomorphism and
natural in $g \in G$, giving a natural transformation
$\varepsilon \colon P \to N(X_P)$ whenever $X_P \models T$.

\begin{proposition}\label{prop:13:axiomatization}
For every $\Sigma_G$-structure $P$, $P \models S$ if and only if $P$ is
isomorphic to $NX$ for some $X \in \mathcal{C}$. Thus $\Mod(S) = \mathcal{D}$.
\end{proposition}

\begin{proof}
($\Rightarrow$) If $P \models S$, then $P \in \widehat{G}$ by~(S0), and
$X_P \in \mathcal{C}$ by~(S3) and \cref{lem:13:xp}. Axiom~(S4) makes each
$\varepsilon_g$ injective, while~(S5) and the atomic case of \cref{lem:13:xp}
make $\varepsilon_g$ surjective; thus $\varepsilon \colon P \xrightarrow{\sim} N(X_P)$.

($\Leftarrow$) For $P = NX$ ($X \in \mathcal{C}$), (S0) is immediate. By
\cref{lem:13:interp}, $(g, a, x) \mapsto x(a)$ verifies (S1)--(S2) and induces
an isomorphism $X_P \xrightarrow{\sim} X$ (surjective by \cref{lem:13:factor}).
Axiom~(S3) follows from \cref{lem:13:interp}, and under $X_P \cong X$ each
$\varepsilon_g$ is the identity on $\mathcal{C}(g, X)$, verifying (S4)--(S5).
\end{proof}

By \cref{prop:13:yoneda,prop:13:axiomatization}, \cref{thm:13:main} reduces to
\cref{thm:13:presheaf}. Throughout
\cref{subsec:13:powers,subsec:13:redpow,subsec:13:uniform,subsec:13:colim}, we
assume hypotheses~(B1) and~(B2) of \cref{thm:13:presheaf}.

\subsection{Subalgebras of powers}
\label{subsec:13:powers}

Fix $A \in \mathcal{D}$. Expand $\Sigma_G$ to an operational signature
$\Sigma_A^+$ on the same sorts $\Ob(G)$ by adjoining, for every sequence of
sorts $\bar{s} = (s_k)_{k<\ell}$ of length $\ell < \chi$ (a \emph{shape}),
every sort $s'$, and \emph{every} function
$f \colon A^{\bar{s}} := \prod_{k<\ell} A_{s_k} \to A_{s'}$, an operation
symbol of arity $\bar{s} \to s'$. Let $A^+$ interpret each symbol by itself
($\ell = 0$ names all elements of $A$ as constants; $\ell = 1$ includes all
$p^*$), and write $H|_G$ for the $\Sigma_G$-reduct of a $\Sigma_A^+$-algebra
$H$.

\begin{lemma}[Subalgebras of powers]\label{lem:13:subalgebra}
For every nonempty set $J$ and every subalgebra $H \subseteq (A^+)^J$, we have
$H|_G \in \mathcal{D}$.
\end{lemma}

\begin{proof}
Choose an infinite cardinal $\tau \ge \chi$ with $\tau \ge |A_s|$ for every
sort $s$, and put $\rho = 2^\tau$ and $\delta = \rho^+$. Then $\delta$ is
regular, $\chi \le \tau < \rho < \delta$, and $|A^{\bar{s}}| \le \tau^{<\chi} \le \rho$
for every shape $\bar{s}$. Choose a set $U$ with $|U| > \delta$, and set
$E = J \times U$ and $P = A^E \in \mathcal{D}$.

\pstep{Step 1: Thickening $H$ inside $P = A^{J \times U}$}
For $h \in (A_s)^J$, define its pullback $h^\pi \in (A_s)^E$ by
$h^\pi(j, u) = h(j)$. For $f, f' \in (A_s)^E$, put
$d(f, f') = \{e \in E : f(e) \neq f'(e)\}$, and define a $\Sigma_G$-substructure
$W \subseteq P$ by
\[
  W_s = \bigl\{ f \in (A_s)^E : \exists h \in H_s,\ |d(f, h^\pi)| \le \delta \bigr\}.
\]
(This is closed under $p^*$ because $d(p^* f, (p^* h)^\pi) \subseteq d(f, h^\pi)$
and $H$ is closed under $p^*$.)

\pstep{Step 2: Back-and-forth $L_\chi(\Sigma_G)$-elementarity of $W \subseteq P$}
Identify a tuple $\bar{p} = (p_k)_k$ of shape $\bar{s}$ in $P$ with a function
$\bar{p} \colon E \to A^{\bar{s}}$, and for $v \in A^{\bar{s}}$ define its cell
$E^{\bar{p}}_v = \{e \in E : \bar{p}(e) = v\}$. Write
$\lfloor c \rfloor = \min(c, \delta)$ for cardinals $c$. For tuples $\bar{p}$
in $P$ and $\bar{q}$ in $W$ of the same shape $\bar{s}$, define
\[
  \bar{p} \approx \bar{q} \iff
  \forall v \in A^{\bar{s}},\quad
  \lfloor |E^{\bar{p}}_v| \rfloor = \lfloor |E^{\bar{q}}_v| \rfloor.
\]
We verify that $\approx$ is a back-and-forth system for $L_\chi(\Sigma_G)$:
\begin{itemize}[leftmargin=1.6em]
  \item \emph{Atomic formulas.} Every $\Sigma_G$-atomic formula has the form
    $m(x_k) = m'(x_l)$ for finite strings $m, m'$ of unary operations. It holds
    of $\bar{p}$ in $P$ if and only if $m^A(v_k) = m'^A(v_l)$ for every $v$
    with $E^{\bar{p}}_v \neq \varnothing$. Since $\bar{p} \approx \bar{q}$
    preserves nonemptiness of every cell, $\bar{p}$ in $P$ and $\bar{q}$ in $W$
    satisfy the same atomic formulas.
  \item \emph{Forth ($P$ to $W$).} Suppose $\bar{p} \approx \bar{q}$ and let
    $\bar{w}$ be a tuple in $P$ of shape $\bar{s}'$. Put
    $n_{v,z} = |E^{\bar{p}\bar{w}}_{(v,z)}|$ for $v \in A^{\bar{s}}$ and
    $z \in A^{\bar{s}'}$. Call $v$ \emph{small} if $|E^{\bar{p}}_v| < \delta$
    and \emph{large} otherwise. Choose $z_0 \colon A^{\bar{s}} \to A^{\bar{s}'}$
    so that $n_{v, z_0(v)} \ge \delta$ for every large $v$ (possible since
    $|A^{\bar{s}'}| \le \rho < \delta$ and $\delta$ is regular), and
    arbitrarily on small $v$. Define $\bar{w}' \colon E \to A^{\bar{s}'}$ on
    each cell $E^{\bar{q}}_v$: for small $v$, transport $\bar{w}$ along a
    bijection $E^{\bar{q}}_v \xrightarrow{\sim} E^{\bar{p}}_v$; for large $v$,
    choose pairwise disjoint subsets $C_{v,z} \subseteq E^{\bar{q}}_v$
    ($z \neq z_0(v)$) of sizes $\lfloor n_{v,z} \rfloor$ leaving a remainder of
    size $\ge \delta$ (using $\rho \cdot \delta = \delta$), and set
    $\bar{w}' = z$ on $C_{v,z}$ and $\bar{w}' = z_0(v)$ on the remainder. Then
    $\bar{p}\bar{w} \approx \bar{q}\bar{w}'$.

    To see that every component $w'_m$ lies in $W$, pick $h_k \in H$ with
    $|d(q_k, h_k^\pi)| \le \delta$. The $m$th coordinate
    $\zeta_m \colon A^{\bar{s}} \to A_{s'_m}$ of $z_0$ is an operation of
    $\Sigma_A^+$, so $\hat{h}_m := \zeta_m((h_k)_k) \in H_{s'_m}$. Outside the
    union of $D_1 = \bigcup_k d(q_k, h_k^\pi)$ (size $\le \chi \cdot \delta = \delta$)
    and $D_2 = \bigcup_{v\text{ small}} E^{\bar{q}}_v \cup \bigcup_{v\text{ large}} \bigcup_{z\neq z_0(v)} C_{v,z}$
    (size $\le \rho^2 + \rho^2 \delta = \delta$), we have
    $w'_m(e) = \hat{h}_m^\pi(e)$, whence $|d(w'_m, \hat{h}_m^\pi)| \le \delta$
    and $w'_m \in W$.
  \item \emph{Back ($W$ to $P$).} Symmetrically, given $\bar{w}'$ in $W$,
    transporting along bijections on small cells and choosing disjoint subsets
    of sizes $\lfloor |E^{\bar{q}\bar{w}'}_{(v,z)}| \rfloor$ on large cells
    yields $\bar{w}$ in the full power $P$ with $\bar{p}\bar{w} \approx \bar{q}\bar{w}'$.
\end{itemize}
Induction on $\varphi \in L_\chi(\Sigma_G)$ shows that $\bar{p} \approx \bar{q}$
implies $P \models \varphi[\bar{p}] \iff W \models \varphi[\bar{q}]$. Taking
$\bar{p} = \bar{q}$ in $W$ gives $W \prec_{L_\chi} P$, so $W \models S$ and
thus $W \in \mathcal{D}$ by~(B2).

\pstep{Step 3: Recovering $H|_G$ as permutation fixed points}
Each $\sigma \in \Sym(U)$ acts on $P$ by $(\hat{\sigma} f)(j, u) = f(j, \sigma(u))$,
fixing every $h^\pi$ and hence restricting to an automorphism of $W$. By~(B1),
the equalizer $K$ in the diagram
\[
\begin{tikzcd}[column sep=large]
  H|_G \ar[r, "\sim", "h \mapsto h^\pi"']
    & K \ar[r, hook]
    & W \ar[r, shift left=3pt, "\Delta"] \ar[r, shift right=3pt, "\Theta"']
    & W^{\Sym(U)},
\end{tikzcd}
\]
where $\Delta(f) = (f)_\sigma$ and $\Theta(f) = (\hat{\sigma} f)_\sigma$,
belongs to $\mathcal{D}$. If $f \in K_s$, transitivity of $\Sym(U)$ forces
$f = k^\pi$ for some $k \colon J \to A_s$; since $f \in W_s$, some $h \in H_s$
satisfies $|d(k^\pi, h^\pi)| \le \delta$, and because
$d(k^\pi, h^\pi) = \{j : k(j) \neq h(j)\} \times U$ has size $\ge |U| > \delta$
whenever $k \neq h$, we must have $k = h$. Conversely $h^\pi \in K_s$ for all
$h \in H_s$. Thus $H|_G \cong K \in \mathcal{D}$, and repleteness gives
$H|_G \in \mathcal{D}$.
\end{proof}

\subsection{Reduced powers of a fixed presheaf}
\label{subsec:13:redpow}

\begin{lemma}\label{lem:13:reduced-power}
For every $A \in \mathcal{D}$, there exists a cardinal $\kappa_A$ such that for
every nonempty set $I$ and every proper $\kappa_A$-complete filter $F$ on $I$,
the reduced power $A^I/F$ belongs to $\mathcal{D}$.
\end{lemma}

\begin{proof}
Let $\Phi_S$ be the set of all subformulas of sentences in $S$. Choose a
cardinal $\mu_A \ge \max(|\Sigma_A^+|, |\Phi_S|)$ satisfying
$\mu_A^{<\chi} = \mu_A$ (e.g., $\mu_A = 2^{\nu'}$ for
$\nu' \ge \max(\chi, |\Sigma_A^+|, |\Phi_S|)$), and put $\kappa_A = \mu_A^+$.

Let $F$ be a proper $\kappa_A$-complete filter on $I \neq \varnothing$. Since
$\chi \le \mu_A < \kappa_A$, all operations of $\Sigma_A^+$ act on
$B^+ := (A^+)^I/F$, whose $\Sigma_G$-reduct is $B := A^I/F$. Applying
\cref{lem:03:ls} to $B^+$ and the $\Sigma_G$-fragment $\Phi_S$ yields a
$\Sigma_A^+$-subalgebra $H \subseteq B^+$ of cardinality $|H| \le \mu_A$ with
$H|_G \models \varphi[\bar{b}] \iff B \models \varphi[\bar{b}]$ for all
$\varphi \in \Phi_S$ and $\bar{b}$ in $H$.

Pick a total-function representative $r_b \colon I \to A_s$ for each
$b \in H_s$. For every operation symbol $o$ of $\Sigma_A^+$ and matching tuple
$\bar{b} = (b_k)_k$ in $H$, the set
$I_{o,\bar{b}} = \{i \in I : o((r_{b_k}(i))_k) = r_{o(\bar{b})}(i)\}$ belongs
to $F$. There are at most $\mu_A \cdot \mu_A^{<\chi} = \mu_A < \kappa_A$ pairs
$(o, \bar{b})$, so $J := \bigcap_{(o,\bar{b})} I_{o,\bar{b}} \in F$ is
nonempty. The restriction map $\iota \colon H \to (A^+)^J$,
$b \mapsto r_b|_J$, is an injective $\Sigma_A^+$-homomorphism. By
\cref{lem:13:subalgebra}, $H|_G \cong \iota(H)|_G \in \mathcal{D}$, so
$H|_G \models S$, whence $B \models S$ by elementarity for $\Phi_S$.
\end{proof}

\subsection{Ranked types and a uniform completeness bound}
\label{subsec:13:uniform}

Define the \emph{quantifier rank} $\qr(\varphi)$ of $\varphi \in L_\chi(\Sigma_G)$
recursively by $\qr(\text{atomic}) = 0$, $\qr(\neg\varphi) = \qr(\varphi)$,
$\qr(\bigwedge_i \varphi_i) = \qr(\bigvee_i \varphi_i) = \sup_i \qr(\varphi_i)$,
and $\qr(\exists\bar{y}\,\varphi) = \qr(\varphi) + 1$.

For a $\Sigma_G$-structure $A$ and a tuple $\bar{a}$ of shape $\bar{s}$, define
the ranked back-and-forth type $\tp_\beta(A, \bar{a})$ by recursion on the
ordinal $\beta$:
\begin{itemize}[leftmargin=1.6em]
  \item $\tp_0(A, \bar{a})$ is the set of all atomic $\Sigma_G$-formulas in
    variables of shape $\bar{s}$ satisfied by $\bar{a}$ in $A$;
  \item $\tp_{\beta+1}(A, \bar{a}) = (\tp_\beta(A, \bar{a}), \Xi)$, where
    $\Xi(\bar{s}') = \{\tp_\beta(A, \bar{a}\bar{c}) : \bar{c} \in A^{\bar{s}'}\}$
    for every shape $\bar{s}'$;
  \item for limit $\beta$,
    $\tp_\beta(A, \bar{a}) = (\tp_\gamma(A, \bar{a}))_{\gamma<\beta}$.
\end{itemize}
Clearly: (T1)~if $\gamma \le \beta$, equality of $\tp_\beta$ implies equality
of $\tp_\gamma$; and (T2)~if $\tp_{\gamma+1}(A,\bar{a}) = \tp_{\gamma+1}(B,\bar{b})$,
then every extension $\bar{c} \in A^{\bar{s}'}$ is matched by some
$\bar{d} \in B^{\bar{s}'}$ with
$\tp_\gamma(A, \bar{a}\bar{c}) = \tp_\gamma(B, \bar{b}\bar{d})$, and
symmetrically.

\begin{lemma}\label{lem:13:types-set}
For every ordinal $\beta$ and shape $\bar{s}$, all possible values of
$\tp_\beta(A, \bar{a})$ lie in a single set $\mathbb{T}_\beta(\bar{s})$.
\end{lemma}

\begin{proof}
Induct on $\beta$ simultaneously for all shapes (which form a set): take the
power set of atomic formulas at $\beta = 0$,
$\mathbb{T}_\beta(\bar{s}) \times \prod_{\bar{s}'} \mathcal{P}(\mathbb{T}_\beta(\bar{s}\bar{s}'))$
at $\beta + 1$, and the product at limit $\beta$.
\end{proof}

\begin{lemma}[Feferman--Vaught comparison; cf.~{\cite{FefermanVaught}}]\label{lem:13:fv}
Let $F$ be a proper $\chi$-complete filter on $I$, and let $(A_i)_{i\in I}$ and
$(B_i)_{i\in I}$ be families of $\Sigma_G$-structures. Let
$\bar{a} = ([f_k])_{k<\ell}$ in $\prod^F A_i$ and $\bar{b} = ([g_k])_{k<\ell}$
in $\prod^F B_i$ be tuples of the same shape ($\ell < \chi$). Suppose there
exist $X \in F$ with $X \subseteq \bigcap_k (\dom(f_k) \cap \dom(g_k))$ and an
ordinal $\beta$ such that $\tp_\beta(A_i, (f_k(i))_k) = \tp_\beta(B_i, (g_k(i))_k)$
for all $i \in X$. Then for every $\varphi \in L_\chi(\Sigma_G)$ with
$\qr(\varphi) \le \beta$,
\[
  \prod^F A_i \models \varphi[\bar{a}] \iff \prod^F B_i \models \varphi[\bar{b}].
\]
\end{lemma}

\begin{proof}
Induct on $\varphi$ simultaneously for all $\beta \ge \qr(\varphi)$, families,
and tuples. For an atomic formula $m(x_k) = m'(x_l)$, the agreement sets $Z_A$
and $Z_B$ satisfy $Z_A \cap X = Z_B \cap X$ by~(T1), whence
$Z_A \in F \iff Z_B \in F$. Boolean connectives follow directly at the level of
the reduced products. For $\varphi = \exists \bar{y}\,\psi$ with
$\gamma := \qr(\psi)$ ($\gamma + 1 \le \beta$), if
$\prod^F A_i \models \psi[\bar{a}, \bar{c}]$ with $\bar{c} = ([h_m])_m$, put
$Y = X \cap \bigcap_m \dom(h_m) \in F$ (by $\chi$-completeness); for each
$i \in Y$, property~(T2) chooses $\bar{d}(i)$ in $B_i$ with
$\tp_\gamma(A_i, \bar{a}(i)\bar{c}(i)) = \tp_\gamma(B_i, \bar{b}(i)\bar{d}(i))$,
defining $\bar{d}$ in $\prod^F B_i$ with $\prod^F B_i \models \psi[\bar{b}, \bar{d}]$
by the induction hypothesis. Symmetry gives the converse.
\end{proof}

For a proper filter $F$ on $I$, call $I' \subseteq I$ \emph{null} if
$I \setminus I' \in F$; for nonnull $I'$, define the \emph{trace} filter
$F|_{I'} = \{Y \subseteq I' : Y \cup (I \setminus I') \in F\}$.

\begin{lemma}\label{lem:13:partition}
Let $F$ be a proper $\kappa$-complete filter on $I$, and let
$I = \bigsqcup_{t\in\mathbb{T}} I_t$ be a partition with $|\mathbb{T}| < \kappa$.
Put $\mathbb{T}^* = \{t \in \mathbb{T} : I_t \text{ is nonnull}\}$. Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item For each $t \in \mathbb{T}^*$, $F_t := F|_{I_t}$ is a proper
    $\kappa$-complete filter on $I_t$.
  \item Restriction induces an isomorphism of $\Sigma_G$-structures
    \[
      r \colon \prod^F_{i\in I} A_i \xrightarrow{\ \sim\ }
      \prod_{t\in\mathbb{T}^*} \prod^{F_t}_{i\in I_t} A_i,\qquad
      [f] \longmapsto \bigl([f|_{\dom(f) \cap I_t}]\bigr)_{t\in\mathbb{T}^*}.
    \]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Nonnullness of $I_t$ ensures $\varnothing \notin F_t$, and
$\bigcap_j (Y_j \cup (I \setminus I_t)) = (\bigcap_j Y_j) \cup (I \setminus I_t)$
gives $\kappa$-completeness.

(2) For any choice $Y_t \in F_t$ ($t \in \mathbb{T}^*$), the complement of
$\bigcup_{t\in\mathbb{T}^*} Y_t$ is contained in
$\bigcup_{t\in\mathbb{T}^*} (I_t \setminus Y_t) \cup \bigcup_{t\notin\mathbb{T}^*} I_t$,
a union of $<\kappa$ null sets, hence null; thus
$\bigcup_{t\in\mathbb{T}^*} Y_t \in F$. Well-definedness, injectivity,
surjectivity (by gluing partial sections $f_t$ on $Y_t$ into
$f = \bigcup_t f_t$), and preservation of unary operations all follow at once.
\end{proof}

\begin{corollary}[Uniform completeness bound]\label{cor:13:uniform}
There exists a regular cardinal $\kappa > \chi$ such that for every nonempty
set $I$, every family $(A_i)_{i\in I}$ in $\mathcal{D}$, and every proper
$\kappa$-complete filter $F$ on $I$, we have $\prod^F_{i\in I} A_i \in \mathcal{D}$.
\end{corollary}

\begin{proof}
Put $\alpha = \sup\{\qr(\sigma) : \sigma \in S\}$ and
$\mathbb{T} = \mathbb{T}_\alpha(\varnothing)$ (\cref{lem:13:types-set}). For
each $t \in \mathbb{T}$ realized in $\mathcal{D}$, choose a representative
$A(t) \in \mathcal{D}$ of minimal set-theoretic rank with
$\tp_\alpha(A(t), \varnothing) = t$. Choose a regular cardinal $\kappa$
satisfying $\kappa > \chi$, $\kappa > |\mathbb{T}|$, and
$\kappa \ge \kappa_{A(t)}$ for all realized $t$ (\cref{lem:13:reduced-power}).

Given $(A_i)_{i\in I}$ in $\mathcal{D}$ and a proper $\kappa$-complete filter
$F$ on $I$, partition $I$ by $I_t = \{i \in I : \tp_\alpha(A_i, \varnothing) = t\}$.
By \cref{lem:13:partition},
$\prod^F_{i\in I} A_i \cong \prod_{t\in\mathbb{T}^*} \prod^{F_t}_{i\in I_t} A_i$.
For each $t \in \mathbb{T}^*$, \cref{lem:13:fv} (with empty tuple, $X = I_t$,
and $\beta = \alpha$) equates the $S$-theory of $\prod^{F_t}_{i\in I_t} A_i$
with that of $\prod^{F_t}_{i\in I_t} A(t) \cong A(t)^{I_t}/F_t \in \mathcal{D}$
(\cref{rem:13:reduced-power,lem:13:reduced-power}). Thus every factor lies in
$\mathcal{D}$, and product closure~(B1) places $\prod^F_{i\in I} A_i$ in
$\mathcal{D}$.
\end{proof}

\subsection{Directed colimits as equalizers and completion of the proof}
\label{subsec:13:colim}

\begin{proposition}\label{prop:13:colimit}
Let $\kappa$ be the regular cardinal of \cref{cor:13:uniform}. For every
$\kappa$-directed poset $I$ and every diagram
$(D_i, d_{ij} \colon D_i \to D_j)_{i\le j}$ in $\mathcal{D}$, its colimit
$(b_i \colon D_i \to B)_{i\in I}$ in $\widehat{G}$ belongs to $\mathcal{D}$.
\end{proposition}

\begin{proof}
Let $F = \{X \subseteq I : \exists i \in I,\ {\uparrow}i \subseteq X\}$ be the
tail filter on $I$, where ${\uparrow}i = \{j \in I : j \ge i\}$. Because $I$ is
$\kappa$-directed, $F$ is proper and $\kappa$-complete, so \cref{cor:13:uniform}
gives
\[
  R := \prod^F_{i\in I} D_i \in \mathcal{D} \qquad\text{and}\qquad
  Q := \prod^F_{i\in I} R \in \mathcal{D}.
\]
The idea is to embed $B$ into $R$ as the eventually-transition-compatible
sections, and cut out its image by comparing each section $r \in R$ against its
coordinatewise re-evaluation via $e \circ b_i$:
\[
\begin{tikzcd}[column sep=large]
  B \ar[r, hook, "e"]
    & R = \prod^F_{i\in I} D_i
      \ar[r, shift left=3pt, "p"] \ar[r, shift right=3pt, "q"']
    & Q = \prod^F_{i\in I} R.
\end{tikzcd}
\]
Explicitly, since directed colimits in $\widehat{G}$ are sortwise, define
$e \colon B \to R$ and $p, q \colon R \rightrightarrows Q$ by
\begin{align*}
  e(b_i(x)) &= \bigl[\, j \mapsto d_{ij}(x) \;\; (j \in {\uparrow}i) \,\bigr],\\
  p(r) &= \bigl[\, i \mapsto r \;\; (i \in I) \,\bigr],\qquad
  q([f]) = \bigl[\, i \mapsto e(b_i(f(i))) \;\; (i \in \dom(f)) \,\bigr].
\end{align*}
Then $e$ is a well-defined injective $\Sigma_G$-homomorphism (two sections
agreeing on $X \in F$ agree at some $j \in X$ with $j \ge i, i'$), and $p, q$
are well-defined $\Sigma_G$-homomorphisms.

We check that $e(B) = \mathrm{eq}(p, q)$ in $\widehat{G}$:
\begin{itemize}[leftmargin=1.6em]
  \item If $r = e(b_j(x))$, taking representative $f(i) = d_{ji}(x)$ on
    ${\uparrow}j \in F$ gives $e(b_i(f(i))) = e(b_i(d_{ji}(x))) = e(b_j(x)) = r$
    for all $i \in {\uparrow}j$, whence $p(r) = q(r)$.
  \item Conversely, if $r = [f]$ satisfies $p(r) = q(r)$, then
    $r = e(b_i(f(i)))$ for all $i$ in some nonempty $X \in F$, so
    $r \in e(B)$.
\end{itemize}
By limit closure~(B1), $e(B) \in \mathcal{D}$. Because $e$ is an injective
homomorphism in a purely operational signature, $B \cong e(B) \in \mathcal{D}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:13:presheaf,thm:13:main}]
By \cref{prop:13:colimit}, $\mathcal{D}$ is closed in $\widehat{G}$ under
$\kappa$-directed colimits. Since $\widehat{G}$ is locally
$\kappa$-presentable, the reflection theorem~\cite[Theorem~2.48]{AR} implies
that $\mathcal{D}$ is locally $\kappa$-presentable, proving
\cref{thm:13:presheaf}. Combined with
\cref{prop:13:yoneda,prop:13:axiomatization}, this proves \cref{thm:13:main}.
\end{proof}

\begin{remark}[Non-circularity of cardinal choices]\label{rem:13:deps}
The parameters are fixed strictly in order:
$(T, \Sigma) \mapsto (\lambda, \nu, \mu = 2^\nu) \mapsto (G, S, \chi)$
(\cref{subsec:13:rep}); each $A \in \mathcal{D}$ then determines its local
$(\tau, \rho, \delta, U)$ (\cref{lem:13:subalgebra}) and $\kappa_A = \mu_A^+$
(\cref{lem:13:reduced-power}); $S$ determines $\alpha, \mathbb{T}$, the
representatives $A(t)$, and the uniform bound $\kappa$ (\cref{cor:13:uniform}),
before any $\kappa$-directed diagram is considered in \cref{prop:13:colimit}.
\end{remark}

\subsection{An alternative proof under almost strong compactness}
\label{subsec:13:asc}

For comparison with Rosický's $\SC_\infty$ proof~\cite{RosickyColimits}, we
note that $\ASC_\infty$ also gives a brief direct proof of \cref{thm:13:main}
independent of \cref{subsec:13:rep,subsec:13:powers,subsec:13:redpow,subsec:13:uniform,subsec:13:colim}.

\begin{proposition}\label{prop:13:asc}
Assume $\ASC_\infty$. Every complete axiomatizable category $\Mod(T)$ is
locally presentable.
\end{proposition}

\begin{proof}
Replace operations by graphs and pass to a one-sorted relational theory
$T \subseteq L_{\lambda,\lambda}(\Sigma)$ with a dummy singleton sort (as in
\cref{cor:11:asc}), and put $\alpha = \max(\lambda, \aleph_1)$. Under
$\ASC_\infty$~\cite[Proposition~2.4]{BTR}, pick regular $\kappa \ge \alpha$ so
that every proper $\kappa$-complete filter extends to an $\alpha$-complete
ultrafilter. By Rosický~\cite[Theorem~1 and Remark~1(2)]{RosickyColimits}
(reproved via elementary embeddings in Bagaria and
Brooke-Taylor~\cite[Theorem~10]{BagariaBT}),
$\Mod(T) \hookrightarrow \Str(\Sigma)$ preserves all \emph{existing}
$\kappa$-directed colimits.

First, $\Mod(T)$ is cocomplete: by \cref{lem:03:ls}, every cocone on a small
diagram $D$ factors through a submodel of size bounded solely by $D$, $\Sigma$,
and $T$, so the complete cocone category has a weakly initial set and hence an
initial object by \cref{lem:01:freyd}. Next, take
$\nu \ge \max(\kappa, \lambda, |\Sigma|, |\Phi_T|)$ and $\gamma = (2^\nu)^+$.
By \cref{lem:03:ls}, every $M \in \Mod(T)$ is a $\gamma$-directed union of
$\Phi_T$-elementary submodels of size $<\gamma$, and since
$\Mod(T) \hookrightarrow \Str(\Sigma)$ preserves $\gamma$-directed colimits,
every model of size $<\gamma$ is $\gamma$-presentable. Thus $\Mod(T)$ is
complete and $\gamma$-accessible, hence locally
presentable~\cite[Corollary~2.47]{AR}.
\end{proof}

\section{A common source for faithful accessible functors}
\label{prob:14}

\subsection{Statement and main results}
\label{subsec:14:main}

A category is \emph{large} if it is not essentially small, and a functor is
\emph{accessible} if it preserves $\lambda$-filtered colimits for some infinite
regular cardinal $\lambda$. Problem~14 of~\cite[p.~297]{AR} asks whether there
is a large accessible category $\mathcal{T}$ admitting a faithful accessible
functor into every accessible category; the motivating discussion immediately
following it in~\cite[p.~297]{AR}---building on the $\ZFC$ result of
Makkai--Paré~\cite[3.4.1]{MakkaiPare} (see also
Rosický~\cite[Theorem~3.1 and \S4]{RosickyMinimal}) that the category
$\mathbf{Lin}$ of linear orders maps faithfully, preserving directed colimits,
into every large \emph{finitely} accessible category---restricts the targets to
\emph{large} accessible categories. The two versions
behave completely differently: allowing small targets fails trivially in
$\ZFC$, whereas restricting to large targets is independent of $\ZFC$ relative
to an extendible cardinal.

\begin{proposition}\label{prop:14:small}
In $\ZFC$, no large accessible category admits a faithful functor into every
accessible category.
\end{proposition}

\begin{proof}
The terminal category $\mathbf{1}$ is accessible, and any category
$\mathcal{T}$ admitting a faithful functor to $\mathbf{1}$ is thin (every
hom-set has at most one element). If $\mathcal{T}$ is $\lambda$-accessible with
small skeleton $G$ of $\lambda$-presentable objects, assign to each
$X \in \mathcal{T}$ the set $S_X = \{g \in G : \mathcal{T}(g, X) \neq \varnothing\}$.
Whenever $S_X \subseteq S_Y$, thinness turns the arrows from a
$\lambda$-filtered presentation of $X$ by $G$-objects into a cocone over $Y$,
inducing a morphism $X \to Y$. Hence $S_X = S_Y$ implies $X \cong Y$, so
isomorphism classes of $\mathcal{T}$ inject into $\mathcal{P}(G)$, making
$\mathcal{T}$ essentially small.
\end{proof}

Write $P_{14}$ for the large-target assertion: there exists a single large
accessible category $\mathcal{T}$ such that every large accessible category
$\mathcal{K}$ admits a faithful accessible functor $\mathcal{T} \to \mathcal{K}$
(whose preservation rank may depend on $\mathcal{K}$).

\begin{theorem}\label{thm:14:main}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item In $\ZFC$, every prescribed \emph{set} of large accessible categories
    admits a common large accessible source with faithful accessible functors
    into every member of the set.
  \item If there exists an extendible cardinal, then $P_{14}$ holds.
  \item If $V = L[A]$ for some set $A$ (in particular, if $V = L$ or in any
    set-forcing extension of $L[A]$), then $\neg P_{14}$ holds.
  \item In the generic extension of $L$ by the Easton-support class product
    $\prod_{\kappa\text{ regular}} \Add(\kappa, 1)$, we have $\neg P_{14}$ even
    though $V \neq L[B]$ for every set $B$.
\end{enumerate}
In particular, assuming $\Con(\ZFC + \text{``there exists an extendible
cardinal''})$, $P_{14}$ is independent of $\ZFC$.
\end{theorem}

\pstep{Strategy}
The positive and negative sides form a sharp mirror image:
\begin{itemize}[leftmargin=1.6em]
  \item \emph{Positive side (\cref{subsec:14:set,subsec:14:extendible})}:
    Any \emph{set} of large basic theories $(c_i)_{i\in I}$ can be fused into a
    single large basic theory $B$ by synchronizing the disjoint union of sorts
    of every coordinate onto one linearly ordered common sort $S$. This makes
    every homomorphism sortwise injective and every coordinate projection
    faithful. Given an extendible cardinal $\kappa$, applying this fusion to
    all large basic theories in $V_\kappa$ fixes a single source
    $\mathcal{T}_\kappa = \Mod(B_\kappa)$. For an arbitrary target $\Mod(c)$,
    an extendibility embedding $j \colon V_\alpha \to V_\beta$ places $c$ into
    $j(I_\kappa)$ as a coordinate of $j(B_\kappa)$; projecting $j$ to coordinate
    $c$ on the $\mu$-presentable objects of $\mathcal{T}_\kappa$ produces a
    sortwise-injective faithful functor whose $\Ind_\mu$-extension remains
    faithful (\cref{lem:14:extend}).
  \item \emph{Negative side (\cref{subsec:14:LA,subsec:14:forcing})}:
    Given any candidate source $\Mod(c)$ in $V = L[A]$, choose regular
    $\mu > |\tc(c)|$ and target the large accessible category
    $\mathcal{K}_\mu^A$ of transitive levels $L_\beta[A] \models \ZFC^-$ closed
    under $\mu$-sequences whose largest cardinal is an infinite successor. A
    faithful accessible functor $F \colon \Mod(c) \to \mathcal{K}_\mu^A$ is
    trapped at a model $X \in \Mod(c)$ of size $\rho$, a singular strong limit
    of cofinality $\mu$: if $|F(X)| > \rho$, then
    $H_{\rho^+} = L_{\rho^+}[A] \in F(X)$ lets $F(X)$ assemble its own
    direct-limit diagram $D_X$, contradicting $F(X) \notin F(X)$ via internal
    Mostowski collapse (\cref{lem:14:height}); if $|F(X)| \le \rho$, then
    $\mu$-sequence closure forces $|F(X)| < \rho$ by König's theorem,
    contradicting the homomorphism count forced by faithfulness. In the Easton
    class-forcing model ($V \neq L[B]$), forcing over $Y = F(X)$ by the
    intermediate poset $\mathbb{P}_{(\mu,\rho)}^L$ yields a model $N = Y[h]$ of
    the \emph{same height} $\beta$ containing $H_{\rho^+}^V = L_{\rho^+}[B]$,
    triggering the same collapse contradiction.
\end{itemize}

\subsection{Presenting a set of targets and extending faithful functors}
\label{subsec:14:set}

By Adámek and Rosický~\cite[Definition~5.31 and Theorem~5.35]{AR}, a category
is accessible if and only if it is equivalent to $\Mod(c)$ (all models and all
homomorphisms) for a set-sized many-sorted \emph{basic theory} $c$, whose
axioms have the form $\forall \bar{x}\,(\varphi \Rightarrow \psi)$ with
$\varphi, \psi$ disjunctions of positive primitive formulas (allowing empty
conjunctions and disjunctions).

\begin{proposition}\label{prop:14:set-targets}
In $\ZFC$, for every set-indexed family $(\mathcal{K}_i)_{i\in I}$ of large
accessible categories, there exist a large accessible category $\mathcal{T}$
and faithful accessible functors $P_i \colon \mathcal{T} \to \mathcal{K}_i$ for
all $i \in I$.
\end{proposition}

\begin{proof}
Present each $\mathcal{K}_i \simeq \Mod(c_i)$ by a basic theory $c_i$, and form
a single basic theory $B$ as follows:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Take disjoint tagged copies of all signatures and axioms of the $c_i$
    ($i \in I$), plus one common sort $S$ equipped with a binary relation $<$
    axiomatized as a strict linear order (irreflexivity, transitivity, and
    trichotomy are basic axioms and force every homomorphism to be injective on
    $S$).
  \item For each $i \in I$ and each sort $s$ of $c_i$, adjoin a unary operation
    $e_{i,s} \colon M_{i,s} \to S$ with basic axioms asserting that each
    $e_{i,s}$ is injective, that distinct sorts $s \neq s'$ at the same $i$
    have disjoint images in $S$, and that
    $\forall z \in S\,\bigvee_s \exists x\,(e_{i,s}(x) = z)$.
\end{enumerate}
Then $\mathcal{T} := \Mod(B)$ is accessible~\cite[Theorem~5.35]{AR}. Each
projection $P_i \colon \mathcal{T} \to \Mod(c_i)$ is faithful (agreement at
coordinate $i$ forces agreement on $S$ by covering, hence on every other sort
$M_{k,s}$ by injectivity of $e_{k,s}$), and every homomorphism in $\mathcal{T}$
is sortwise injective. Above any regular cardinal exceeding all formula lengths
and arities, filtered colimits are computed sortwise in $\Mod(B)$ and
$\Mod(c_i)$, so every $P_i$ is accessible.

To see that $\mathcal{T}$ is large, take an arbitrarily large cardinal $\rho$
above the hereditary size of a set coding all $c_i$ ($i \in I$), and set
$\theta = 2^\rho$. Applying \cref{lem:03:ls} to $\theta$ prescribed elements in
a large model of each $c_i$ gives a model of $c_i$ of exact total size $\theta$
(since $\theta^\rho = \theta$). Transporting the disjoint union of sorts of
every coordinate model onto $S = (\theta, <)$ produces a $B$-model of size
$\theta$. Varying $\theta$ shows $\mathcal{T}$ is large.
\end{proof}

\begin{remark}\label{rem:14:bound}
For each large accessible category $\mathcal{K}$, let $b(\mathcal{K})$ be the
least hereditary cardinality of a code for a basic theory $c$ such that
$\Mod(c)$ is large and admits a faithful accessible functor into $\mathcal{K}$.
By \cref{prop:14:set-targets}, $P_{14}$ is equivalent to the existence of a
uniform cardinal bound on $b(\mathcal{K})$ over all large accessible
$\mathcal{K}$.
\end{remark}

\begin{lemma}\label{lem:14:extend}
Let $\mathcal{A}$ be $\mu$-accessible with small skeleton $\mathcal{A}_\mu$ of
$\mu$-presentable objects, and let $\mathcal{K} = \Mod(c)$ compute
$\mu$-filtered colimits sortwise. If a faithful functor
$G \colon \mathcal{A}_\mu \to \mathcal{K}$ sends every morphism to a sortwise
injective homomorphism, then its canonical $\mu$-filtered-colimit-preserving
extension $F \colon \mathcal{A} \simeq \Ind_\mu(\mathcal{A}_\mu) \to \mathcal{K}$
is faithful.
\end{lemma}

\begin{proof}
Given distinct $f, g \colon X \rightrightarrows Y$ in $\mathcal{A}$, choose
$a \in \mathcal{A}_\mu$ and $t \colon a \to X$ with $ft \neq gt$. In a
$\mu$-filtered presentation of $Y$ by $\mathcal{A}_\mu$-objects, factor
$ft, gt$ through a common stage $q \colon b \to Y$ as $ft = qu$ and $gt = qv$
with $u \neq v$. Then $Gu \neq Gv$ by faithfulness of $G$, and since $G$ sends
all transition arrows of the diagram to sortwise injections, the colimit leg
$Fq$ is sortwise injective. Hence $Fq \circ Gu \neq Fq \circ Gv$, so
$Ff \neq Fg$.
\end{proof}

\subsection{A common source from an extendible cardinal}
\label{subsec:14:extendible}

\begin{theorem}\label{thm:14:extendible}
If there exists an extendible cardinal $\kappa$, then $P_{14}$ holds.
\end{theorem}

\begin{proof}
Recall~\cite{BagariaC} that $\kappa$ is extendible if for every $\alpha > \kappa$
there exist $\beta$ and an elementary embedding $j \colon V_\alpha \to V_\beta$
with critical point $\kappa$ and $j(\kappa) > \alpha$; in particular $\kappa$
is strongly inaccessible.

\pstep{Step 1: Fixing the universal source $\mathcal{T}_\kappa$}
Let $I_\kappa$ be the set of all codes $d \in V_\kappa$ of basic theories such
that $V_\kappa$ satisfies ``$d$ has models of arbitrarily large total size.''
Every $d \in I_\kappa$ also has arbitrarily large models in $V$: given any
cardinal $\zeta$, take a limit $\alpha > \max(\kappa, \zeta)$ and an
extendibility embedding $j \colon V_\alpha \to V_\beta$; then $j(d) = d$,
$j(\kappa) > \zeta$ is strongly inaccessible in $V$ (since
$\beta > j(\kappa) + \omega$), and model satisfaction and sizes in
$V_{j(\kappa)}$ are absolute, giving models of $d$ of size $>\zeta$. Applying
the uniform construction of \cref{prop:14:set-targets} to $I_\kappa$ (indexing
tags by the codes $d \in I_\kappa$ themselves) yields a basic theory $B_\kappa$
and a fixed large accessible category $\mathcal{T}_\kappa := \Mod(B_\kappa)$.

\pstep{Step 2: Mapping $\mathcal{T}_\kappa$ to an arbitrary target $\mathcal{K} \simeq \Mod(c)$}
Choose a regular cardinal $\mu$ so that $\mathcal{T}_\kappa$ and $\Mod(c)$ are
both $\mu$-accessible and $\Mod(c)$ computes $\mu$-filtered colimits sortwise
(e.g., $\mu = (2^\tau)^+$ for $\tau$ above both accessibility ranks and the
logical width of $c$). Let $\mathcal{A} = (\mathcal{T}_\kappa)_\mu$ be a small
skeleton of $\mu$-presentable objects realized as actual $B_\kappa$-models.

Pick a limit ordinal $\alpha > \kappa$ large enough that
$c, B_\kappa, I_\kappa, \mathcal{A}$ and all objects and morphisms of
$\mathcal{A}$ belong to $V_\alpha$, and let $j \colon V_\alpha \to V_\beta$
witness extendibility. Then
\[
  j(I_\kappa) = \{d \in V_{j(\kappa)} : V_{j(\kappa)} \models
  \text{``}d \text{ is a basic theory with arbitrarily large models''}\}.
\]
We claim $c \in j(I_\kappa)$: clearly $c \in V_{j(\kappa)}$, and for every
$\xi < j(\kappa)$, applying \cref{lem:03:ls} to a sufficiently large model of
$c$ in $V$ gives a model of size strictly between $\max(\xi, |\tc(c)|)$ and
$j(\kappa)$ (by strong inaccessibility of $j(\kappa)$), whose ordinal-coded
copy lies in $V_{j(\kappa)}$.

Because the construction of $B_\kappa$ from $I_\kappa$ is uniformly definable,
$j(B_\kappa)$ is the same fusion over $j(I_\kappa)$ and therefore has a
$c$-coordinate. Since $\beta$ is a limit ordinal, satisfaction in $V_\beta$ is
absolute, so projecting $j$ to coordinate $c$ defines a functor
\[
\begin{tikzcd}[column sep=large]
  \mathcal{A} = (\mathcal{T}_\kappa)_\mu \ar[r, "j"] \ar[dr, "G"']
    & \Mod(j(B_\kappa)) \ar[d, "|_{c}"] \\
  & \Mod(c),
\end{tikzcd}
\]
with $G(M) = j(M)|_c$ and $G(h) = j(h)|_c$. Because $j$ is injective on
morphisms and the coordinate projection $|_c$ is faithful and sortwise
injective (\cref{prop:14:set-targets}), $G$ is faithful and sends every
morphism to a sortwise injection. By \cref{lem:14:extend}, $G$ extends to a
faithful accessible functor $\mathcal{T}_\kappa \to \Mod(c) \simeq \mathcal{K}$.
\end{proof}

\subsection{Failure in \texorpdfstring{$L[A]$}{L[A]}}
\label{subsec:14:LA}

Assume $V = L[A]$ for a set $A$. Coding $\tc(\{A\})$ by a bounded set of
ordinals $B \subseteq \delta$ gives $L[A] \subseteq L[B] \subseteq V = L[A]$,
so without loss of generality $A \subseteq \delta$ for some ordinal $\delta$.

\begin{lemma}\label{lem:14:htau}
Assume $V = L[A]$ with $A \subseteq \delta$. For every infinite cardinal
$\tau > \max(|\delta|, \aleph_0)$ with $\delta < \tau$, we have
$H_\tau = L_\tau[A]$.
\end{lemma}

\begin{proof}
Since $|L_\alpha[A]| \le \max(|\alpha|, \aleph_0)$ for $\alpha < \tau$ and
$L_\tau[A]$ is transitive, $L_\tau[A] \subseteq H_\tau$. Conversely, given
$x \in H_\tau$, take an elementary substructure of a sufficiently high
$L_\Theta[A]$ of size $<\tau$ containing $x, A, \delta$ and
$\tc(\{x\}) \cup (\delta + 1)$. Its Mostowski collapse fixes $x$ and $A$ and,
by relativized condensation~\cite[Chapter~13]{Jech} (see also
Devlin~\cite{Devlin}), equals $L_\xi[A]$ for some $\xi < \tau$, so
$x \in L_\tau[A]$.
\end{proof}

Write $\ZFC^-$ for $\ZFC$ without Power Set, with Collection and the assertion
that every set can be well-ordered. Fix a regular uncountable $\mu \ge \delta$,
and define $\mathcal{K}_\mu^A$ to have:
\begin{itemize}[leftmargin=1.6em]
  \item \emph{objects}: transitive sets $N$ containing $A, \mu$ such that
    externally $N^\mu \subseteq N$ and
    \[
      N \models \ZFC^- + (V = L[A]) +
      \text{``there is a largest cardinal, which is an infinite successor cardinal.''}
    \]
  \item \emph{morphisms}: elementary embeddings $N \to N'$ fixing $A$ and every
    $\xi \le \mu$ (i.e., elementary embeddings in the set-sized language naming
    $A$ and all $\xi \le \mu$).
\end{itemize}
Every object of $\mathcal{K}_\mu^A$ has the form $L_\beta[A]$.

\begin{proposition}\label{prop:14:target}
Assume $V = L[A]$ with $A \subseteq \delta \le \mu$ ($\mu$ regular uncountable).
Then $\mathcal{K}_\mu^A$ is a large accessible category. Moreover, for every
regular $\lambda > \mu$, $\mathcal{K}_\mu^A$ has all $\lambda$-filtered
colimits, computed as the Mostowski collapse of the direct limit of structures.
\end{proposition}

\begin{proof}
For every successor cardinal $\vartheta > \mu$, \cref{lem:14:htau} gives
$H_{\vartheta^+} = L_{\vartheta^+}[A] \in \mathcal{K}_\mu^A$ (closed under
$\mu$-sequences by regularity of $\vartheta^+$, with largest internal cardinal
$\vartheta$). Distinct heights are nonisomorphic, so $\mathcal{K}_\mu^A$ is
large.

For regular $\lambda > \mu$ and a small $\lambda$-filtered diagram in
$\mathcal{K}_\mu^A$, form its direct limit $Q$ in first-order structures.
Because $\lambda > \mu \ge \aleph_1$, any countable descending $\in$-chain in
$Q$ lifts to a single stage, contradicting well-foundedness; hence $Q$ is
well-founded and extensional, collapsing to a transitive set $Y$ fixing $A$ and
all $\xi \le \mu$. Any $\mu$-sequence in $Y$ has representatives in a single
stage $N_i$ (by $\lambda$-filteredness), which contains a code for that
sequence; its image in $Y$ equals the sequence itself, giving
$Y^\mu \subseteq Y$. Thus $Y \in \mathcal{K}_\mu^A$ is the colimit.

Pick $\eta \ge \mu$ with $\eta^\mu = \eta$ and put $\lambda_0 = \eta^+$. Given
$N \in \mathcal{K}_\mu^A$ and at most $\eta$ elements of $N$, iterating
first-order Skolem hulls and adjoining codes of all $\mu$-sequences for $\mu^+$
steps yields $N_0 \prec N$ of size $\le \eta$ containing the constants and
closed under $\mu$-sequences (using $\eta \ge \mu^+$ by König's theorem). Its
Mostowski collapse lies in $\mathcal{K}_\mu^A$, expressing $N$ as a
$\lambda_0$-directed colimit of objects of size $\le \eta$. Every object of
size $\le \eta$ is $\lambda_0$-presentable (all images in a $\lambda_0$-filtered
colimit lift to a single stage, where elementarity of the colimit leg forces
elementarity of the lift). Thus $\mathcal{K}_\mu^A$ is $\lambda_0$-accessible.
\end{proof}

\begin{lemma}[Height lemma]\label{lem:14:height}
Let $D$ be a small filtered diagram of transitive set models of $\ZFC^-$ and elementary
embeddings whose direct limit is well-founded and extensional with Mostowski
collapse $Y$. If a transitive set $M \models \ZFC^-$ contains a code for $D$
(including its indexing category and morphisms) as an element, then $Y \in M$.
In particular, $D \notin Y$.
\end{lemma}

\begin{proof}
The equivalence and membership relations on the disjoint union of stages of $D$
use only bounded quantification over $D$ and are therefore absolute to $M$.
Separation, Collection, and Replacement in $M$ form the quotient structure,
which is internally well-founded (being externally well-founded), and its
internal Mostowski collapse equals $Y$ by uniqueness. Hence $Y \in M$; setting
$M = Y$ contradicts $Y \notin Y$.
\end{proof}

\begin{theorem}\label{thm:14:LA}
If $V = L[A]$ for a set $A$, then $\neg P_{14}$ holds.
\end{theorem}

\begin{proof}
Let $\mathcal{T} \simeq \Mod(c)$ be any large accessible category. Pick a
regular uncountable $\mu > \max(\delta, |\tc(c)|)$ and take the large
accessible target $\mathcal{K}_\mu^A$ of \cref{prop:14:target}. Suppose for
contradiction that $F \colon \Mod(c) \to \mathcal{K}_\mu^A$ is a faithful
accessible functor.

Choose a regular $\lambda > \mu$ such that $\Mod(c)$ is $\lambda$-accessible,
computes $\lambda$-filtered colimits sortwise, and $F$ preserves
$\lambda$-filtered colimits. Let $\mathcal{A}$ be a small skeleton of the
$\lambda$-presentable objects of $\Mod(c)$ and set $G = F|_{\mathcal{A}}$.
Pick $g$ strictly above the hereditary size of codes for
$c, A, \mu, \lambda, \mathcal{A}, G$, and let $\rho > 2^g$ be a singular strong
limit cardinal of cofinality $\mu$.

Because $\rho^{<\mu} = \rho$ and $\Mod(c)$ is large, \cref{lem:03:ls} (with
$\chi = \mu$, bound $\rho$) produces $X \in \Mod(c)$ of exact total size
$\rho$, coded in $H_{\rho^+}$. Let $D_X$ be the image under $F$ of the
canonical $\lambda$-filtered diagram $(\mathcal{A} \downarrow X) \to \Mod(c)$
whose colimit is $X$. Because $F$ preserves $\lambda$-filtered colimits and
isomorphisms between transitive sets are identities, the collapse of the direct
limit of $D_X$ equals $F(X)$. By \cref{lem:14:height}, $D_X \notin F(X)$.

\pstep{Step 1: Upper bound $|F(X)| \le \rho$}
Write $F(X) = L_{\beta^*}[A]$. If $|F(X)| > \rho$, then $\beta^* \ge \rho^+$.
Equality $\beta^* = \rho^+$ is impossible because the largest internal cardinal
of $L_{\rho^+}[A] = H_{\rho^+}$ is the limit cardinal $\rho$, violating the
object axioms of $\mathcal{K}_\mu^A$. Thus $\beta^* > \rho^+$, so
$H_{\rho^+} = L_{\rho^+}[A]$ is an \emph{element} of $F(X)$. Since
$c, \mathcal{A}, G, X$, every homomorphism $a \to X$ ($a \in \mathcal{A}$), and
all tuples of length $<\mu$ testing homomorphisms belong to $H_{\rho^+}$,
Separation over $H_{\rho^+}$ in $F(X)$ assembles the code of $D_X$ inside
$F(X)$, contradicting $D_X \notin F(X)$.

\pstep{Step 2: Contradiction from faithfulness}
Set $\sigma = |F(X)| \le \rho$. External closure under $\mu$-sequences gives
$\sigma^\mu = \sigma$, so $\cf(\sigma) > \mu = \cf(\rho)$ by König's theorem,
forcing $\sigma < \rho$. Because every element of $X$ lies in the image of a
morphism from some $a \in \mathcal{A}$ and $|a|, |G(a)| < g$, faithfulness of
$F$ yields
\[
  \rho \le g \cdot \sum_{a \in \mathcal{A}} |\Mod(c)(a, X)|
  \le g \cdot \sum_{a \in \mathcal{A}} |\mathcal{K}_\mu^A(G(a), F(X))|
  \le g^2 \cdot 2^{\sigma \cdot g} < \rho,
\]
as $\rho$ is a strong limit and $\sigma, g < \rho$. This contradiction proves
$\neg P_{14}$.
\end{proof}

\subsection{Failure in forcing extensions}
\label{subsec:14:forcing}

\begin{corollary}\label{cor:14:set-forcing}
Let $W = L[A]$ for a set $A$, and let $G$ be $\mathbb{Q}$-generic over $W$ for
a forcing poset $\mathbb{Q} \in W$. Then $W[G] \models \neg P_{14}$.
\end{corollary}

\begin{proof}
Coding $A$ and $G$ via a bijection $e \colon \theta \to \mathbb{Q}$ in $W$ into
a single set of ordinals $B \in W[G]$ yields $W[G] = L[B]$, so
\cref{thm:14:LA} applies.
\end{proof}

\begin{theorem}\label{thm:14:easton}
Let $\mathbb{P}$ be the Easton-support class product over $L$ of
$\Add(\kappa, 1)$ over all infinite regular cardinals $\kappa$, and let
$V = L[G]$ be $\mathbb{P}$-generic over $L$. Then $V \models \neg P_{14}$,
while $V \neq L[B]$ for every set $B \in V$.
\end{theorem}

\begin{proof}
\pstep{Step 1: Factoring $\mathbb{P}$ and failure of $V = L[B]$}
By Easton's theorem~\cite{Easton} (see also~\cite[Introduction,
footnote~2]{GitmanJohnstone}), $V \models \ZFC$ with the same cardinals and
cofinalities as $L$. For any regular $\nu$, factoring
$\mathbb{P} = \mathbb{P}_{\le\nu} \times \mathbb{P}_{>\nu}$ gives a
$\nu^+$-c.c.\ lower part of size $\nu$ (by GCH in $L$) and a $\le\!\nu$-closed
tail, so Easton's lemma places every ordinal sequence in $V$ of length
$\le \nu$ inside $L[G_{\le\nu}]$. Any set of ordinals $B \in V$ lies in some
$L[G_{\le\nu}]$, missing the generic Cohen subset $g_\delta \subseteq \delta$
for regular $\delta > \nu$; hence $V \neq L[B]$.

\pstep{Step 2: Target category and $H_{\rho^+}^V = L_{\rho^+}[B]$}
Work in $V$ and present any large accessible source as $\Mod(c)$. Pick regular
uncountable $\mu > |\tc(c)|$ and put $W = L[G_{\le\mu}] = L[A]$ with
$A \subseteq \mu$ coding $G_{\le\mu}$. Since $W$ and $V$ share all
$\mu$-sequences of ordinals, they share all $\mu$-sequences from sets in $W$.
Define $\mathcal{K}$ in $V$ exactly as $\mathcal{K}_\mu^A$ in
\cref{subsec:14:LA} (objects $L_\beta[A] \models \ZFC^- + \text{``largest
cardinal is an infinite successor''}$ containing $A, \mu$ and externally closed
under $\mu$-sequences in $V$, with elementary embeddings fixing $A$ and all
$\xi \le \mu$). As in \cref{prop:14:target}, $\mathcal{K}$ is large and
accessible.

Suppose $F \colon \Mod(c) \to \mathcal{K}$ is faithful and accessible, and pick
$\lambda, \mathcal{A}, g, \rho, X, D_X$ as in \cref{thm:14:LA}. Write
$Y = F(X) = L_\beta[A]$. Exactly as in \cref{thm:14:LA}, $|Y| \le \rho$ is
ruled out by König's theorem and faithfulness, and $\beta = \rho^+$ is ruled
out because the largest cardinal of $L_{\rho^+}[A] = H_{\rho^+}^W$ is the limit
cardinal $\rho$; thus $\beta > \rho^+$.

Put $W' = L[G_{<\rho}]$, and fix in $L$ a sequence $(\rho_i)_{i<\mu}$ of
regular cardinals cofinal in $\rho$. For any $x \subseteq \rho$ in $V$, each
$x \cap \rho_i$ lies in $L[G_{\le\rho_i}] \subseteq W'$, and recording their
indices in a well-ordering of $\mathcal{P}(\rho)^{W'}$ gives a $\mu$-sequence
of ordinals, which lies in $W \subseteq W'$, whence $x \in W'$. Coding the
Cohen subsets below $\rho$ into a single $B \subseteq \rho$ via a bijection
$\rho \times \rho \to \rho$ in $L$ gives $W' = L[B]$ and
$H_{\rho^+}^V = H_{\rho^+}^{W'} = L_{\rho^+}[B]$ by \cref{lem:14:htau} in $W'$.

\pstep{Step 3: Same-height forcing extension $N = Y[h]$}
Set $\mathbb{Q} = \mathbb{P}_{(\mu,\rho)}^L$ and $h = G_{(\mu,\rho)}$. Since
$\beta > \rho^+$, $Y$ contains $L_{\rho^+} = H_{\rho^+}^L$ as an element, and
Separation over $L_{\rho^+}$ in $Y$ gives $\mathbb{Q} \in Y$. Because $h$ is
$\mathbb{Q}$-generic over $W \supseteq Y$, $h$ is also $\mathbb{Q}$-generic
over $Y$. By preservation of $\ZFC^-$ under set forcing (Gitman and
Johnstone~\cite[p.~4]{GitmanJohnstone}), $N := Y[h]$ is a transitive model of
$\ZFC^-$ with the \emph{same} ordinal height $N \cap \Ord = \beta > \rho^+$.
Since $N$ contains $A$, $h$, and the coding bijections from $H_{\rho^+}^L$, we
have $B \in N$, hence $H_{\rho^+}^V = L_{\rho^+}[B] \in N$. Separation over
$H_{\rho^+}^V$ in $N$ yields $D_X \in N$. Applying \cref{lem:14:height} inside
$N$ puts $Y \in N$, whence $\beta = Y \cap \Ord \in N$, contradicting
$N \cap \Ord = \beta$.
\end{proof}

\begin{proof}[Proof of \cref{thm:14:main}]
Parts~(1)--(4) follow from \cref{prop:14:set-targets}, \cref{thm:14:extendible},
\cref{thm:14:LA,cor:14:set-forcing}, and \cref{thm:14:easton}, respectively.
\end{proof}

\section{Finitary sketches for finitely accessible categories}
\label{prob:15}

\subsection{Statement and geometric-sketch presentation}
\label{subsec:15:main}

Problem~15 of~\cite[p.~297]{AR} asks whether every finitely accessible category
is sketchable by a \emph{finitary sketch}---a small sketch all of whose
specified cones and cocones have finite diagrams (while the underlying sets of
objects, arrows, and specifications may have arbitrary cardinality). This
question was settled completely by Adámek and Rosický~\cite{ARSketch} and
Adámek, Johnstone, Makowsky, and Rosický~\cite{AJMR}.

\begin{theorem}[Adámek--Rosický~\cite{ARSketch}; Adámek--Johnstone--Makowsky--Rosický~\cite{AJMR}]\label{thm:15:main}
Every finitely accessible category is equivalent to the category of set-valued
models of a finitary sketch if and only if there is no uncountable measurable
cardinal.
\end{theorem}

We present the published backward direction via flat presheaves and geometric
sketches (\cref{prop:15:geom}), and prove the forward direction via a
self-contained ultraproduct obstruction on a two-level poset
(\cref{subsec:15:converse}).

\begin{proposition}\label{prop:15:geom}
Every finitely accessible category $\mathcal{K}$ is equivalent to the category
of models of a small geometric sketch (using finite limits and small colimits).
Consequently, if there is no uncountable measurable cardinal, then
$\mathcal{K}$ is equivalent to the category of models of a finitary sketch.
\end{proposition}

\begin{proof}
Let $\mathcal{A}$ be a small skeleton of the finitely presentable objects of
$\mathcal{K}$. The restricted Yoneda functor
$K \mapsto X_K := \mathcal{K}(-, K)|_{\mathcal{A}^\op}$ embeds $\mathcal{K}$
fully faithfully into $\widehat{\mathcal{A}}$, with essential image the
filtered colimits of representables---equivalently, the \emph{flat} presheaves,
whose category of elements is filtered (see Beke~\cite{Beke}).

Flatness of a presheaf $X$ is axiomatized in a small geometric theory with
sorts $X(a)$ ($a \in \Ob(\mathcal{A})$) and unary restriction operations
$X(u) \colon X(b) \to X(a)$ ($u \colon a \to b$) by the presheaf equations
together with three geometric axioms stating that the category of elements is
nonempty, directed, and equalizes parallel pairs:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $\bigvee_{a \in \Ob(\mathcal{A})} \exists x \in X(a)\; \top$;
  \item for all $a, b$, $\forall x \in X(a)\,\forall y \in X(b)\;
    \bigvee_{c,\, u\colon a\to c,\, v\colon b\to c}
    \exists z \in X(c)\; (X(u)z = x \land X(v)z = y)$;
  \item for all $u, v \colon a \rightrightarrows b$,
    $\forall y \in X(b)\;\bigl(X(u)y = X(v)y \to
    \bigvee_{c,\, w\colon b\to c,\, wu=wv} \exists z \in X(c)\; (X(w)z = y)\bigr)$.
\end{enumerate}
This gives a small geometric sketch with model category equivalent to
$\mathcal{K}$. By~\cite[Theorem~12 and Corollaries~13--14]{AJMR}, when no
uncountable measurable cardinal exists, every small geometric sketch can be
replaced by a finitary sketch with an equivalent model category.
\end{proof}

\subsection{Ultraproduct closure and a two-level poset}
\label{subsec:15:converse}

The key obstruction in the presence of an uncountable measurable cardinal is
that finitary sketches cannot forbid countably complete ultraproducts.

\begin{lemma}\label{lem:15:ultra}
If $\mathcal{S}$ is a finitary sketch and $U$ is a countably complete
ultrafilter on a set $I$, then the sortwise ultraproduct of any $I$-indexed
family of set-valued models of $\mathcal{S}$ is again a model of $\mathcal{S}$.
\end{lemma}

\begin{proof}
To allow empty sorts, represent elements at each object of $\mathcal{S}$ by
partial sections $(x_i)_{i\in J}$ ($J \in U$) modulo agreement on a member of
$U$, with morphisms acting coordinatewise. Intersecting finitely many members
of $U$ shows that finite products, equalizers, and the terminal object are
preserved, hence all specified finite limit cones are preserved.

For a finite diagram $D$ of sets, its colimit is the disjoint union of its
vertices modulo the equivalence relation generated by its arrows. Given a
section representing an element of the coordinatewise colimits, finiteness of
$\Ob(D)$ ensures that one vertex represents it on a member of $U$, proving
surjectivity of the comparison map from the colimit of the ultraproduct
diagram (the empty diagram yields $\varnothing$ on both sides). For
injectivity, if two representatives agree in the coordinatewise colimits on
some $J \in U$, then at each $i \in J$ they are connected by a finite zigzag in
$D$. Because $D$ is finite, there are only \emph{countably many} possible
zigzag shapes; by countable completeness of $U$, one shape occurs on a set
$J' \in U$, and choosing intermediate elements on $J'$ builds that zigzag in
the ultraproduct diagram. Thus every specified finite cocone is preserved.
\end{proof}

\begin{proof}[Proof of \cref{thm:15:main}]
The backward direction is \cref{prop:15:geom}. Conversely, suppose an
uncountable measurable cardinal exists, and let $U$ be a nonprincipal countably
complete ultrafilter on a set $I$ (compare \cref{lem:01:eval}). Form the
two-level poset $P$ on $\{x_i, y_i : i \in I\}$ with strict order
\[
  x_i < y_j \iff i \neq j:
\]
\begin{center}
\begin{tikzpicture}[scale=1.0, every node/.style={font=\small}]
  \foreach \k/\lbl in {0/0, 1/1, 2/2} {
    \node[circle, fill=LinkBlue, inner sep=1.7pt, label=above:$y_{\lbl}$] (y\k) at (1.5*\k, 1.35) {};
    \node[circle, fill=CiteGreen, inner sep=1.7pt, label=below:$x_{\lbl}$] (x\k) at (1.5*\k, 0) {};
  }
  \node at (4.1, 1.35) {$\cdots$};
  \node at (4.1, 0) {$\cdots$};
  \foreach \i in {0,1,2} {
    \foreach \j in {0,1,2} {
      \ifnum\i=\j\else
        \draw[gray!80, thin] (x\i) -- (y\j);
      \fi
    }
  }
\end{tikzpicture}
\end{center}
Every nonempty directed subset of $P$ has a greatest element (any $y_j$ in it
is maximal, while a subset contained in the bottom layer must be a singleton).
Hence $P$ has all directed colimits and every object is finitely presentable,
so $P$ is finitely accessible.

Suppose $P$ were equivalent to the model category of a finitary sketch
$\mathcal{S}$, with models $X_i, Y_i$ corresponding to $x_i, y_i$. By
\cref{lem:15:ultra}, $X := \prod_U X_i$ and each ultrapower $Y_j^I/U$ are
models of $\mathcal{S}$. For every $j \in I$, the set $I \setminus \{j\}$ lies
in $U$ and carries arrows $X_i \to Y_j$, yielding a diagram
\[
\begin{tikzcd}[column sep=large]
  X = \prod_U X_i \ar[r] \ar[dr, dashed] & Y_j^I / U \\
  & Y_j \ar[u, "\text{diag}"', "\sim"]
\end{tikzcd}
\]
whose vertical diagonal corresponds to a morphism out of the maximal element
$y_j$ and is therefore an isomorphism. Composing with its inverse gives a
morphism $X \to Y_j$ for \emph{every} $j \in I$, so the object of $P$
corresponding to $X$ would be a common lower bound of all $y_j$---impossible in
$P$.
\end{proof}

\begin{remark}\label{rem:15:finite-data}
If ``finite sketch'' is instead read literally to mean that the \emph{entire}
sketch consists of finite data, the answer is trivially negative in $\ZFC$:
there are only countably many finite sketches up to isomorphism, whereas
discrete categories of arbitrary cardinality are all finitely accessible.
\end{remark}

\section{Vopěnka's principle, weak Vopěnka's principle, and measurable cardinals}
\label{prob:16}

\subsection{Statement and separating \texorpdfstring{$\WVP$}{WVP} from \texorpdfstring{$\VP$}{VP}}
\label{subsec:16:wvp-vp}

Adámek and Rosický~\cite[Chapter~6 and p.~297]{AR} establish the chain of
implications
\[
  \VP \implies \WVP \implies M_\infty
\]
and ask in Problem~16 whether either arrow reverses:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Does $\WVP$ imply $\VP$?
  \item Does $M_\infty$ imply $\WVP$?
\end{enumerate}

Wilson~\cite{WilsonWeak,WilsonStrength} answered both questions negatively.
Following Wilson, we formulate class-quantified principles in Gödel--Bernays
set theory with choice for sets (while also noting the first-order
definable-class schema). Recall that $\WVP$ asserts that $\Ord^\op$ has no full
embedding into $\Gra$, and $\SWVP$ asserts that any ordinal-indexed sequence
$(G_\alpha)_{\alpha\in\Ord}$ in $\Gra$ with backward homomorphisms
$G_\beta \to G_\alpha$ ($\alpha \le \beta$) admits a forward homomorphism
$G_\alpha \to G_\beta$ for some $\alpha < \beta$.

Both separations proceed by cutting off the universe at the \emph{least}
cardinal carrying the stronger reflection property:
\begin{itemize}[leftmargin=1.6em]
  \item cutting at the least supercompact cardinal $\kappa$ yields
    $(V_\kappa, \mathcal{P}(V_\kappa)) \models \WVP + \neg\VP$;
  \item cutting at the least strongly inaccessible limit $\tau$ of measurable
    cardinals yields $(V_\tau, \mathcal{P}(V_\tau)) \models M_\infty + \neg\WVP$.
\end{itemize}

\begin{theorem}[Wilson~{\cite{WilsonWeak}}]\label{thm:16:wvp-vp}
If there exists a supercompact cardinal, then there is a model of
Gödel--Bernays set theory satisfying $\WVP$ and $\neg\VP$.
\end{theorem}

\begin{proof}
Let $\kappa$ be the least supercompact cardinal. Since $\kappa$ is strongly
inaccessible, $(V_\kappa, \mathcal{P}(V_\kappa))$ is a model of Gödel--Bernays
set theory with choice for sets.

To verify $\SWVP$ inside $(V_\kappa, \mathcal{P}(V_\kappa))$, let
$(G_\alpha)_{\alpha < \kappa}$ be a sequence of graphs in $V_\kappa$ with
backward homomorphisms $G_\beta \to G_\alpha$ ($\alpha \le \beta < \kappa$).
By Wilson~\cite[Lemma~2.1]{WilsonWeak}, supercompactness of $\kappa$ yields a
subset $J \subseteq \kappa$ of cardinality $<\kappa$ and a graph homomorphism
$\prod_{\alpha\in J} G_\alpha \to \prod_{\alpha<\kappa} G_\alpha$. Setting
$\beta = \sup J < \kappa$, we form the composite
\[
\begin{tikzcd}[column sep=large]
  G_\beta \ar[r, "\text{backward}"] \ar[rrr, bend right=18, dashed, "\text{forward}"']
    & \prod_{\alpha \in J} G_\alpha \ar[r, "\text{Wilson}"]
    & \prod_{\alpha < \kappa} G_\alpha \ar[r, "\pi_{\beta+1}"]
    & G_{\beta+1}.
\end{tikzcd}
\]
Although the outer products are formed externally, the composite
$G_\beta \to G_{\beta+1}$ is a homomorphism between two graphs in $V_\kappa$
and hence lies in $V_\kappa$. Thus $(V_\kappa, \mathcal{P}(V_\kappa))$
satisfies $\SWVP$, which is equivalent to $\WVP$~\cite[Theorem~1.4]{WilsonWeak}.

On the other hand, by~\cite[Theorem~1.2]{WilsonWeak}, minimality of $\kappa$
implies that $V_\kappa$ has no supercompact cardinal (any cardinal
$\nu < \kappa$ supercompact in $V_\kappa$ would combine with the
supercompactness of $\kappa$ to be supercompact in $V$). Since $\VP$ implies
the existence of a supercompact cardinal, $\VP$ fails in
$(V_\kappa, \mathcal{P}(V_\kappa))$.
\end{proof}

\subsection{Separating unbounded measurability from \texorpdfstring{$\WVP$}{WVP}}
\label{subsec:16:m-wvp}

\begin{corollary}\label{cor:16:limit}
$\WVP$ implies the existence of a measurable limit of measurable cardinals.
\end{corollary}

\begin{proof}
Applying \cref{lem:07:club} to closed unbounded tails of $\Ord$ first yields
$M_\infty$. Hence the class $C$ of limit points of measurable cardinals is
closed and unbounded (above any ordinal, take the supremum of a strictly
increasing $\omega$-sequence of measurable cardinals). A second application of
\cref{lem:07:club} yields a measurable cardinal in $C$.
\end{proof}

\begin{theorem}[Wilson~{\cite{WilsonStrength}}]\label{thm:16:m-wvp}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item If there exists a strongly inaccessible limit of measurable cardinals
    (which follows from $\WVP$), then there is a model of Gödel--Bernays set
    theory satisfying $M_\infty$ and $\neg\WVP$.
  \item If $T := \ZFC + M_\infty$ is consistent, then $T$ does not prove the
    definable-class schema of $\WVP$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $\tau$ be the least strongly inaccessible limit of measurable
cardinals. Since measurability below $\tau$ is absolute to $V_\tau$,
$(V_\tau, \mathcal{P}(V_\tau))$ satisfies $M_\infty$. Conversely, any
measurable limit of measurable cardinals is itself a strongly inaccessible limit
of measurable cardinals, so none exists below $\tau$; by \cref{cor:16:limit},
$\WVP$ fails in $(V_\tau, \mathcal{P}(V_\tau))$.

(2) Because every closed unbounded class used in \cref{cor:16:limit} is
definable, the definable-class schema of $\WVP$~\cite{BagariaWilson} produces a
measurable (hence strongly inaccessible) limit $\kappa$ of measurable
cardinals, giving $V_\kappa \models T$. Thus
$\ZFC + \text{definable }\WVP$ proves $\Con(T)$, which $T$ itself cannot prove
by Gödel's second incompleteness theorem whenever $T$ is consistent.
\end{proof}


\begin{thebibliography}{99}

\bibitem{ABTCPR}
J.~Adámek, A.~D.~Brooke-Taylor, T.~Campion, L.~Positselski, and J.~Rosický,
\href{https://doi.org/10.14712/1213-7243.2019.021}{Colimit-dense subcategories},
Comment.\ Math.\ Univ.\ Carolin.\ \textbf{60} (2019), 447--462.

\bibitem{AHS}
J.~Adámek, H.~Herrlich, and G.~E.~Strecker,
\href{https://www.tac.mta.ca/tac/reprints/articles/17/tr17.pdf}{\emph{Abstract and Concrete Categories: The Joy of Cats}},
Reprints in Theory and Applications of Categories \textbf{17} (2006), 1--507.

\bibitem{AHT}
J.~Adámek, H.~Hu, and W.~Tholen,
\href{https://doi.org/10.1016/0022-4049(95)00037-2}{On pure morphisms in accessible categories},
J.~Pure Appl.\ Algebra \textbf{107} (1996), 1--8.

\bibitem{AJMR}
J.~Adámek, P.~T.~Johnstone, J.~A.~Makowsky, and J.~Rosický,
\href{https://doi.org/10.2307/2275568}{Finitary sketches},
J.~Symbolic Logic \textbf{62} (1997), 699--707.

\bibitem{AR}
J.~Adámek and J.~Rosický,
\href{https://doi.org/10.1017/CBO9780511600579}{\emph{Locally Presentable and Accessible Categories}},
London Mathematical Society Lecture Note Series, vol.~189,
Cambridge University Press, Cambridge, 1994.

\bibitem{ARErrata}
J.~Adámek and J.~Rosický,
\href{https://math.fel.cvut.cz/en/people/adamekj/corrections.pdf}{Corrections to \emph{Locally Presentable and Accessible Categories}},
online errata to~\cite{AR}.

\bibitem{ARSketch}
J.~Adámek and J.~Rosický,
\href{https://doi.org/10.1017/S0960129500000773}{Finitary sketches and finitely accessible categories},
Math.\ Structures Comput.\ Sci.\ \textbf{5} (1995), 315--322.

\bibitem{AR1996}
J.~Adámek and J.~Rosický,
\href{https://cmuc.karlin.mff.cuni.cz/pdf/cmuc9602/adamek.pdf}{A remark on accessible and axiomatizable categories},
Comment.\ Math.\ Univ.\ Carolin.\ \textbf{37} (1996), 411--414.

\bibitem{BagariaC}
J.~Bagaria,
\href{https://doi.org/10.1007/s00153-011-0261-8}{$C^{(n)}$-cardinals},
Arch.\ Math.\ Logic \textbf{51} (2012), 213--240.

\bibitem{BagariaBT}
J.~Bagaria and A.~Brooke-Taylor,
\href{https://doi.org/10.2178/jsl.7802120}{On colimits and elementary embeddings},
J.~Symbolic Logic \textbf{78} (2013), 562--578.

\bibitem{BCMR}
J.~Bagaria, C.~Casacuberta, A.~R.~D.~Mathias, and J.~Rosický,
\href{https://doi.org/10.4171/JEMS/511}{Definable orthogonality classes in accessible categories are small},
J.~Eur.\ Math.\ Soc.\ \textbf{17} (2015), 549--589.

\bibitem{BagariaWilson}
J.~Bagaria and T.~M.~Wilson,
\href{https://doi.org/10.1017/jsl.2022.42}{The Weak Vopěnka Principle for definable classes of structures},
J.~Symbolic Logic \textbf{88} (2023), 145--168.

\bibitem{Beke}
T.~Beke,
\href{https://doi.org/10.2178/jsl/1096901776}{Theories of presheaf type},
J.~Symbolic Logic \textbf{69} (2004), 923--934.

\bibitem{BorgerTholen}
R.~Börger and W.~Tholen,
\href{https://doi.org/10.4153/CJM-1990-012-x}{Total categories and solid functors},
Canad.\ J.~Math.\ \textbf{42} (1990), 213--229.

\bibitem{BTR}
A.~Brooke-Taylor and J.~Rosický,
\href{https://doi.org/10.1090/proc/13190}{Accessible images revisited},
Proc.\ Amer.\ Math.\ Soc.\ \textbf{145} (2017), 1317--1327.

\bibitem{CarlsonOlschok}
K.~Carlson and M.~Olschok,
\href{https://math.stackexchange.com/questions/2924271/injectivity-class-of-connected-spaces-in-top}{Injectivity class of connected spaces in $\mathbf{Top}$},
Mathematics Stack Exchange, September 2018.

\bibitem{CGR}
C.~Casacuberta, J.~J.~Gutiérrez, and J.~Rosický,
\href{https://doi.org/10.1016/j.aim.2013.10.013}{Are all localizing subcategories of stable homotopy categories coreflective?},
Adv.\ Math.\ \textbf{252} (2014), 158--184.

\bibitem{Devlin}
K.~J.~Devlin,
\emph{Constructibility},
Perspectives in Mathematical Logic, Springer-Verlag, Berlin, 1984.

\bibitem{DiLibertiRosicky}
I.~Di~Liberti and J.~Rosický,
\href{https://doi.org/10.70930/tac/53z21v7t}{Enriched locally generated categories},
Theory Appl.\ Categ.\ \textbf{38} (2022), 661--683.

\bibitem{Easton}
W.~B.~Easton,
\href{https://doi.org/10.1016/0003-4843(70)90012-4}{Powers of regular cardinals},
Ann.\ Math.\ Logic \textbf{1} (1970), 139--178.

\bibitem{EklofShelah}
P.~C.~Eklof and S.~Shelah,
\href{https://arxiv.org/abs/math/0010264}{Absolutely rigid systems and absolutely indecomposable groups},
in \emph{Abelian Groups and Modules} (Dublin, 1998), Trends in Mathematics,
pp.~257--268, Birkhäuser, Basel, 1999.

\bibitem{FefermanVaught}
S.~Feferman and R.~L.~Vaught,
\href{https://doi.org/10.4064/fm-47-1-57-103}{The first order properties of products of algebraic systems},
Fund.\ Math.\ \textbf{47} (1959), 57--103.

\bibitem{Fuchs}
L.~Fuchs,
\emph{Infinite Abelian Groups}, Vol.~I,
Pure and Applied Mathematics, vol.~36, Academic Press, New York, 1970.

\bibitem{GitmanJohnstone}
V.~Gitman and T.~A.~Johnstone,
\href{https://arxiv.org/abs/1311.6789}{On ground model definability},
in \emph{Infinity, Computability, and Metamathematics}, Tributes, vol.~23,
pp.~205--227, College Publications, London, 2014.

\bibitem{Herrlich}
H.~Herrlich,
\href{https://doi.org/10.1016/0166-8641(93)90115-T}{Almost reflective subcategories of $\mathbf{Top}$},
Topology Appl.\ \textbf{49} (1993), 251--264.

\bibitem{Isbell}
J.~R.~Isbell,
\href{https://doi.org/10.1215/ijm/1255456274}{Adequate subcategories},
Illinois J.~Math.\ \textbf{4} (1960), 541--552.

\bibitem{Isbell1966}
J.~R.~Isbell,
\href{https://doi.org/10.1090/S0002-9904-1966-11541-0}{Structure of categories},
Bull.\ Amer.\ Math.\ Soc.\ \textbf{72} (1966), 619--655.

\bibitem{Jech}
T.~Jech,
\href{https://doi.org/10.1007/3-540-44761-X}{\emph{Set Theory}},
third millennium edition, revised and expanded,
Springer Monographs in Mathematics, Springer-Verlag, Berlin, 2003.

\bibitem{Kanalas}
K.~Kanalas,
\href{https://arxiv.org/abs/2407.13448}{Pure maps are strict monomorphisms},
preprint, arXiv:2407.13448, 2024.

\bibitem{Koubek}
V.~Koubek,
\href{https://dml.cz/handle/10338.dmlcz/105589}{Each concrete category has a representation by $T_2$ paracompact topological spaces},
Comment.\ Math.\ Univ.\ Carolin.\ \textbf{15} (1974), 655--664.

\bibitem{MakkaiPare}
M.~Makkai and R.~Paré,
\href{https://doi.org/10.1090/conm/104}{\emph{Accessible Categories: The Foundations of Categorical Model Theory}},
Contemporary Mathematics, vol.~104,
American Mathematical Society, Providence, RI, 1989.

\bibitem{MarraReggio}
V.~Marra and L.~Reggio,
\href{https://doi.org/10.1016/j.aim.2016.11.012}{Stone duality above dimension zero: axiomatising the algebraic theory of $C(X)$},
Adv.\ Math.\ \textbf{307} (2017), 253--287.

\bibitem{PositselskiRosicky}
L.~Positselski and J.~Rosický,
\href{https://www.tac.mta.ca/tac/volumes/33/10/33-10.pdf}{Nearly locally presentable categories},
Theory Appl.\ Categ.\ \textbf{33} (2018), 253--264.

\bibitem{Prz}
A.~J.~Przeździecki,
\href{https://doi.org/10.1016/j.aim.2014.02.027}{An almost full embedding of the category of graphs into the category of abelian groups},
Adv.\ Math.\ \textbf{257} (2014), 527--545.

\bibitem{RosickyColimits}
J.~Rosický,
\href{https://doi.org/10.1007/BF00878503}{More on directed colimits of models},
Appl.\ Categ.\ Structures \textbf{2} (1994), 71--76.

\bibitem{RosickyMinimal}
J.~Rosický,
\href{https://tac.mta.ca/tac/volumes/36/10/36-10.pdf}{Minimal accessible categories},
Theory Appl.\ Categ.\ \textbf{36} (2021), 280--287.

\bibitem{RosickyTrnkova}
J.~Rosický and V.~Trnková,
\href{https://dml.cz/handle/10338.dmlcz/107347}{Representability of concrete categories by non-constant morphisms},
Arch.\ Math.\ (Brno) \textbf{25} (1989), 115--118.

\bibitem{RTA1990}
J.~Rosický, V.~Trnková, and J.~Adámek,
\href{https://doi.org/10.1007/BF01182450}{Unexpected properties of locally presentable categories},
Algebra Universalis \textbf{27} (1990), 153--170.

\bibitem{Shelah1982}
S.~Shelah,
\href{https://doi.org/10.1007/BF02802723}{Better quasi-orders for uncountable cardinals},
Israel J.~Math.\ \textbf{42} (1982), 177--226.

\bibitem{WilsonTrees}
T.~M.~Wilson,
\href{https://arxiv.org/abs/1908.02442}{A game-theoretic proof of Shelah's theorem on labeled trees},
Math.\ Log.\ Q.\ \textbf{66} (2020), 190--194.

\bibitem{WilsonWeak}
T.~M.~Wilson,
\href{https://doi.org/10.1016/j.aim.2020.106986}{Weak Vopěnka's Principle does not imply Vopěnka's Principle},
Adv.\ Math.\ \textbf{363} (2020), article 106986.

\bibitem{WilsonStrength}
T.~M.~Wilson,
\href{https://arxiv.org/abs/1907.00284}{The large cardinal strength of weak Vopěnka's principle},
J.~Math.\ Log.\ \textbf{22} (2022), article 2150024.

\end{thebibliography}
\end{document}